\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{ad28f9823092afd12d3f71b7e4c24e5766c7171249f926bc5d95bec1d29ec5de}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}

\newcommand{\Zm}[1]{\mathbb Z/#1}
\newcommand{\nset}[1]{[#1]}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\cl}[1]{\lceil #1\rceil}
\newcommand{\clog}[1]{\lceil\log_2 #1\rceil}
\newcommand{\logb}{\log_2}
\newcommand{\ind}[1]{\mathbf 1[#1]}
\newcommand{\bits}{\{0,1\}}
\newcommand{\words}[1]{\{0,1\}^{#1}}
\newcommand{\restr}[2]{#1|_{#2}}
\newcommand{\ovr}[3]{#1[#2\leftarrow#3]}
\newcommand{\dOff}[3]{d_{#1}(#2,#3)}

\newcommand{\nb}[1]{\overline{#1}}
\newcommand{\Ex}{\mathop{\mathbb E}}

\DeclareMathOperator{\leafT}{leaf}
\DeclareMathOperator{\queryT}{query}
\newcommand{\evalT}[1]{\mathrm{eval}_{#1}}
\newcommand{\costT}[1]{\mathrm{cost}_{#1}}
\DeclareMathOperator{\TC}{TC}
\newcommand{\Bat}[2]{\mathcal B_{#1}(#2)}
\newcommand{\Bmap}[2]{\mathcal M_{#1}(#2)}
\DeclareMathOperator{\Feas}{Feasible}
\DeclareMathOperator{\Tri}{Tri}
\newcommand{\triT}[1]{\Delta_{#1}}
\newcommand{\triF}[4]{\Delta_{#1}^{#2}(#3,#4)}
\newcommand{\maj}[2]{\mathrm{maj}_{#1,#2}}
\DeclareMathOperator{\mix}{mix}
\DeclareMathOperator{\cube}{cube}
\DeclareMathOperator{\rowSet}{row}
\DeclareMathOperator{\badSet}{bad}

\DeclareMathOperator{\expSet}{Exp}
\DeclareMathOperator{\err}{err}
\DeclareMathOperator{\mv}{mv}
\DeclareMathOperator{\VEB}{VEB}
\DeclareMathOperator{\CEB}{CEB}
\DeclareMathOperator{\Within}{Within}
\DeclareMathOperator{\Far}{Far}
\DeclareMathOperator{\Sparse}{Sparse}
\DeclareMathOperator{\exposed}{exposed}
\DeclareMathOperator{\VS}{VS}
\DeclareMathOperator{\gmaj}{gmaj}
\DeclareMathOperator{\graph}{graph}
\newcommand{\Ccap}[2]{C_{#1}(#2)}
\newcommand{\Hgt}[2]{H_{#1}(#2)}

\DeclareMathOperator{\bstart}{start}
\DeclareMathOperator{\lvl}{lev}
\DeclareMathOperator{\Addr}{Addr}
\DeclareMathOperator{\trunc}{trunc}
\DeclareMathOperator{\win}{win}
\DeclareMathOperator{\sig}{sig}
\DeclareMathOperator{\qaddr}{qa}
\DeclareMathOperator{\maddr}{va}
\DeclareMathOperator{\addr}{addr}
\DeclareMathOperator{\fd}{fd}
\DeclareMathOperator{\later}{later}
\DeclareMathOperator{\cells}{cells}
\DeclareMathOperator{\clean}{clean}
\DeclareMathOperator{\corr}{corr}
\DeclareMathOperator{\hits}{hits}
\DeclareMathOperator{\vcells}{vcells}
\DeclareMathOperator{\coll}{coll}
\DeclareMathOperator{\SigSep}{Sep}
\DeclareMathOperator{\tail}{tail}
\DeclareMathOperator{\bstep}{step}
\DeclareMathOperator{\brun}{run}
\DeclareMathOperator{\bstate}{state}
\DeclareMathOperator{\bset}{bset}
\DeclareMathOperator{\HasA}{Assign}
\DeclareMathOperator{\pw}{pw}
\DeclareMathOperator{\rhits}{rhits}
\DeclareMathOperator{\region}{reg}
\DeclareMathOperator{\bcells}{bcells}
\DeclareMathOperator{\setB}{set}
\DeclareMathOperator{\ext}{ext}
\DeclareMathOperator{\bcount}{bcount}
\newcommand{\sg}{\sigma_{\mathrm g}}
\newcommand{\sv}{\sigma_{\mathrm v}}
\newcommand{\inl}[1]{\mathrm{q}(#1)}
\newcommand{\inr}[1]{\mathrm{v}(#1)}

\title{Optimal-query storage of one bit with known fault locations and bounded adaptivity}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Optimal-query storage of one bit with known fault locations}

\hypersetup{
  pdftitle={Optimal-query storage of one bit with known fault locations and bounded adaptivity},
  pdfauthor={Yifeng Li},
  pdfsubject={A writer stores one bit in a binary memory. The writer knows the locations of at most h unreliable cells, whose values may be arbitrary, and at most r additional cells may be corrupted. The reader knows neither set. We minimise the number of cells when the reader uses the optimal worst-case budget of h + 2r + 1 deterministic queries in R adaptive batches. For two batches the exact minimum is h + 2\textasciicircum h (2r + 1). When h > 0, every optimal-budget two-batch reader uses h address cells and pairwise disjoint blocks of 2r + 1 votes, with a signed majority in each block. For every fixed R >= 2, the minimum N\_R(h,r) satisfies log2(N\_R(h,r) + 1) = Theta\_R(max(log2(h + 2r + 2), (h + 1)\textasciicircum(1/(R-1)))). We also prove that polynomially many cells suffice in floor((h + t - 1)/t) + 1 batches with t = 64 + ceil(log2(h + 2r + 2)). The lower bound uses a packing of partial query histories. The upper bounds use overlapping address tables and a common encoding that controls the effect of shared faults. These results are formalised in Lean 4.},
  pdfkeywords={robust Boolean functions, decision trees, query complexity, rounds of adaptivity, localized errors, stuck-at memory, formal verification}
}

\appto\biburlsetup{}
\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
A writer stores one bit in a binary memory. The writer knows the locations of at most $h$
unreliable cells, whose values may be arbitrary, and at most $r$ additional cells may be corrupted.
The reader knows neither set. We minimise the number of cells when the reader uses the optimal
worst-case budget of $h+2r+1$ deterministic queries in $R$ adaptive batches.

For two batches the exact minimum is $h+2^h(2r+1)$. When $h>0$, every optimal-budget two-batch
reader uses $h$ address cells and pairwise disjoint blocks of $2r+1$ votes, with a signed majority in
each block. For every fixed $R\ge2$, the minimum $N_R(h,r)$ satisfies
\[
  \logb(N_R(h,r)+1)=\Theta_R\bigl(\max\{\logb(h+2r+2),(h+1)^{1/(R-1)}\}\bigr).
\]
We also prove that polynomially many cells suffice in $\fl{(h+t-1)/t}+1$ batches with
$t=64+\clog{(h+2r+2)}$. The lower bound uses a packing of partial query histories. The upper bounds
use overlapping address tables and a common encoding that controls the effect of shared faults.
These results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}


A writer stores one bit $b$ in a memory whose cells are indexed by a finite set $\Omega$. Before
writing, the writer is told a set $S$ of at most $h$ faulty cells, which may show arbitrary values
when read; at most $r$ further cells outside $S$, unknown to the writer, may also be changed. A
reader that knows neither $S$ nor the values on it has to return $b$. A function
$f\colon\words\Omega\to\bits$ is \emph{$(h,r)$-robust} if for every $S\subseteq\Omega$ with
$\card S\le h$ and every bit $b$ there is a word $z$ with $f(x)=b$ for every word $x$ that differs
from $z$ in at most $r$ coordinates outside $S$ (\cref{def:robust}): the writer stores $z$, which
depends on $S$ and $b$, and the reader evaluates the fixed function $f$. The majority of
$2(h+r)+1$ cells is robust (\cref{lem:facts}(ii)), and no robust function depends on fewer cells
(\cref{thm:query}(a)). Ahlswede, Bassalygo and Pinsker \cite[\S2, condition~(1)]{AhlswedeBassalygoPinsker1999}
define codes of length $n$ correcting $t$ localized errors, whose codewords depend on the message and on the set
of $t$ possible error positions, and note \cite[\S1]{AhlswedeBassalygoPinsker1999} that their
transmission rate is zero when $t\ge n/2$. This paper asks how many cells a reader needs when its at
most $h+2r+1$ queries on every word, a number no tree computing a robust function can go below
(\cref{thm:query}(b)), come in a fixed number of batches.

A function is computable in one batch of $q$ queries if it depends on at most $q$ coordinates, and
in $k+1$ batches if, for some first batch $G$ of at most $q$ coordinates, each residual
$x\mapsto f(\ovr xGw)$ with $w\in\words G$ is computable in $k$ batches of $q-\card G$ queries; so
the next batch may depend on all earlier answers, and $q$ bounds the number of queries of every
history (\cref{def:batches}). For $R\ge1$, $\Feas(R,h,r,N)$ states that some $(h,r)$-robust
function on $\words{\nset N}$, where $\nset N=\{0,\dots,N-1\}$, is computable in $R$ batches of
$h+2r+1$ queries. Storage counts memory cells only: the description of the reader, its work between
batches and the work of the writer are not charged. Below, $\clog n$ is the least $k\in\N$ with
$n\le2^k$, $\logb$ is the real logarithm to base $2$, and powers with exponent $1/(R-1)$ are real
powers.

We determine the two-batch minimum and the form that every optimal two-batch layout has
(\cref{thm:two}), determine
the order of the logarithm of the minimum for every fixed number of batches
(\cref{thm:asymptotic}), and give a construction with polynomially many cells when the number of
batches grows with $h$ (\cref{thm:many,cor:polynomial}). For $R\ge2$ and $h,r\in\N$ let
$M=\max\{\logb(h+2r+2),(h+1)^{1/(R-1)}\}$ and $K_R=180000\cdot2^{R-1}+1$.

\begin{theorem}\label{thm:asymptotic}
Let $R\ge2$.
\begin{enumerate}[label=(\alph*)]
\item For all $h,r\in\N$ there is a least $N\in\N$ with $\Feas(R,h,r,N)$; write $N_R(h,r)$ for it.
  Then $M\le3\logb(N_R(h,r)+1)$ and $\logb(N_R(h,r)+1)\le K_RM$.
\item As $h+r\to\infty$,
  $\logb N_R(h,r)=\Theta\bigl(\max\{\logb(h+r),h^{1/(R-1)}\}\bigr)$, with constants depending
  only on $R$.
\end{enumerate}
\end{theorem}

\Cref{thm:least} at the end of \cref{sec:layer} gives the quantitative form, with the least
$g\in\N$ such that $h+2r+2\le2^g$ and $h+1\le g^{R-1}$ and the constant $180000\cdot2^{R-2}$, and
\cref{thm:asymptotic} is proved after it. For fixed $r$ and $h\to\infty$ the orders are those of
\cref{tab:orders}; for fixed $r$, the step from two batches to three replaces a number of cells
exponential in $h$ by one exponential in $\sqrt h$.

\begin{table}[ht]
\centering
\begin{tabular}{cl}
\hline
$R$ & $N_R(h,r)$\\
\hline
$2$ & $h+2^h(2r+1)$\\
$3$ & $2^{\Theta(h^{1/2})}$\\
$4$ & $2^{\Theta(h^{1/3})}$\\
$5$ & $2^{\Theta(h^{1/4})}$\\
$R$ & $2^{\Theta(h^{1/(R-1)})}$\\
\hline
\end{tabular}
\caption{The least number of cells for $R$ batches of $h+2r+1$ queries, for fixed $r$ as
$h\to\infty$; $2^{\Theta(\phi)}$ means that $\logb N_R(h,r)=\Theta(\phi)$. The row $R=2$ is exact
for all $h,r$ (\cref{thm:two}(a) with $\card\Omega=N$); the other rows are \cref{cor:orders}.}
\label{tab:orders}
\end{table}

\paragraph{Two batches.} An $(h,r)$-robust function in $\Bat2{h+2r+1}$ exists on $\Omega$ exactly
when $\card\Omega\ge h+2^h(2r+1)$ (\cref{thm:two}(a)). Let $h\ge1$, let $f$ be $(h,r)$-robust, let
$G\subseteq\Omega$, and for each $w\in\words G$ let $V_w$ be a set on which the residual
$x\mapsto f(\ovr xGw)$ depends, with $\card G+\card{V_w}\le h+2r+1$ for each $w$. Then $G$ has $h$
cells, the sets $V_w$ are pairwise disjoint blocks of $2r+1$ cells outside $G$ (\cref{thm:two}(b)),
and for one word $\sigma$, $f(x)$ is the majority on $V_{\restr xG}$ of $x\oplus\sigma$ for every
$x$ (\cref{thm:two}(c)).

\paragraph{The read budget.} Every decision tree whose output is $(h,r)$-robust makes at least
$h+2r+1$ queries on some word, a repeated query counted each time (\cref{thm:query}(b)); when
$\card\Omega\ge h+2^h(2r+1)$, some tree attains this bound (\cref{thm:query}(c)). $\Feas(1,h,r,N)$
holds exactly when $h=0$ and $2r+1\le N$ (\cref{thm:query}(a) and the sentence after its proof in \cref{sec:cost-support}). For $r=0$
and every $n\ge1$ the triangle tree $\triT n$ on the $n(n+1)/2$ cells of $\Tri(n)$ makes exactly
$n$ queries on every word and computes an $(n\tm1,0)$-robust function (\cref{thm:query}(d)), which
attains the bound at $n=h+1$.

\paragraph{Polynomial storage.} If the number of batches may grow with $h$, polynomially many cells
suffice. For all $h,r,t\in\N$ with $t\ge64+\clog{(h+2r+2)}$ some
$N\le(h+2r+1)\,2^{(2^{27}+2^{20})t}$ has $\Feas(\fl{(h+t-1)/t}+1,h,r,N)$ (\cref{thm:many}). For
fixed $r$, there are real $c,C$ such that for every $h\ge2$ some $R\le Ch/\logb h$ and
$N\le(h+r+1)^c$ have $\Feas(R,h,r,N)$; and for every real $c$ there are $C'>0$ and $h_0$ such that
$\Feas(R,h,r,N)$ with $N\le(h+r+1)^c$ and $h\ge h_0$ implies $R\ge C'\ln h/\ln\ln h$, where $\ln$ is
the natural logarithm (\cref{cor:polynomial,cor:polynomial-batches}).

\paragraph{Related models.} The following facts are \cref{prop:models} in \cref{app:models}, where
the sources of these notions are cited. For $r=0$, $(h,0)$-robustness is the decoding condition of a
binary code of size two for localized errors with $t=l=h$, and it is zero-error dispersion for
non-oblivious bit-fixing sources with $h$ bad bits and uniform good bits. Every $(h,r)$-robust
function is the decoder of a stuck-at noisy memory scheme with one output bit, and the parity of two
bits, the decoder of such a scheme for one stuck cell and no noise, is not $(1,0)$-robust, so the
converse fails. Without noise, Gabizon and Shaltiel \cite[full version, Theorem~1.8, PDF
p.~5]{GabizonShaltiel2012} identify the decoders of stuck-at memory schemes, whose encoder is given
the stuck cells and their values, with zero-error dispersers for bit-fixing sources, whose fixed bits
do not depend on the others. Con, Gabrys and Yaakobi \cite[arXiv version, Introduction,
p.~2]{ConGabrysYaakobi2025} study strong stuck-at codes, in which the frozen set and its maximum size
are known to the encoder and neither is known to the decoder. These works do not consider the number
of queries or of batches of the decoder.

\paragraph{Comparison.} Canonne and Gur \cite[Definition~4.2, arXiv version, printed
p.~8]{CanonneGur2018} call an algorithm $(k,q)$-round-adaptive if its $q$ queries come in $k+1$
rounds, each depending on the answers of the earlier rounds; their definition allows randomised
linear queries over a finite field and specialises to deterministic queries of single coordinates,
so that $R$ batches are $R-1$ rounds of adaptivity in their terms, and their Lemma~4.4 (printed
p.~9) is a lower bound on the number of queries of $(k,q)$-round-adaptive randomised linear decision
trees computing their functions $f_{k+1}\colon\mathbb F^n\to\mathbb F$ over a finite field $\mathbb F$ with
$n$ elements, for $k\le c(n/\log n)^{1/3}$ with an absolute constant $c>0$. For every $R\ge2$ we fix the worst-case query
budget at its attainable minimum $h+2r+1$ and minimise the number of coordinates over all robust
functions; what an additional batch reduces is the number of cells (\cref{tab:orders}).
Chattopadhyay and Gurumukhani \cite[Section~2.1, p.~5]{ChattopadhyayGurumukhani2026} write
$P^b_S(f)$ for the probability over a uniform input that the coalition $S$ can set its coordinates
so that $f$ outputs $b$, and their Theorem~3.1 (p.~8) gives, for every $\varepsilon>0$ and every
function from $n$ variables over a finite alphabet to $\bits$, a coalition of size
$O_\varepsilon(n/\sqrt{\log n})$ and a bit $b$ with $P^b_S(f)\ge1-\varepsilon$. By
\cref{prop:models}(c), $(h,0)$-robustness states that $P^{1-b}_S(f)<1$ for all $S$ with
$\card S\le h$ and all bits $b$; for an $(h,r)$-robust $f$ on $\words{\nset n}$, such $S$ and $b$,
$P^{1-b}_S(f)\le1-2^{-(n-\card S)}\sum_{i=0}^{r}\binom{n-\card S}i$ (\cref{prop:models}(f)). The tables in the proofs of \cref{thm:least,thm:many} are chosen
by counting.

\paragraph{Ideas of the proofs.} The lower bound of \cref{thm:query}(b) is an adversary that
declares every newly read cell faulty until $h$ faults are used and then keeps two centres for
opposite bits within reach (\cref{sec:cost}). The lower bounds of \cref{thm:asymptotic,thm:least}
rest on a collision. For $h>0$, \cref{lem:first-batch} gives $\card G\le h$ for the first batch $G$.
Under each first answer we extract $h-\card G+1$ fresh coordinates, leaving the last answer free.
Equality of two extracted sets would give a restriction on which the residual budget is $2r$,
whereas \cref{lem:adversary} requires $2r+1$; so the sets are distinct and
$2^{\card G}\le\binom{\card\Omega-\card G}{h-\card G+1}$. Iterating on one residual gives
$h+1\le(\clog{\card\Omega}+1)^{R\tm1}$ (\cref{prop:packing}(b)). The upper bounds share cells. In
the two-batch layout a fault on a vote is paid for by the error that selects its block
(\cref{sec:two}). A layer puts a new first batch in front of a scheme for fewer faults, with one
copy of the scheme for each answer and few cells shared between copies; an error calculus charges
each fault once and lets one written word serve all copies (\cref{sec:votes}), and labels read from
earlier answers keep the copies that meet a fault set far from a common word (\cref{sec:layer}).
For \cref{thm:many} each later query goes to an address computed from the earlier answers by a
window, a linear signature and two tables (\cref{sec:addr}); the tables are chosen by bounding
moments of sums over all tables (\cref{sec:hash}), and one assignment of cells serves every history
at once (\cref{sec:assign}).

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0113}{\texttt{B0113}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where
\cref{thm:query}, \cref{thm:two}(a),(b), \cref{thm:least} and \cref{thm:many} are the results \texttt{R0263}, \texttt{R0264},
\texttt{R0265} and \texttt{R0266}, and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0045/lean}{\texttt{papers/P0045/lean}} of
\cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

\section{Robust storage and batched queries}\label{sec:defs}


Throughout, $\Omega$ is a set of coordinates, finite where distances are taken,
$\nset n=\{0,\dots,n-1\}$, and $a\tm b=\max\{a-b,0\}$ is truncated subtraction of natural numbers.

\begin{definition}\label{def:robust}
A \emph{word} is a map $x\colon\Omega\to\bits$; $\words\Omega$ is the set of words and $\restr xU$
the restriction of $x$ to $U\subseteq\Omega$. For finite $G\subseteq\Omega$, $w\in\words G$ and
$x\in\words\Omega$, the \emph{override} $\ovr xGw$ equals $w_i$ at $i\in G$ and $x_i$ at $i\notin G$.
For finite $\Omega$, $S\subseteq\Omega$ and words $x,z$, the \emph{distance off $S$} is
$\dOff Sxz=\card{\{i\in\Omega : i\notin S,\ x_i\ne z_i\}}$. Let $h,r\in\N$. For finite $\Omega$, a
function $f\colon\words\Omega\to\bits$ is \emph{$(h,r)$-robust} if for every $S\subseteq\Omega$ with
$\card S\le h$ and every bit $b$ there is a word $z$ such that $f(x)=b$ for every word $x$ with
$\dOff Sxz\le r$. For any $\Omega$ and finite $U\subseteq\Omega$, $f$ \emph{depends on $U$} if
$f(x)=f(y)$ whenever $\restr xU=\restr yU$. For finite $V\subseteq\Omega$ and $k\in\N$,
the \emph{majority} $\maj Vk$ is the function with $\maj Vk(x)=1$ if and only if
$k<\card{\{i\in V : x_i=1\}}$.
\end{definition}

The quantifiers are $\forall S\,\forall b\,\exists z\,\forall x$ for one fixed $f$: the centre $z$
depends on $S$ and $b$, the reader $f$ does not. A writer storing $b$ is told a set $S$ of at most
$h$ faulty cells and writes $z$; the reader sees a word that is arbitrary on $S$ and differs from $z$
in at most $r$ further cells. The writer knows where the faults are, not the values they will show.
The majority of three bits is $(1,0)$-robust with $z\equiv b$ (\cref{lem:facts}(ii)) and ignores the
position of the fault; the constructions of \cref{sec:two,sec:layer,sec:assign} use it.

\begin{definition}\label{def:batches}
A \emph{decision tree} on $\Omega$ is a leaf $\leafT(b)$ with a bit $b$ or a node $\queryT(i,k)$
with $i\in\Omega$ and a map $k$ from $\bits$ to decision trees. Recursively,
$\evalT{\leafT(b)}(x)=b$, $\costT{\leafT(b)}(x)=0$,
$\evalT{\queryT(i,k)}(x)=\evalT{k(x_i)}(x)$ and $\costT{\queryT(i,k)}(x)=\costT{k(x_i)}(x)+1$; so
$\costT T(x)$ counts the queries on the path of $x$, a repeated query each time. For finite
$P\subseteq\Omega$, a word $y$ and $m\in\N$, $\TC(f,P,y,m)$ means that some tree $T$ has
$\evalT T(x)=f(x)$ and $\costT T(x)\le m$ for every $x$ with $\restr xP=\restr yP$.
Let $q\in\N$. A function $f\colon\words\Omega\to\bits$ lies in $\Bat1q$ if it depends on some
finite $U$ with $\card U\le q$. For $k\ge1$, $f\in\Bat{k+1}q$ if some finite $G\subseteq\Omega$ with
$\card G\le q$ has $x\mapsto f(\ovr xGw)$ in $\Bat k{q\tm\card G}$ for every $w\in\words G$; $G$ is
the \emph{first batch} and these functions are the \emph{residuals}. A function in $\Bat kq$ is
computable in $k$ \emph{batches}. For $R,h,r,N\in\N$, $\Feas(R,h,r,N)$ means that some $(h,r)$-robust
$f\colon\words{\nset N}\to\bits$ lies in $\Bat{(R\tm1)+1}{h+2r+1}$.
\end{definition}

For $R\ge1$ the index $(R\tm1)+1$ is $R$. Each residual chooses its next batch from the answers on
$G$, and the budget $h+2r+1$ is shared by all batches of one history. Batched functions are closed
under override: for $k\ge1$, if $f\in\Bat kq$, $G$ is finite and $v\in\words G$, then
$x\mapsto f(\ovr xGv)$ lies in $\Bat kq$ (\cref{lem:maps}(a), as a function in $\Bat kq$ is a
batched map with values in $\bits$, \cref{def:batchedmap}).

\begin{lemma}\label{lem:facts}
Let $h,r,k,q\in\N$.
\begin{enumerate}[label=(\roman*)]
\item If $\Omega$ is finite, $f$ is $(h,r)$-robust, $\card G\le h$ and $w\in\words G$, then
  $x\mapsto f(\ovr xGw)$ is $(h\tm\card G,r)$-robust.
\item For finite $V\subseteq\Omega$, $\maj Vk$ depends on $V$; if $\card V=2k+1$ and
  $\card{\{i\in V:x_i\ne b\}}\le k$, then $\maj Vk(x)=b$; if $\Omega$ is finite and
  $\card V=2(h+r)+1$, then $\maj V{h+r}$ is $(h,r)$-robust.
\item If $f\in\Bat{k+1}q$, then $\TC(f,\emptyset,y,q)$ for every word $y$, and some decision tree
  $T$ has $\evalT T=f$ and $\costT T(x)\le q$ for every word $x$.
\item Let $I$, $\Omega$ be finite, $\iota\colon I\to\Omega$ injective and $f\colon\words I\to\bits$
  $(h,r)$-robust. Then $x\mapsto f(x\circ\iota)$ is $(h,r)$-robust on $\words\Omega$.
\item If $\Feas(R,h,r,N)$, $R\le R'$ and $N\le N'$, then $\Feas(R',h,r,N')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $S$ and $b$ take the centre of $f$ for $G\cup S$; off $G\cup S$, $\ovr xGw$ agrees with $x$.
(ii) Count the ones in $V$; for robustness take $z\equiv b$, as the votes differing from $b$ lie in
$S$ or among the at most $r$ disagreements off $S$.
(iii) Reading a finite set $A$ first adds $\card A$ to the cost: if $\TC(f,P\cup A,y',m)$ for every
$y'$, then $\TC(f,P,y,\card A+m)$ for every $y$, by reading the coordinates of $A$ one at a time and
continuing with the tree for $y$ updated by the answers. Now induct on $k$. If $f$ depends on $U$
with $\card U\le q$, read $U$ and output from a leaf. For $k+1$ and the first batch $G$, the tree
that the induction hypothesis gives for the residual at $w=\restr{y'}G$ computes $f$ on the words
$x$ with $\restr xG=\restr{y'}G$, since then $\ovr xGw=x$; reading $G$ first gives cost
$\card G+(q\tm\card G)=q$. The tree for $y\equiv0$ computes $f$ on every word.
(iv) For $S\subseteq\Omega$ and $b$, let $z$ be the centre of $f$ for $S'=\iota^{-1}(S)$, with
$\card{S'}\le\card S$, and let $z'$ be $z_i$ at $\iota(i)$ and $0$ off $\iota(I)$. A disagreement of
$x\circ\iota$ with $z$ at $i\notin S'$ is one of $x$ with $z'$ at $\iota(i)\notin S$, so
$\dOff{S'}{x\circ\iota}z\le\dOff Sx{z'}$.
(v) Let $f$ witness $\Feas(R,h,r,N)$ and $\iota\colon\nset N\to\nset{N'}$ be the inclusion. The
function $x\mapsto f(x\circ\iota)$ is computed with the same budget in as many batches, each batch
replaced by its image under $\iota$, since an override of $x$ on $\iota(G)$ is an override of
$x\circ\iota$ on $G$ (\cref{lem:maps}(a)); an empty first batch adds a batch, as $\ovr x\emptyset v=x$
(\cref{lem:maps}(c)); and (iv) gives robustness.
\end{proof}

\section{The cost of reading one bit}\label{sec:cost}


Majority on a set $V$ of $2(h+r)+1$ cells stores a bit $b$ robustly without using the position of
the faults: the writer puts $b$ everywhere, and at most $h+r$ cells of $V$ can show $\nb b$
(\cref{lem:facts}(ii)). On $2(h+r)$ cells no reader works. An unknown error can be treated as a
known fault (\cref{lem:add-zero}); split the cells into two sets $X$ and $Y$ of at most $h+r$ cells
each, and the centre for $b=0$ with faults on $X$ and the centre for $b=1$ with faults on $Y$
combine into two words that agree on the cells read (\cref{lem:support}). An adaptive reader pays differently for the two error budgets. Each known
fault costs one query: an adversary answers $0$ to every newly read cell and declares it faulty,
which uses up the budget $h$ one query at a time. The unknown errors cost $2r+1$ queries: once the
fault set is fixed, two centres for opposite bits are both within reach, and an adversary keeps both
alive by spending at most $r$ errors on each side (\cref{lem:adversary}). The section proves the following theorem except for part (c).

\begin{theorem}\label{thm:query}
Let $\Omega$ be a finite set and $h,r,q\in\N$.
\begin{enumerate}[label=(\alph*)]
\item There are $U\subseteq\Omega$ with $\card U\le q$ and an $(h,r)$-robust
  $f\colon\words\Omega\to\bits$ depending on $U$ if and only if $2(h+r)+1\le\min\{q,\card\Omega\}$.
\item If a decision tree $T$ on $\Omega$ has $\costT T(x)\le q$ for every $x\in\words\Omega$ and
  $\evalT T$ is $(h,r)$-robust, then $h+2r+1\le q$.
\item If $h+2^h(2r+1)\le\card\Omega$, then some decision tree $T$ on $\Omega$ has
  $\costT T(x)\le h+2r+1$ for every $x\in\words\Omega$, and $\evalT T$ is $(h,r)$-robust.
\item For every $n\ge1$, the triangle tree $\triT n$ on $\Tri(n)$ (\cref{def:triangle}) has $\costT{\triT n}(x)=n$ for
  every $x\in\words{\Tri(n)}$, $\evalT{\triT n}$ is $(n\tm1,0)$-robust, and
  $2\card{\Tri(n)}=n(n+1)$.
\end{enumerate}
\end{theorem}

Part (d) attains the bound of (b) for $r=0$ on $n(n+1)/2$ coordinates.

\subsection{One batch}\label{sec:cost-support}

\begin{lemma}\label{lem:add-zero}
Let $\Omega$ be finite, $h,r\in\N$ and $f\colon\words\Omega\to\bits$ $(h,r)$-robust. Then $f$ is
$(h+r,0)$-robust.
\end{lemma}

\begin{proof}
Let $\card S\le h+r$ and $b$ a bit. Choose $S_1\subseteq S$ with $\card{S_1}=\min\{h,\card S\}$ and a
centre $z$ of $f$ for $S_1$ and $b$. If $\dOff Sxz=0$, every $i\notin S_1$ with $x_i\ne z_i$ lies in
$S\setminus S_1$, which has at most $r$ elements; so $\dOff{S_1}xz\le r$ and $f(x)=b$.
\end{proof}

\begin{lemma}\label{lem:support}
Let $\Omega$ be finite, $h,r\in\N$, $U\subseteq\Omega$ and $f\colon\words\Omega\to\bits$
$(h,r)$-robust and depending on $U$. Then $2(h+r)+1\le\card U$.
\end{lemma}

\begin{proof}
By \cref{lem:add-zero}, $f$ is $(k,0)$-robust with $k=h+r$. Suppose $\card U\le2k$. Choose
$X\subseteq U$ with $\card X=\min\{k,\card U\}$ and put $Y=U\setminus X$, so $\card Y\le k$.
Robustness at $(X,0)$ gives $z_0$ and at $(Y,1)$ gives $z_1$. Let $x$ equal $z_1$ on $X$ and $z_0$
elsewhere; then $\dOff X{x}{z_0}=0$ and $f(x)=0$. Let $x'$ equal $x$ on $U$ and $z_1$ off $U$; then
$f(x')=f(x)$, as $f$ depends on $U$. Off $Y$ the word $x'$ equals $z_1$, on $X$ as $x$ does and off
$U$ by definition; so $\dOff Y{x'}{z_1}=0$ and $f(x')=1$, a contradiction.
\end{proof}

\begin{proof}[Proof of \cref{thm:query}(a)]
If $U$ and $f$ exist, \cref{lem:support} gives $2(h+r)+1\le\card U$, and $\card U\le q$,
$\card U\le\card\Omega$. Conversely, choose $V\subseteq\Omega$ with $\card V=2(h+r)+1$; then $U=V$
and $f=\maj V{h+r}$ qualify by \cref{lem:facts}(ii).
\end{proof}

In particular, for all $h,r,N\in\N$, $\Feas(1,h,r,N)$
holds if and only if $h=0$ and $2r+1\le N$, since by (a) with $\Omega=\nset N$ and $q=h+2r+1$ it
holds if and only if $2(h+r)+1\le\min\{h+2r+1,N\}$.

\subsection{The adversary}\label{sec:cost-adversary}

For $A\subseteq\Omega$ and words $x,y$, the word $\mix_A(x,y)$ equals $y$ on $A$ and $x$ off $A$.

\begin{lemma}\label{lem:adversary}
Let $\Omega$ be finite, $P\subseteq\Omega$, $p,c_0,c_1$ words, $r\in\N$ and
$f\colon\words\Omega\to\bits$ such that $f(x)=0$ for every $x$ with $\restr xP=\restr pP$ and
$\dOff P{x}{c_0}\le r$, and $f(x)=1$ for every $x$ with $\restr xP=\restr pP$ and
$\dOff P{x}{c_1}\le r$. If $T$ is a decision tree with $\evalT T(x)=f(x)$ for every $x$ with
$\restr xP=\restr pP$, then some $x$ with $\restr xP=\restr pP$ has $2r+1\le\costT T(x)$.
\end{lemma}

\begin{proof}
Let $d_\epsilon$ equal $p$ on $P$ and $c_\epsilon$ off $P$, for $\epsilon=0,1$. The adversary walks
down $T$ from the root and keeps two disjoint error sets $A_0,A_1$ with $\card{A_0},\card{A_1}\le r$,
both empty at the start. At a node $\queryT(i,k)$: if $i\in A_0$ or $d_0(i)=d_1(i)$, the walk
continues at $k(d_0(i))$; if $i\in A_1$, at $k(d_1(i))$. Otherwise $i\notin A_0\cup A_1$ and
$d_0(i)\ne d_1(i)$. If $\card{A_0}<r$, the adversary adds $i$ to $A_0$ and continues at $k(d_0(i))$;
else if $\card{A_1}<r$, it keeps $A_0$, adds $i$ to $A_1$ and continues at $k(d_1(i))$. If both
budgets are exhausted, the walk stops at this node.

Let $A_0,A_1$ be the sets at the end of the walk, $x_0=\mix_{A_1}(d_0,d_1)$ and
$x_1=\mix_{A_0}(d_1,d_0)$. Since the sets only grow and stay disjoint, at every node passed both words
carry at $i$ the bit by which the walk continued, so both follow the walk. Both agree with $p$ on $P$,
as $d_0=d_1=p$ there; off $P$, $x_0$ differs from $c_0$ only inside $A_1$ and $x_1$ from $c_1$ only
inside $A_0$, so $f(x_0)=0$ and $f(x_1)=1$. If the walk ended at a leaf, the two words would receive
the same output of $T$, which is impossible, as $\evalT T=f$ on both and $f(x_0)\ne f(x_1)$. So
the walk stopped with $\card{A_0}=\card{A_1}=r$.
Each element of $A_0\cup A_1$ was added at its own node of the walk, and the node where the walk
stopped is one more query on the path of $x_0$; hence $2r+1\le\costT T(x_0)$.
\end{proof}

\begin{lemma}\label{lem:restriction}
Let $\Omega$ be finite, $h,r\in\N$ and $f\colon\words\Omega\to\bits$ $(h,r)$-robust.
\begin{enumerate}[label=(\alph*)]
\item Let $\card S\le h$, $p$ a word and $T$ a decision tree with $\evalT T(x)=f(x)$ for every $x$
  with $\restr xS=\restr pS$. Then some $x$ with $\restr xS=\restr pS$ has $2r+1\le\costT T(x)$.
\item Let $\card X\le h$ and $\card Y\le h$. There is a word $p$ such that for every decision tree $T$
  with $\evalT T(x)=f(x)$ for every $x$ with $\restr x{X\cup Y}=\restr p{X\cup Y}$ some such $x$ has
  $2r+1\le\costT T(x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Take the centres $c_0,c_1$ of $f$ at $(S,0)$ and $(S,1)$ and apply \cref{lem:adversary} with
$P=S$. (b) Take $z_0$ at $(X,0)$, $z_1$ at $(Y,1)$, and let $p$ equal $z_1$ on $X$ and $z_0$ off $X$.
Let $\restr x{X\cup Y}=\restr p{X\cup Y}$. Every $i\notin X$ with $x_i\ne z_{0,i}$ lies outside $Y$,
since $x=p=z_0$ on $Y\setminus X$, so $\dOff X{x}{z_0}\le\dOff{X\cup Y}{x}{z_0}$; likewise every
$i\notin Y$ with $x_i\ne z_{1,i}$ lies outside $X$, since $x=p=z_1$ on $X$, so
$\dOff Y{x}{z_1}\le\dOff{X\cup Y}{x}{z_1}$. Hence \cref{lem:adversary} applies with
$P=X\cup Y$, $c_0=z_0$ and $c_1=z_1$.
\end{proof}

Part (b) is used in \cref{sec:two} to bound the first batch.

\begin{proof}[Proof of \cref{thm:query}(b)]
Fix an $(h,r)$-robust $f$. We show by induction on a tree $T$: for every $S$ with $\card S\le h$, if
$\evalT T(x)=f(x)$ for every $x$ vanishing on $S$, then some $x$ vanishing on $S$ has
$(h\tm\card S)+2r+1\le\costT T(x)$. For a leaf, \cref{lem:restriction}(a) with $p\equiv0$ gives a word
of cost at least $2r+1>0$, which is impossible, so the claim holds. Let $T=\queryT(i,k)$. If
$\card S=h$, \cref{lem:restriction}(a) with $p\equiv0$ gives the word. If $i\in S$, every word
vanishing on $S$ moves to $k(0)$, so $\evalT{k(0)}=f$ on these words, and the induction hypothesis
for $k(0)$ and $S$ gives $x$ with $(h\tm\card S)+2r+1\le\costT{k(0)}(x)<\costT T(x)$. If $i\notin S$
and $\card S<h$, put $S'=S\cup\{i\}$, so $\card{S'}=\card S+1\le h$; the words vanishing on $S'$ move
to $k(0)$, and the induction hypothesis for $k(0)$ and $S'$ gives $x$ vanishing on $S'$ with
$(h-\card S-1)+2r+1\le\costT{k(0)}(x)=\costT T(x)-1$.

Now let $T_0$ be as in (b) and $f=\evalT{T_0}$. The claim for $T=T_0$ and $S=\emptyset$ gives $x$
with $h+2r+1\le\costT{T_0}(x)\le q$.
\end{proof}

Part (c) is proved in \cref{sec:two}, after the construction of \cref{thm:two}(a): the two-batch
function constructed there is computed by a tree of cost $h+2r+1$ (\cref{lem:facts}(iii)).

For $r\ge1$ the robust functions on the least support are rigid, and for $h,r\ge1$ an optimal tree
needs one more cell.

\begin{proposition}\label{prop:min-support}
Let $\Omega$ be finite and $h,r\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $r\ge1$, $\card\Omega=2h+2r+1$ and $f\colon\words\Omega\to\bits$ is $(h,r)$-robust, then
  some word $z$ has $f(x)=\ind{h+r<\dOff\emptyset xz}$ for every word $x$.
\item If $h,r\ge1$ and $T$ is a decision tree on $\Omega$ with $\costT T(x)\le h+2r+1$ for every
  $x\in\words\Omega$ and $\evalT T$ $(h,r)$-robust, then $2h+2r+2\le\card\Omega$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Call $z$ a $b$-centre for $S$ if $f(x)=b$ whenever $\dOff Sxz\le r$. First, if $z_0$ is a
$0$-centre for $S$, $z_1$ a $1$-centre for $T$, at most $2r+1$ cells lie outside $S\cup T$ and
$p\notin S\cup T$, then $z_{1,p}\ne z_{0,p}$. Otherwise the set $D$ of cells outside $S\cup T$ where
$z_0$ and $z_1$ differ misses $p$ and has at most $2r$ elements; take $A\subseteq D$ with
$\card A=\min\{r,\card D\}$, and let $x$ equal $z_1$ on $A\cup S$ and $z_0$ elsewhere. Then
$\dOff S{x}{z_0}\le\card A\le r$, and off $T$ the word $x$ differs from $z_1$ only inside
$D\setminus A$, so $\dOff T{x}{z_1}\le r$; hence $f(x)$ is both $0$ and $1$.

Next, let $S,S'$ have $h$ elements each with $\card{S\cup S'}\le h+1$, let $z,z'$ be $0$-centres
for $S,S'$ and $p\notin S\cup S'$. As $\card\Omega-(h+2)\ge h$, some $T$ with $\card T=h$ avoids
$S\cup S'\cup\{p\}$; a $1$-centre $y$ for $T$ leaves $2r+1$ cells outside $S\cup T$ and outside
$S'\cup T$, so the first step gives $z_p\ne y_p\ne z'_p$, that is, $z_p=z'_p$. Exchanging one
element at a time, by induction on $\card{S\setminus S'}$, any two $0$-centres for sets of size $h$
agree at every cell outside both sets. Let $z_p$ be the value at $p$ of a $0$-centre for any set of
size $h$ that avoids $p$. Then every $0$-centre for a set $S$ of size $h$ equals $z$ off $S$, and
by the first step every $1$-centre for a set $T$ of size $h$ equals $\nb z$, the word with entries
$1-z_p$, off $T$.

Let $x$ be a word. If $\dOff\emptyset xz\le h+r$, choose $S$ of size $h$ that contains all but at
most $r$ of the cells where $x\ne z$; a $0$-centre for $S$ equals $z$ off $S$, so it is within $r$ of
$x$ off $S$ and $f(x)=0$. Otherwise $\dOff\emptyset x{\nb z}=\card\Omega-\dOff\emptyset xz\le h+r$,
and the same argument with $\nb z$ and a $1$-centre gives $f(x)=1$.

(b) The function $\evalT T$ depends on $\Omega$, so \cref{lem:support} gives
$2h+2r+1\le\card\Omega$. Suppose equality holds, and take $z$ from (a). Then $\evalT T(x)=0$ when
$\dOff\emptyset xz\le h+r$, and $\evalT T(x)=1$ when $\dOff\emptyset x{\nb z}\le h+r$, as then
$\dOff\emptyset xz\ge h+r+1$. \Cref{lem:adversary} with $P=\emptyset$, $c_0=z$, $c_1=\nb z$ and the
radius $h+r$ gives a word $x$ with $2(h+r)+1\le\costT T(x)\le h+2r+1$, against $h\ge1$.
\end{proof}

\subsection{The triangle}\label{sec:cost-triangle}

\begin{definition}\label{def:triangle}
Let $\Tri(n)=\{(i,j)\in\N^2 : j\le i<n\}$. For $m\in\N$ and $(i,j)\in\Tri(n)$ the tree
$\triF nm ij$ queries $(i,j)$; for $m=0$ it outputs the bit $b$ read, and for $m+1$ it continues
with $\triF nm{i+1}{j+b}$ if $i+1<n$ and outputs $b$ otherwise. The \emph{triangle tree} is
$\triT n=\triF n{n-1}00$ for $n\ge1$ and $\triT0=\leafT(0)$.
\end{definition}

On $\Tri(n)$ the tree $\triT n$ walks down one row per query, moving right exactly when it reads a
$1$, and outputs the bit it reads in row $n-1$. To defend the bit $b$ against a fault set $S$, the
writer computes a backward family of unsafe columns. In the last row the unsafe columns are the faulty
cells; in an earlier row a faulty cell is charged as unsafe only when the next row has an unsafe column.

\begin{proof}[Proof of \cref{thm:query}(d)]
By induction on $m$, $\triF nmij$ has cost $m+1$ on every word when $i+m+1=n$, so
$\costT{\triT n}(x)=n$; and row $i$ of $\Tri(n)$ has $i+1$ elements, so $2\card{\Tri(n)}=n(n+1)$ by
induction on $n$.

Unsafe columns. For $S\subseteq\Tri(n)$ and $i\in\N$ let $\rowSet(S,i)=\{j:(i,j)\in S\}$, and
define $\badSet(S,m,i)\subseteq\N$ by $\badSet(S,0,i)=\rowSet(S,i)$ and, with
$B'=\badSet(S,m,i+1)$, $\badSet(S,m+1,i)=\emptyset$ if $B'=\emptyset$ and
\[
\badSet(S,m+1,i)=\rowSet(S,i)\cup\{j\in B' : j+1\in B'\}\quad\text{otherwise.}
\]
For a nonempty finite $B\subseteq\N$, the set $\{j\in B:j+1\in B\}$ misses $\max B$ and so has fewer
than $\card B$ elements. Write $S_{\ge i}$ and $S_{=i}$ for the sets of $(i',j)\in S$ with $i'\ge i$,
respectively $i'=i$; then $\card{S_{\ge i}}=\card{S_{=i}}+\card{S_{\ge i+1}}$ and
$\card{\rowSet(S,i)}\le\card{S_{=i}}$. By induction on $m$, if $\badSet(S,m,i)\ne\emptyset$ then
\begin{equation*}
\card{\badSet(S,m,i)}+m\le\card{S_{\ge i}}.
\end{equation*}
For $m=0$ this is $\card{\rowSet(S,i)}\le\card{S_{=i}}$. For $m+1$, $B'=\badSet(S,m,i+1)$ is nonempty,
the induction hypothesis gives $\card{B'}+m\le\card{S_{\ge i+1}}$, and
$\card{\badSet(S,m+1,i)}\le\card{S_{=i}}+\card{B'}-1$; adding, the left side is at most
$\card{S_{=i}}+\card{S_{\ge i+1}}=\card{S_{\ge i}}$.

Robustness. Let $\card S\le n-1$ and $b$ a bit. Let $z(i,j)=1$ if and only if
$j\in\badSet(S,n-i-2,i+1)$, for $i+1<n$, and $z(n-1,j)=b$. Let $\dOff S{x}{z}\le0$, that is, $x=z$ off
$S$. We show by induction on $m$: if $i+m+1=n$ and $j\notin\badSet(S,m,i)$, then
$\evalT{\triF nmij}(x)=b$. For $m=0$, $i=n-1$ and $j\notin\rowSet(S,i)$, so $(i,j)\notin S$ and the
bit read is $x(i,j)=z(i,j)=b$. For $m+1$, $i+1<n$ and the walk continues at $(i+1,j+x(i,j))$, so we
need $j+x(i,j)\notin B'=\badSet(S,m,i+1)$. This is clear if $B'=\emptyset$. Otherwise
$j\notin\badSet(S,m+1,i)\supseteq\rowSet(S,i)$, so $(i,j)\notin S$ and $x(i,j)=z(i,j)$, which is $1$ exactly when $j\in B'$, as
$n-i-2=m$. If $j\in B'$, the walk goes to $j+1$, and $j+1\notin B'$ because $j$ is not in
$\{j'\in B':j'+1\in B'\}\subseteq\badSet(S,m+1,i)$. If $j\notin B'$, it stays at $j$. Finally
$0\notin\badSet(S,n-1,0)$: otherwise the displayed bound gives $1+(n-1)\le\card S\le n-1$. The claim
at $(0,0)$ gives $\evalT{\triT n}(x)=b$.
\end{proof}

\section{Two batches force disjoint voting blocks}\label{sec:two}


A two-batch reader first reads an address and then votes in a block chosen by the answer. Take
$h=r=1$, $\Omega=\nset7$, the address cell $0$ and the blocks $V_0=\{1,2,3\}$, $V_1=\{4,5,6\}$, and
let $f(x)=\maj{V_{x_0}}1(x)$; this is the construction in the proof of \cref{thm:two}(a) with
$\card\Omega=7$. When the faulty cell is a vote $v\in V_0$ and $b$ is a bit, every word $z$ with
$z_0=1$ and $z_j=b$ for $j\in V_0\cup V_1$ is a centre: $f(x)=b$ whenever $\dOff{\{v\}}xz\le1$. A
word that the reader sends to $V_0$ differs from $z$ at $0$, so the error that selects the block pays
for the faulty vote. When the faulty cell is $0$, every word $z$ with $z_j=b$ for $j\in V_0\cup V_1$
has $f(x)=b$ whenever $\dOff{\{0\}}xz\le1$.
At the budget $h+2r+1$ and for
$h\ge1$ this layout is forced (\cref{thm:two}(b)): $h$ address cells and $2^h$ disjoint blocks of
$2r+1$ votes, read by majority after one sign word fixed for all addresses (\cref{thm:two}(c)).

\begin{theorem}\label{thm:two}
Let $\Omega$ be finite and $h,r\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Some $(h,r)$-robust $f\colon\words\Omega\to\bits$ lies in $\Bat2{h+2r+1}$ if and only if
  $h+2^h(2r+1)\le\card\Omega$.
\item Let $h\ge1$, let $f\colon\words\Omega\to\bits$ be $(h,r)$-robust, $G\subseteq\Omega$, and let
  $V_w\subseteq\Omega$ for $w\in\words G$ be such that $\card G+\card{V_w}\le h+2r+1$ and
  $x\mapsto f(\ovr xGw)$ depends on $V_w$ for every $w$. Then $\card G=h$; $\card{V_w}=2r+1$ and
  $V_w\cap G=\emptyset$ for every $w$; and $V_w\cap V_{w'}=\emptyset$ for all $w\ne w'$.
\item Under the hypotheses of (b), including $h\ge1$, some word $\sigma$ has
  $f(x)=\maj{V_{\restr xG}}r(x\oplus\sigma)$ for every word $x$, where $x\oplus\sigma$ is the word
  with entries $x_j\oplus\sigma_j$.
\end{enumerate}
\end{theorem}

The first step bounds the first batch in any number of batches.

\begin{lemma}\label{lem:first-batch}
Let $\Omega$ be finite, $k,h,r\in\N$ with $h\ge1$, $f\colon\words\Omega\to\bits$ $(h,r)$-robust and
$G\subseteq\Omega$ with $\card G\le h+2r+1$ such that $x\mapsto f(\ovr xGw)$ lies in
$\Bat{k+1}{(h+2r+1)\tm\card G}$ for every $w\in\words G$. Then $\card G\le h$.
\end{lemma}

\begin{proof}
Write $m=(h+2r+1)\tm\card G$ and suppose $\card G\ge h+1$. Choose $U\subseteq G$ with
$\card U=h+1$, $X\subseteq U$ with $\card X=h$, and $Y=U\setminus X$; then $\card Y=1\le h$. By
\cref{lem:restriction}(b) for $X,Y$ there is a word $p$ such that every tree computing $f$ on the
words $x$ with $\restr xU=\restr pU$ has cost at least $2r+1$ at one of them. By \cref{lem:facts}(iii)
each residual satisfies $\TC(x\mapsto f(\ovr xGw),\emptyset,y,m)$ for every $y$; as in the proof of
\cref{lem:facts}(iii), the tree for the residual at $w=\restr yG$ computes $f$ on the words that agree
with $y$ on $G$, so $\TC(f,G,y,m)$ for every $y$. Reading the coordinates of $G\setminus U$ first
(the first step of the proof of \cref{lem:facts}(iii), with $U\cup(G\setminus U)=G$) gives
$\TC(f,U,p,\card{G\setminus U}+m)$. The cost of this tree is at most
$(\card G-h-1)+(h+2r+1-\card G)=2r$ on every word that agrees with $p$ on $U$, a contradiction.
\end{proof}

\begin{proof}[Proof of \cref{thm:two}(b)]
Write $f_w(x)=f(\ovr xGw)$. Since $\card G+\card{V_w}\le h+2r+1$, we have $\card G\le h+2r+1$ and the residual $f_w$
lies in $\Bat1{(h+2r+1)\tm\card G}$, so \cref{lem:first-batch} with $k=0$ gives $\card G\le h$.

Step 1 (the residuals depend on $V_w\setminus G$). If $x,y$ agree on $V_w\setminus G$, then
$\ovr xGw$ and $\ovr yGw$ agree on $V_w$, both being $w$ on $G$; since overriding twice on $G$ with
$w$ is overriding once, $f_w(x)=f_w(\ovr xGw)=f_w(\ovr yGw)=f_w(y)$.

Step 2 (sizes). By \cref{lem:facts}(i), $f_w$ is $(h-\card G,r)$-robust, and by Step 1 and
\cref{lem:support},
\[
2(h-\card G+r)+1\le\card{V_w\setminus G}\le\card{V_w}\le h+2r+1-\card G .
\]
Hence $h-\card G\le0$, so $\card G=h$; then $2r+1\le\card{V_w\setminus G}\le\card{V_w}\le2r+1$, so
$\card{V_w}=2r+1$ and $V_w\setminus G=V_w$, that is, $V_w\cap G=\emptyset$.

Step 3 (disjointness). Let $w\ne w'$ and suppose $v\in V_w\cap V_{w'}$; then $v\notin G$.
Choose $i\in G$ with $w_i\ne w'_i$. The set $S_0=(G\setminus\{i\})\cup\{v\}$ has at most $h$
elements; let $d_0$ be a centre of $f$ for $S_0$ and the bit $0$. As $w_i\ne w'_i$, one of them
equals $d_0(i)$; call that address $u$, so $u_i=d_0(i)$ and $v\in V_u$, $\card{V_u}=2r+1$,
$V_u\cap G=\emptyset$.

Let $c_1$ be a centre of $f$ for $G$ and the bit $1$. Split the $2r$ elements of
$V_u\setminus\{v\}$ into $R_1$ and $R_2$ with $r$ elements each. Let $y$ equal $c_1$ on
$R_1\cup\{v\}$ and $d_0$ elsewhere, and define
\[
x=\ovr yGu,\qquad x'_j=\begin{cases}u_j,&j\in G,\\ y_j,&j\in V_u,\\ (c_1)_j,&\text{otherwise.}\end{cases}
\]
At $i$ the word $x$ equals $u_i=d_0(i)$, and off $G$ it equals $y$, which differs from $d_0$ only on
$R_1\cup\{v\}$; so $x$ differs from $d_0$ off $S_0$ only inside $R_1$, $\dOff{S_0}x{d_0}\le r$ and
$f(x)=0$. Off $G$ the word $x'$ equals $c_1$ except on $V_u$, where it equals $y$, which is $c_1$ on
$R_1\cup\{v\}$; so $x'$ differs from $c_1$ off $G$ only inside $R_2$, $\dOff G{x'}{c_1}\le r$ and
$f(x')=1$. Both words equal $u$ on $G$, so $f(x)=f_u(x)$ and $f(x')=f_u(x')$, and they agree on
$V_u$; since $f_u$ depends on $V_u$, $f(x)=f(x')$, a contradiction.
\end{proof}

\begin{proof}[Proof of \cref{thm:two}(a)]
Suppose $f\in\Bat2{h+2r+1}$ is $(h,r)$-robust. If $h=0$, then $f$ depends on $\Omega$, and
\cref{lem:support} gives $2r+1\le\card\Omega$, which is $h+2^h(2r+1)\le\card\Omega$. If $h\ge1$,
the first batch $G$ has $\card G\le h+2r+1$, and each residual depends on a set $V_w$ with
$\card{V_w}\le(h+2r+1)\tm\card G$, so $\card G+\card{V_w}\le h+2r+1$. By (b) the sets $G$ and
$V_w$, $w\in\words G$, are pairwise disjoint, with sizes $h$ and $2r+1$, so their union has
$h+2^h(2r+1)\le\card\Omega$ elements.

Conversely, let $h+2^h(2r+1)\le\card\Omega$. Choose $G\subseteq\Omega$ with $\card G=h$ and an
injection $e\colon\words G\times\nset{2r+1}\to\Omega\setminus G$, possible since
$2^h(2r+1)\le\card\Omega-h$. Put $V_w=e(\{w\}\times\nset{2r+1})$; these sets have $2r+1$ elements,
avoid $G$ and are pairwise disjoint. Let $f(x)=\maj{V_{\restr xG}}r(x)$. Since $\ovr xGw$ is $w$ on
$G$ and $x$ off $G$, and $\maj{V_w}r$ depends on $V_w$ (\cref{lem:facts}(ii)),
$f(\ovr xGw)=\maj{V_w}r(x)$. So $f\in\Bat2{h+2r+1}$, with first batch $G$ and residuals depending on
$V_w$, $\card{V_w}=2r+1=(h+2r+1)\tm h$.

Let $\card S\le h$ and $b$ a bit. Since $\card S\le\card G$,
\[
\sum_{w}\card{S\cap V_w}\le\card{S\setminus G}\le\card{G\setminus S},
\]
the first since the sets $S\cap V_w$ are pairwise disjoint and contained in $S\setminus G$, the
second since $\card{S\setminus G}+\card{S\cap G}=\card S\le\card G=\card{G\setminus S}+\card{G\cap S}$.
Hence there is an injection $\varphi$ from
the pairs $(w,j)$ with $j<\card{S\cap V_w}$ into $G\setminus S$: each faulty vote is charged to a
non-faulty address cell. For $g\in G$ let $\kappa(g)=w$ if $g=\varphi(w,j)$ and $\kappa(g)\equiv0$
if $g$ is not in the image, and let the centre be
\[
z_g=1-\kappa(g)_g\ (g\in G),\qquad z_j=b\ (j\notin G).
\]
Let $\dOff Sxz\le r$, let $T$ be the set of $j\notin S$ with $x_j\ne z_j$ and $w=\restr xG$. Each
$\varphi(w,j)$ lies in $G\setminus S$, where $x$ equals $w$ and $z$ equals $1-w$, so it lies in $T$;
these $\card{S\cap V_w}$ cells lie in $G$, hence outside $T\cap V_w$, and so
$\card{S\cap V_w}+\card{T\cap V_w}\le\card T\le r$. A vote $j\in V_w$ with $x_j\ne b$ lies in
$S\cap V_w$ or, as $z_j=b$ off $G$, in $T\cap V_w$. At most $r$ votes of $V_w$ differ from $b$,
and \cref{lem:facts}(ii) gives $f(x)=\maj{V_w}r(x)=b$.
\end{proof}

The construction attains the bound of \cref{thm:query}(b): for finite $\Omega$ with
$h+2^h(2r+1)\le\card\Omega$ and $q\in\N$, some decision tree $T$ on $\Omega$ with $\costT T(x)\le q$
for every $x$ has $\evalT T$ $(h,r)$-robust if and only if $h+2r+1\le q$, by \cref{thm:query}(b)
and, conversely, by (a) and \cref{lem:facts}(iii); so $h+2r+1$ is the least such $q$. Likewise, if
$2(h+r)+1\le\card\Omega$, then $2(h+r)+1$ is the least $q$ for which some $(h,r)$-robust $f$ depends
on a set of at most $q$ coordinates (\cref{thm:query}(a)); and by (a) with $\Omega=\nset N$,
$\Feas(2,h,r,N)$ holds if and only if $h+2^h(2r+1)\le N$, so $h+2^h(2r+1)$ is the least such $N$.

\begin{proof}[Proof of \cref{thm:query}(c)]
This is the converse just proved, at $q=h+2r+1$.
\end{proof}

\begin{proof}[Proof of \cref{thm:two}(c)]
By (b), $\card G=h$ and $\card{V_w}=2r+1$. Let $z^0,z^1$ be centres of $f$ for $G$ and
the bits $0,1$, and put $\sigma=z^0$.

Step 1. If $y$ differs from $z^b$ in at most $r$ cells of $V_w$, then $f(\ovr yGw)=b$.
Indeed, let $y'$ equal $y$ on $V_w$ and $z^b$ off $V_w$; then $f(\ovr yGw)=f(\ovr{y'}Gw)$ by
dependence on $V_w$, and off $G$ the word $\ovr{y'}Gw$ differs from $z^b$ only at cells of $V_w$
where $y\ne z^b$, so $f(\ovr{y'}Gw)=b$.

Step 2. For every $w$, $z^1_j=1-z^0_j$ for all $j\in V_w$. Otherwise the set $D$ of
$j\in V_w$ with $z^0_j\ne z^1_j$ has at most $2r$ elements. Take $A\subseteq D$ with
$\card A=\min\{r,\card D\}$ and let $y$ be $z^1$ on $A$ and $z^0$ elsewhere. In $V_w$ the word $y$
differs from $z^0$ only on $A$ and from $z^1$ only on $D\setminus A$, which has at most $r$
elements; by Step 1, $f(\ovr yGw)$ is both $0$ and $1$.

Step 3. Let $x$ be a word and $w=\restr xG$, so that $f(x)=f(\ovr xGw)$, and
$\maj{V_w}r(x\oplus z^0)=1$ exactly when more than $r$ cells of $V_w$ have $x_j\ne z^0_j$. If at
most $r$ do, Step 1 gives $f(x)=0$. Otherwise at most $(2r+1)-(r+1)=r$ cells of $V_w$ have
$x_j=z^0_j$, which by Step 2 are the cells with $x_j\ne z^1_j$, and Step 1 gives $f(x)=1$.
\end{proof}

\section{Packing the first answers}\label{sec:pack}


This section proves the lower bound of \cref{thm:least}. Let $f$ be $(h,r)$-robust and computable in
$R$ batches with budget $h+2r+1$, with first batch $G$. Under each first answer $w$ the residual tree
yields a set $U_w\supseteq G$ of $h+1$ coordinates; the sets $U_w\setminus G$ are distinct by
\cref{lem:adversary}, a binomial bound limits $\card G$, and iterating on one residual gives
\cref{prop:packing}. The paragraph on the exponent set after it turns this into the exponent of
\cref{thm:least}.

In this section $\Omega$ is finite. For $i\in\Omega$ and a bit $b$, $\ovr yib$ is the override of
$y$ on $\{i\}$ by $b$. For $G\subseteq\Omega$ and $u\in\words G$, $\cube(G,u)$ is the word equal to
$u$ on $G$ and to $0$ off $G$.

\begin{proposition}\label{prop:packing}
\begin{enumerate}[label=(\alph*)]
\item Let $L,k\in\N$ with $\card\Omega\le2^L$. For all $h,r\in\N$ and every $(h,r)$-robust
  $f\colon\words\Omega\to\bits$ in $\Bat{k+1}{h+2r+1}$, $h+1\le(L+1)^k$.
\item Let $R,h,r\in\N$. If $f\colon\words\Omega\to\bits$ is $(h,r)$-robust and lies in
  $\Bat{(R\tm1)+1}{h+2r+1}$, then $h+1\le(\clog{\card\Omega}+1)^{R\tm1}$. If $\Feas(R,h,r,N)$, then
  $h+1\le(\clog N+1)^{R\tm1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $f\colon\words\Omega\to\bits$, $G\subseteq\Omega$, $y$ a word and $m,n\in\N$.

Extraction. If $\card G<\card\Omega$ and $\TC(f,G,y,m+1)$, then there is $i\notin G$ with
$\TC(f,G\cup\{i\},\ovr yib,m)$ for both bits $b$. We induct on the tree $T$ that computes $f$ with
cost at most $m+1$ on the words $x$ with $\restr xG=\restr yG$, for all $y$. If $T=\leafT(c)$, any
$i\notin G$ serves, the leaf having cost $0$. If $T=\queryT(j,k)$ with $j\in G$, every such $x$ has
$x_j=y_j$, so $k(y_j)$ computes $f$ there with cost at most $m$, and the induction hypothesis for
$k(y_j)$ applies. If $j\notin G$, take $i=j$: a word that agrees with $\ovr yjb$ on $G\cup\{j\}$ has
$x_j=b$, so $k(b)$ computes $f$ on it with cost at most $m$. By induction on $n$ it follows that if
$\card G+n<\card\Omega$ and $\TC(f,G,y,m+n+1)$, then there are $U\supseteq G$ with
$\card U=\card G+n+1$, $v\in U\setminus G$ and a word $y'$ that agrees with $y$ on $G$ such that
$\TC(f,U,\ovr{y'}vb,m)$ for both bits $b$: for $n=0$ take $U=G\cup\{i\}$, $v=i$ and $y'=y$; for
$n+1$, extract $i\notin G$ with $\TC(f,G\cup\{i\},\ovr yi0,m+n+1)$ and apply the case $n$ to
$G\cup\{i\}$ and $\ovr yi0$, which agrees with $y$ on $G$.

Collision. Let $f$ be $(h,r)$-robust, $G\subseteq U\subseteq\Omega$ with $\card U=h+1$ and
$u\ne u'$ in $\words G$. Then there are no $v,v'\in U\setminus G$ and words $y,y'$ with
$y_j=\cube(G,u)_j$ and $y'_j=\cube(G,u')_j$ for every $j\in G$ such that $\TC(f,U,\ovr yvb,2r)$ and
$\TC(f,U,\ovr{y'}{v'}b,2r)$ for both bits $b$. Suppose they exist, and choose $i\in G$ with
$u_i\ne u'_i$. Robustness for $U\setminus\{i\}$, of size $h$, and the bit $0$ gives a word $c_0$ with
$f(x)=0$ whenever $\dOff{U\setminus\{i\}}x{c_0}\le r$. The bit $c_0(i)$ equals $u_i$ or $u'_i$; the
two cases are symmetric, and we assume $u_i=c_0(i)$ and use $v$ and $y$. Robustness for
$U\setminus\{v\}$ and the bit $1$ gives $c_1$ with $f(x)=1$ whenever
$\dOff{U\setminus\{v\}}x{c_1}\le r$. Let $p=\ovr yv{c_1(v)}$ and let $T$ compute $f$ with cost at
most $2r$ on the words $x$ with $\restr xU=\restr pU$; it exists by hypothesis with $b=c_1(v)$. If $x_j=c_j$ for a coordinate $j$ and a word
$c$, then $\dOff{U\setminus\{j\}}xc\le\dOff Uxc$, since a coordinate off $U\setminus\{j\}$ that is
not off $U$ is $j$, where $x$ and $c$ agree. Such an $x$ has $x_i=y_i=u_i=c_0(i)$, as $i\in G$ and
$v\notin G$, and $x_v=c_1(v)$; so $\dOff Ux{c_0}\le r$ implies $f(x)=0$ and $\dOff Ux{c_1}\le r$
implies $f(x)=1$. \Cref{lem:adversary} with the set $U$, the word $p$ and the centres $c_0,c_1$
gives such an $x$ with $\costT T(x)\ge2r+1$, a contradiction. Only the pair whose answer agrees with
$c_0$ at $i$ is used, so the last cells $v$ and $v'$ of the two answers need not be equal.

First batch. Let $k\in\N$, let $f$ be $(h,r)$-robust and $G\subseteq\Omega$ with
$\card G\le h$ be such that $x\mapsto f(\ovr xGw)$ lies in $\Bat{k+1}{h+2r+1-\card G}$ for every
$w\in\words G$. Then $2^{\card G}\le\binom{\card\Omega-\card G}{h-\card G+1}$. Indeed, $f$ depends
on $\Omega$, so \cref{lem:support} gives $2(h+r)+1\le\card\Omega$. For a word $y$,
\cref{lem:facts}(iii) gives a tree that computes the residual at $w=\restr yG$ with cost at most
$h+2r+1-\card G$; as $\ovr xGw=x$ whenever $\restr xG=\restr yG$, it computes $f$ on these words, so
$\TC(f,G,y,h+2r+1-\card G)$. Fix $w\in\words G$. As $\card G+(h-\card G)=h<\card\Omega$ and
$2r+(h-\card G)+1=h+2r+1-\card G$, extraction with $m=2r$, $n=h-\card G$
and $y=\cube(G,w)$ gives $U_w\supseteq G$ with $\card{U_w}=h+1$, $v_w\in U_w\setminus G$ and a word
$y_w$ that agrees with $\cube(G,w)$ on $G$ and has $\TC(f,U_w,\ovr{y_w}{v_w}b,2r)$ for both bits $b$.
If $U_w\setminus G=U_{w'}\setminus G$ with $w\ne w'$, then $U_w=U_{w'}$, against the collision
claim. So $w\mapsto U_w\setminus G$ maps the $2^{\card G}$ words $w$ injectively to the subsets of
size $h-\card G+1$ of the $\card\Omega-\card G$ coordinates outside $G$.

Proof of (a). Induction on $k$, for all $h$, $r$ and $f$. For $k=0$, $f$ depends on some
$U$ with $\card U\le h+2r+1$, and \cref{lem:support} gives $2(h+r)+1\le\card U$; so $h=0$ and
$h+1=1=(L+1)^0$. For $k+1$, if $h=0$ then $h+1=1\le(L+1)^{k+1}$. Let $h>0$ and let $G$ be a first
batch: $\card G\le h+2r+1$ and every residual lies in $\Bat{k+1}{h+2r+1\tm\card G}$.
\Cref{lem:first-batch} gives $a=\card G\le h$. By the first-batch claim, $\binom nj\le n^j$ and
$\card\Omega-a\le2^L$,
\[
  2^a\le\binom{\card\Omega-a}{h-a+1}\le(\card\Omega-a)^{h-a+1}\le2^{L(h-a+1)},
\]
so $a\le L(h-a+1)$. By \cref{lem:facts}(i) the residual at $w\equiv0$ is $(h-a,r)$-robust, and it
lies in $\Bat{k+1}{(h-a)+2r+1}$. The induction hypothesis gives $h-a+1\le(L+1)^k$, and
$h+1=a+(h-a+1)\le(L+1)(h-a+1)\le(L+1)^{k+1}$.

Proof of (b). Since $\card\Omega\le2^{\clog{\card\Omega}}$, (a) with $L=\clog{\card\Omega}$ and
$k=R\tm1$ gives the first bound; the second is the first for $\Omega=\nset N$.
\end{proof}

\paragraph{The exponent set.} For $R,h,r\in\N$ let
$\expSet(R,h,r)=\{t\in\N : h+2r+2\le2^t,\ h+1\le t^{R\tm1}\}$. For $R\ge2$ this set has a least
element, since it contains $h+2r+1$: $h+2r+1<2^{h+2r+1}$, and $h+1\le(h+2r+1)^{R-1}$ as $R-1\ge1$. For
$R\ge2$, its least element is the integer $g$ of \cref{thm:least}. If $g$ is the least element of
$\expSet(R,h,r)$ and $\Feas(R,h,r,N)$, then $g\le\clog N+1$: with $L=\clog N$, a witness $f$ depends
on $\nset N$, so \cref{lem:support} gives $2(h+r)+1\le N$ and $h+2r+2\le2N\le2^{L+1}$, while
\cref{prop:packing}(b) gives $h+1\le(L+1)^{R\tm1}$; so $L+1\in\expSet(R,h,r)$. Finally, for $R\ge2$
and $M=\max\{\logb(h+2r+2),(h+1)^{1/(R-1)}\}$ we have $1\le M\le g$, $g=\cl M$ and $g<M+1$.
Indeed, for $t\in\N$, $\logb(h+2r+2)\le t$ if and only if $h+2r+2\le2^t$, and $(h+1)^{1/(R-1)}\le t$
if and only if $h+1\le t^{R-1}$. So $M\ge\logb2=1$; $M\le g$ as $g\in\expSet(R,h,r)$, hence
$\cl M\le g$; and the integer $\cl M$ lies in $\expSet(R,h,r)$, so $g\le\cl M<M+1$.

For two batches the exact minimum $h+2^h(2r+1)$ of \cref{sec:two} can be set against $g$.

\begin{corollary}\label{cor:two-exponent}
For $h,r\in\N$ let $N_2(h,r)=h+2^h(2r+1)$.
\begin{enumerate}[label=(\alph*)]
\item If $g$ is the least element of $\expSet(2,h,r)$, then $\clog{N_2(h,r)}\le2g\tm1$.
\item If $g\ge4$ is even and $r\in\N$ satisfies $2r+1=2^g-g-1$, then $g$ is the least element of
  $\expSet(2,g-1,r)$ and $\clog{N_2(g-1,r)}=2g-1$.
\item Let $r\in\N$ and let $g(h)$ be the least element of $\expSet(2,h,r)$ for every $h\in\N$. Then
  $\clog{N_2(h,r)}/g(h)\to1$ as $h\to\infty$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) As $h+2r+2\le2^g$ and $h+1\le g$, and $h<2^h$,
$N_2(h,r)\le2^h(2r+2)\le2^{g-1}2^g$. (b) Here $h+2r+2=2^g-1$, so $g$ is the least $t$ with
$h+2r+2\le2^t$, and $h+1=g$. Since $2^{g-1}>g+1$ for $g\ge4$, $N_2(g-1,r)=g-1+2^{g-1}(2^g-g-1)$
exceeds $2^{2g-2}$, while (a) bounds its logarithm by $2g-1$. (c) For $h\ge2r+2$ one has
$h+2r+2\le2h<2^{h+1}$, so $g(h)=h+1$, and $h+1\le\clog{N_2(h,r)}\le h+\clog{(2r+2)}$.
\end{proof}

\section{Sharing coordinates without counting a fault twice}\label{sec:votes}


In the two-batch layout of \cref{sec:two} the blocks of votes are disjoint. The construction of
\cref{sec:layer} replaces them by overlapping copies of a vote scheme for fewer faults, one for each
answer to a new first batch. A cell in two copies would be charged once in each by bounds proved
copy by copy, and the copies may ask for different centre values there, while the writer has one
fault budget and writes one word. This section sets up an error calculus in which one word serves
all copies and every fault is charged once: \cref{lem:prepend} pays for a first batch,
\cref{lem:cores} gives private cores to heavily exposed copies, and \cref{prop:merge} combines them
with the lightly exposed ones.

\subsection{Vote maps and error bounds}\label{sec:votes-bounds}

In this section $\Omega$ is a set, and $U,B,G,S,T$ denote finite subsets of $\Omega$. For $w\in\N$ a
\emph{vote map} $\alpha$ with $w$ votes assigns to every word $x$ an injective map
$\alpha(x)\colon\nset w\to\Omega$; the coordinates $\alpha(x)_j$ are the \emph{votes} of $x$. For a
bit $b$ let
\begin{equation}\label{eq:err}
  \err(\alpha,x,b)=\card{\{j\in\nset w : x_{\alpha(x)_j}\ne b\}}\le w,
\end{equation}
and let $\mv(\alpha,r)(x)=\maj{\nset w}r\bigl((x_{\alpha(x)_j})_{j<w}\bigr)$ be the majority of the
votes (\cref{def:robust}). For $m\in\N$, the \emph{vote error bound} $\VEB(U,B,m,\alpha)$ holds if
for every $S$ and every bit $b$ there is a word $z$ with $z_i=b$ for all $i\in B$ such that for every
word $x$ and every $T$
\begin{equation}\label{eq:veb}
  x_i=z_i\text{ for all }i\in U\setminus(S\cup T)\ \Longrightarrow\
  \err(\alpha,x,b)\le(\card{U\cap S}\tm m)+\card{U\cap T}.
\end{equation}
The set $S$ holds the faults, the first $m$ of them inside $U$ are free, and $T$ contains the
disagreements with the centre $z$. If $\Omega$ is finite, $w=2r+1$ and $\VEB(U,B,m,\alpha)$ holds,
then $\mv(\alpha,r)$ is $(m,r)$-robust: for $\card S\le m$ and $b$ take $z$ as in \eqref{eq:veb}
and, for a word $x$ with $\dOff Sxz\le r$, the set $T=\{i\notin S : x_i\ne z_i\}$; the hypothesis of
\eqref{eq:veb} holds, $\card{U\cap S}\tm m=0$ and $\card{U\cap T}\le\dOff Sxz\le r$, so at most $r$
votes differ from $b$ and \cref{lem:facts}(ii) gives $\mv(\alpha,r)(x)=b$.

The following notion asks for one word for a whole family of vote maps and splits one budget into charges.

\begin{definition}\label{def:charged}
Let $K$ be a finite set, $(\alpha_a)_{a\in K}$ vote maps with $w$ votes and $m,Q\in\N$. The
\emph{charged error bound} $\CEB(U,B,m,Q,\alpha)$ holds if for every $S$ with $\card S\le Q$ and
every bit $b$ there are a word $y$ with $y_i=b$ for all $i\in B$ and a map $p\colon K\to\N$ with
$\sum_{a\in K}p(a)\le\card{U\cap S}\tm m$ such that for every $a\in K$, every word $x$ and every
$T$: if $x_i=y_i$ for all $i\in U\setminus(S\cup T)$, then
$\err(\alpha_a,x,b)\le p(a)+\card{U\cap T}$.
\end{definition}

A family indexed by the answers on a set $G$ becomes a single vote map once $G$ is read first. The
charges for faults in the copies are paid for by disagreements on clean cells of $G$.

\begin{lemma}\label{lem:prepend}
Let $G,U,B\subseteq\Omega$ be finite with $G\cap U=\emptyset$ and $G\cap B=\emptyset$, let
$m,Q,w\in\N$, and let $(\alpha_k)_{k\in\words G}$ be vote maps with $w$ votes such that
$\CEB(U,B,m,Q,\alpha)$ and $\card G+m+w\le Q$. Then $\VEB(G\cup U,B,\card G+m,\beta)$ holds for the
vote map $\beta(x)=\alpha_{\restr xG}(x)$.
\end{lemma}

\begin{proof}
Let $S$ and $b$ be given, $S_0=(G\cup U)\cap S$ and $c=\card{S_0}\tm(\card G+m)$. If $Q<\card{S_0}$, the
constant word $b$ works, as $\err(\beta,x,b)\le w\le Q-\card G-m<c$ by \eqref{eq:err}. Let
$\card{S_0}\le Q$, and take $y$ and $p$ from the charged error bound at $S_0$ and $b$, so that
$\sum_kp(k)\le\card{U\cap S_0}\tm m$. Put $p'(k)=p(k)\tm c$. Then $\sum_kp'(k)\le(\sum_kp(k))\tm c$
(subtract $c$ from one summand $p(k_0)\ge c$, or all $p'(k)$ vanish), and as
$\card{S_0}=\card{G\cap S_0}+\card{U\cap S_0}$, a case split on $\card{U\cap S_0}\le m$ and on $c=0$ gives
\[
  \sum_kp'(k)\le(\card{U\cap S_0}\tm m)\tm\bigl((\card{G\cap S_0}+\card{U\cap S_0})\tm(\card G+m)\bigr)
  \le\card{G\setminus S_0}.
\]
So there is an injective map $\varphi$ from the units $(k,l)$, $k\in\words G$, $l<p'(k)$, into
$G\setminus S_0$. Let $z_i=y_i$ for $i\notin G$, $z_{\varphi(k,l)}=1-k_{\varphi(k,l)}$, and $z_i=1$ at
the other $i\in G$; then $z_i=b$ on $B$, as $B\cap G=\emptyset$. Let $x$ and $T$ satisfy $x_i=z_i$ for
all $i\in(G\cup U)\setminus(S\cup T)$, and let $k=\restr xG$. The $p'(k)$ distinct cells
$\varphi(k,l)$ lie in $G\setminus S$ and carry $x_{\varphi(k,l)}=k_{\varphi(k,l)}\ne z_{\varphi(k,l)}$,
so they lie in $T$ and
$p'(k)\le\card{G\cap T}$. On $U\setminus(S\cup T)=U\setminus(S_0\cup T)$ we have $x=z=y$, so the
charged error bound gives
\[
  \err(\beta,x,b)=\err(\alpha_k,x,b)\le p(k)+\card{U\cap T}\le p'(k)+c+\card{U\cap T}
  \le c+\card{(G\cup U)\cap T},
\]
which is \eqref{eq:veb} for $G\cup U$ and $\card G+m$.
\end{proof}

\subsection{Heavy and light members of a sparse family}\label{sec:votes-sparse}

The copies of \cref{sec:layer} occupy sets $V_a$ that overlap little in total; a member is heavy
when many of its cells are faulty or shared with other heavy members.

\begin{definition}\label{def:sparse}
Let $K$ be a set, $V=(V_a)_{a\in K}$ a family of finite subsets of $\Omega$ and $t,L\in\N$. Then
$\Sparse(V,t,L)$ holds if
$\sum_{a\in C}\card{V_a}\le\card{\bigcup_{a\in C}V_a}+t(\card C\tm1)$ for every finite $C\subseteq K$
with $\card C\le L$. For finite $S\subseteq\Omega$, finite $C\subseteq K$ and $a\in K$ put
$\exposed(V,S,C,a)=V_a\cap\bigl(S\cup\bigcup_{a'\in C\setminus\{a\}}V_{a'}\bigr)$.
\end{definition}

\begin{lemma}\label{lem:cores}
Let $K$ be a finite set, $V=(V_a)_{a\in K}$ finite subsets of $\Omega$, and $t,L,m\in\N$ with
$\Sparse(V,t,L)$, $1\le t$ and $32t\le m$, and let $S\subseteq\Omega$ be finite with $\card S<L$.
Then there are $C\subseteq K$ and finite sets $P_a\subseteq\Omega$ $(a\in K)$ such that
$\card C<L$, $\card{V_a\cap(S\cup\bigcup_{a'\in C}V_{a'})}<8t$ for every $a\notin C$, $P_a\subseteq V_a$
for every $a\in C$, $P_a\cap P_{a'}=\emptyset$ for distinct $a,a'\in C$, and
\[
  \sum_{a\in C}\bigl((\card{V_a\cap S}+\card{V_a\setminus P_a})\tm m\bigr)\le\card S\tm m.
\]
\end{lemma}

\begin{proof}
For finite $S'$ and $D\subseteq K$ with $\card D\le L$ we use the exposure bound
\[
  \sum_{a\in D}\card{\exposed(V,S',D,a)}\le\card{S'}+2t(\card D\tm1).
\]
Indeed, a cell $i$ of $Y=\bigcup_{a\in D}V_a$ that lies in $c_i\ge1$ members is exposed for at most
$\ind{i\in S'}+2(c_i-1)$ of them (if $c_i=1$, the cell lies in no other member and is exposed only when $i\in S'$; if $c_i\ge2$,
then $c_i\le2(c_i-1)$), and
$\sum_{i\in Y}(c_i-1)=\sum_{a\in D}\card{V_a}-\card Y\le t(\card D\tm1)$ by sparsity. Exposure
grows with $D$.

Heavy members. Among the $D\subseteq K$ with $\card D\le L$ and
$\card{\exposed(V,S,D,a)}\ge8t$ for all $a\in D$ choose $C$ of largest size. By
the exposure bound, $8t\card C\le\card S+2t\card C$, so $6t\card C\le\card S<L\le6tL$ and $\card C<L$.
An $a\notin C$ with $\card{V_a\cap(S\cup\bigcup_{a'\in C}V_{a'})}\ge8t$ would make $C\cup\{a\}$ a
larger such set, since this set is $\exposed(V,S,C\cup\{a\},a)$ and the members of $C$ keep their
exposure.

Cores. If $\card C\le1$, take $P_a=V_a$; the sum is $0$ or $\card{V_a\cap S}\tm m\le\card S\tm m$.
Let $\card C\ge2$. For nonempty $D\subseteq C$, the exposure bound with $S'=\emptyset$ gives
$\sum_{a\in D}\card{\exposed(V,\emptyset,D,a)}<(2t+1)\card D$, so some $a\in D$ meets
$X_a=\bigcup_{a'\in D\setminus\{a\}}V_{a'}$ in at most $2t$ cells; put $P_a=V_a\setminus X_a$, which is
disjoint from every $P_{a'}\subseteq V_{a'}\subseteq X_a$ with $a'\in D\setminus\{a\}$, and
continue with $D\setminus\{a\}$. By induction on $\card D$ this gives pairwise disjoint
$P_a\subseteq V_a$ $(a\in C)$ with $\card{V_a\setminus P_a}\le2t$, and $P_a$ is arbitrary for $a\notin C$.

Charges. Let $e_a=\card{\exposed(V,S,C,a)}$ and $s_a=\card{V_a\cap S}+\card{V_a\setminus P_a}$,
so $s_a\le e_a+2t$. If $s_a\le m$ for all $a\in C$ the sum is $0$. Otherwise fix $a_0\in C$ with
$s_{a_0}>m$. Every $a\in C\setminus\{a_0\}$ has $(s_a\tm m)+8t\le e_a$: if $s_a\le m$ by the choice
of $C$, and otherwise as $s_a-m+8t\le e_a+10t-m\le e_a$ by $32t\le m$. With
$s_{a_0}-m\le e_{a_0}+2t-m$ and the exposure bound,
\[
  \sum_{a\in C}(s_a\tm m)\le\card S+2t(\card C-1)-8t(\card C-1)+2t-m\le\card S-m,
\]
since $6t(\card C-1)\ge2t$ as $\card C\ge2$.
\end{proof}

The light members are handled by a single word that is far, outside the vote region, from every
word in which a vote of a member falls on a fault. In \cref{sec:layer} such a word comes from the
labels of the copies (\cref{lem:labels}).

\begin{definition}\label{def:far}
Let $\alpha$ be a vote map with $w$ votes and $V,B\subseteq\Omega$ finite. Then $\Within(\alpha,V,B)$
holds if $\alpha(x)_j\in V\cap B$ for every word $x$ and every $j<w$. For a set $K$, vote maps
$(\alpha_a)_{a\in K}$ with $w$ votes, finite sets $V=(V_a)_{a\in K}$, finite $B$ and $k,Q\in\N$,
$\Far(\alpha,V,B,k,Q)$ holds if for every finite $S$ with $\card S\le Q$ there is a word $z$ such
that $k\le\card{\{i\in V_a\setminus B : x_i\ne z_i\}}$ for all $a\in K$, all words $x$ and all $j<w$
with $\alpha_a(x)_j\in S$.
\end{definition}

\begin{proposition}\label{prop:merge}
Let $K$ be a finite set, $w,t,m,Q\in\N$, $U,B\subseteq\Omega$ finite, $(\alpha_a)_{a\in K}$ vote maps
with $w$ votes and $V=(V_a)_{a\in K}$ finite sets. Assume that $V_a\subseteq U$ and
$\Within(\alpha_a,V_a,B)$ for every $a$, that $1\le t$ and $32t\le m$, that $\Sparse(V,t,Q+1)$ and
$\Far(\alpha,V,B,8t,Q)$, and that $\VEB(V_a,B,m,\alpha_a)$ for every $a$. Then
$\CEB(U,B,m,Q,\alpha)$.
\end{proposition}

\begin{proof}
Let $\card S\le Q$, let $b$ be a bit and $S'=U\cap S$, so $\card{S'}<Q+1$. \Cref{lem:cores} with
$L=Q+1$ at $S'$ gives $C$ and sets $P_a$. Let $z$ be the word of $\Far(\alpha,V,B,8t,Q)$ for $S'$,
and $y^a$ the word of $\VEB(V_a,B,m,\alpha_a)$ for $S'\cup(V_a\setminus P_a)$ and $b$. Put $y_i=b$ for
$i\in B$, $y_i=y^a_i$ for $i\in P_a\setminus B$ with $a\in C$ (the $P_a$ are disjoint on $C$), and
$y_i=z_i$ elsewhere; let $p(a)=(\card{V_a\cap S'}+\card{V_a\setminus P_a})\tm m$ for $a\in C$ and
$p(a)=0$ otherwise, so $\sum_ap(a)\le\card{U\cap S}\tm m$ by \cref{lem:cores}. Let $a\in K$, $x$ a
word and $T$ a set with $x_i=y_i$ for all $i\in U\setminus(S\cup T)$; as $V_a\subseteq U$,
$\card{V_a\cap T}\le\card{U\cap T}$.

Heavy members, $a\in C$. A cell of $V_a$ outside $S'\cup(V_a\setminus P_a)\cup T$ lies in
$P_a\setminus S$, so $x=y=y^a$ there (both are $b$ on $B$), and $\VEB(V_a,B,m,\alpha_a)$ gives
$\err(\alpha_a,x,b)\le p(a)+\card{V_a\cap T}$, as
$\card{V_a\cap(S'\cup(V_a\setminus P_a))}\le\card{V_a\cap S'}+\card{V_a\setminus P_a}$.

Light members, $a\notin C$. Let $U'=S'\cup\bigcup_{a'\in C}V_{a'}$, so $\card{V_a\cap U'}<8t$ by
\cref{lem:cores}. (i) At $i\in V_a\setminus(B\cup U'\cup T)$, $x_i=y_i=z_i$, since $i\in U\setminus S$
(as $V_a\cap S\subseteq U'$) and $i$ lies in no $P_{a'}$ with $a'\in C$. (ii) At
$i\in(V_a\cap B)\setminus(S\cup T)$, $x_i=y_i=b$. The set $W$ of votes $\alpha_a(x)_j$ with
$x_{\alpha_a(x)_j}\ne b$ lies in $V_a\cap B$ and has $\err(\alpha_a,x,b)$ elements, as $\alpha_a(x)$ is
injective. If no vote lies in $S$, then $W\subseteq V_a\cap T$ by (ii). Otherwise a vote lies in
$V_a\cap S\subseteq S'$, and the far word gives $\card D\ge8t$ for
$D=\{i\in V_a\setminus B : x_i\ne z_i\}$; the disjoint sets $W$ and $D$ lie in
$(V_a\cap U')\cup(V_a\cap T)$ by (i) and (ii), so $\card W+8t<8t+\card{V_a\cap T}$. In both cases
$\err(\alpha_a,x,b)\le\card{V_a\cap T}\le p(a)+\card{U\cap T}$.
\end{proof}

In \cref{prop:extend} the copies are indexed by the answers on the new first batch $H$, and
\cref{prop:merge} followed by \cref{lem:prepend} with $G=H$ turns the vote error bounds of the copies
into a vote error bound for the whole new scheme.

\section{A recursive construction for a fixed number of batches}\label{sec:layer}


This section proves \cref{thm:least} and the asymptotic forms of \cref{thm:asymptotic,cor:orders}.
The two-batch function of \cref{thm:two} reads a first batch $G$ of $h$ cells and takes the majority
of a block $V_w$ of $2r+1$ cells chosen by the answer $w$ on $G$. The recursion uses six properties
of this layout: $G$ has a prescribed size; it is disjoint from the vote region $B=\bigcup_wV_w$;
every vote lies in $B$; the list of votes is determined by the bits outside $B$; the votes obey an
error bound of \cref{sec:votes}; and the list of votes, with the bits on $G$, is computed in a given
number of batches. A layer puts a new first batch $H$ in front of such a scheme. Each answer $a$ on
$H$ selects its own copy of the old coordinates; an old vote at position $i$ moves to the row
$(i,\lambda)$, where the label $\lambda$ is a group majority of old bits on $G$, and from the row to
the cell given by a table entry. Sparse tables keep the copies nearly disjoint
(\cref{lem:sparse-table}), the labels make every copy whose votes meet a small fault set far from one
common word (\cref{lem:labels}), and \cref{prop:merge,lem:prepend} give the new error bound.

Batched computation of data, typically addresses, is the following notion.

\begin{definition}\label{def:batchedmap}
Let $\mathcal Y$ be a set and $q\in\N$. A map $F\colon\words\Omega\to\mathcal Y$ lies in $\Bmap1q$ if
$F(x)=F(y)$ whenever $\restr xU=\restr yU$, for some finite $U$ with $\card U\le q$. For $k\ge1$,
$F\in\Bmap{k+1}q$ if some finite $G\subseteq\Omega$ with $\card G\le q$ has
$x\mapsto F(\ovr xGw)$ in $\Bmap k{q\tm\card G}$ for every $w\in\words G$.
\end{definition}

One more batch reads the bits at the computed addresses (\cref{lem:maps}(b)); all constructions of
this paper end in this way.

\begin{lemma}\label{lem:maps}
Let $\mathcal Y,\mathcal Z$ be sets, $k\ge1$ and $q,q',w\in\N$, and let $F\colon\words\Omega\to\mathcal Y$ lie in
$\Bmap kq$.
\begin{enumerate}[label=(\alph*)]
\item Then $g\circ F\in\Bmap kq$ for $g\colon\mathcal Y\to\mathcal Z$, $F\in\Bmap k{q'}$ for $q'\ge q$, and
  $x\mapsto F(\ovr xGv)$ lies in $\Bmap kq$ for finite $G$ and $v\in\words G$. If
  $\iota\colon I\to\Omega$ is injective and $F'\colon\words I\to\mathcal Y$ lies in $\Bmap kq$, then
  $x\mapsto F'(x\circ\iota)$ lies in $\Bmap kq$.
\item For $a\colon\mathcal Y\to\Omega^{\nset w}$ and $\varphi\colon\mathcal Y\times\words{\nset w}\to\bits$, the
  function $x\mapsto\varphi\bigl(F(x),(x_{a(F(x))_j})_{j<w}\bigr)$ lies in $\Bat{k+1}{q+w}$.
\item If $f\in\Bat kq$ and $k\le k'$, then $f\in\Bat{k'}q$.
\end{enumerate}
\end{lemma}

\begin{proof}
By induction on $k$. In (a), for $g\circ F$ and for a larger budget the batches are kept, and for
$x\mapsto F'(x\circ\iota)$ they are replaced by their images under $\iota$, since an override of $x$
on $\iota(G)$ is an override of $x\circ\iota$ on $G$. For precomposition by $x\mapsto\ovr xGv$ and
$k=1$, the set $U$ still works, since $\ovr xGv$ and $\ovr yGv$ agree on $U$ when $x$ and $y$ do. For
$k+1$, retain the first batch $H$. Given its answer $u$, put $u'=v$ on $H\cap G$ and $u'=u$ on
$H\setminus G$. The identity
\[
  \ovr{\ovr xHu}Gv=\ovr{\ovr xGv}H{u'}
\]
reduces the claim to the induction hypothesis for the residual at $u'$. In (b), for $k=1$ the value
$F(x)=b_0$ is fixed once $U$ is read, and the residual depends on the at most $w$ coordinates
$a(b_0)_j$, within the budget $(q+w)\tm\card U\ge w$. For $k+1$ apply the induction hypothesis to the
residuals $x\mapsto F(\ovr xGu)$ with $\varphi$ replaced by the function that uses the known value
$u_i$ when an address is a coordinate $i\in G$; the budget is $(q+w)\tm\card G=(q\tm\card G)+w$. In
(c) an empty first batch adds a batch, as $\ovr x\emptyset v=x$.
\end{proof}

\begin{definition}\label{def:scheme}
Let $w,n,a,m,k\in\N$. We write $\VS(w,n,a,m,k)$ if there are $G,B\subseteq\nset n$ and a vote map
$\alpha$ with $w$ votes on $\nset n$ (so $\alpha(x)\colon\nset w\to\nset n$ is injective for every
word $x$) such that
\begin{enumerate}[label=(\arabic*)]
\item $\card G=k$;
\item $G\cap B=\emptyset$;
\item $\alpha(x)_j\in B$ for every word $x$ and every $j<w$;
\item $\alpha(x)=\alpha(x')$ whenever $x_i=x'_i$ for every $i\notin B$;
\item $\VEB(\nset n,B,m,\alpha)$;
\item the map $x\mapsto(\alpha(x),\restr xG)$ lies in $\Bmap{a+1}m$.
\end{enumerate}
\end{definition}

Clause (6) carries $\restr xG$ along with the votes because the next layer computes its labels from
these bits without a further read.

\begin{lemma}\label{lem:base}
Let $R,h,r,n,a,k,w\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $a+2\le R$ and $\VS(2r+1,n,a,h,k)$, then $\Feas(R,h,r,n)$.
\item If $k+2^kw\le n$, then $\VS(w,n,0,k,k)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $(G,B,\alpha)$ be the scheme and $f=\mv(\alpha,r)$. By clause (5) and the remark after
\eqref{eq:veb}, $f$ is $(h,r)$-robust. By clause (6) and \cref{lem:maps}(b), with the addresses
$(\alpha(x)_j)_{j<2r+1}$ and the majority of the bits read, $f\in\Bat{a+2}{h+2r+1}$, and
$a+2\le(R\tm1)+1$ with \cref{lem:maps}(c) gives $\Feas(R,h,r,n)$.

(b) Choose $G\subseteq\nset n$ with $\card G=k$ and an injection
$e\colon\words G\times\nset w\to\nset n\setminus G$, which exists as $2^kw\le n-k$. Put
$B=\nset n\setminus G$ and $\alpha(x)_j=\beta(\restr xG)_j$ with $\beta(v)_j=e(v,j)$. Clauses (1)
to (4) hold, and (6) holds with $a=0$, as $x\mapsto(\alpha(x),\restr xG)$ depends on $G$. For (5),
the images of the vote lists $\beta(v)$ lie in $B$ and are pairwise disjoint. Given $S$ and $b$, take
$y\equiv b$ and $p(v)=\card{S\cap\beta(v)(\nset w)}$; disjointness gives
$\sum_vp(v)\le\card{(\nset n\setminus G)\cap S}$, and if $x$ agrees with $y$ on
$(\nset n\setminus G)\setminus(S\cup T)$, a vote of $\beta(v)$ that differs from $b$ lies in
$S\cap\beta(v)(\nset w)$ or in $(\nset n\setminus G)\cap T$. This is
$\CEB(\nset n\setminus G,B,0,\card G+w,(x\mapsto\beta(v))_{v\in\words G})$ for the family of
constant vote maps, and \cref{lem:prepend} with $U=\nset n\setminus G$ gives
$\VEB(\nset n,B,\card G,\alpha)$.
\end{proof}

\subsection{Labels far from a fault set}\label{sec:layer-labels}

A fault set $S$ with $\card S\le Q$ shows fewer than $2^k$ labels when $Q<2^k$. A word far from all
of them, written into the cells from which the labels are computed, gives the far family of
\cref{def:far}. For sets $I,A$, $c\in\N$ and $u\colon A\times\nset c\to I$, the group majority of
$y\in\words I$ is the word $\gmaj_u(y)\in\words A$ with $\gmaj_u(y)_l=1$ if and only if
$c\le2\card{\{\mu<c : y_{u(l,\mu)}=1\}}$; a tie counts as $1$.

\begin{lemma}\label{lem:labels}
Let $I,Y,A$ be finite sets, $K$ a set and $w,c,Q,k,k_f\in\N$. Let $e_a\colon I\times\words A\to Y$ be
injective for every $a\in K$, and let $\pi\colon Y\to I\times\words A$ satisfy $\pi(e_a(p))=p$ for
all $a$ and $p$. Let $u\colon A\times\nset c\to I$ be injective, $B\subseteq I$ with $u(p)\notin B$
for every $p$, and $D\subseteq Y$ with $\pi(y)_1\in B$ for every $y\in D$. Let
$\alpha=(\alpha_a)_{a\in K}$ be vote maps with $w$ votes on $Y$ such that
\[
 \pi(\alpha_a(x)_j)_2=\gmaj_u\bigl(i\mapsto x_{e_a(i,0)}\bigr)\qquad\text{for all }a,x,j,
\]
where $0\in\words A$ is the zero word. If $Q<2^k$, $6k\le\card A$ and
$k_f\le(\fl{\card A/4}+1)\fl{(c+1)/2}$, then $\Far(\alpha,a\mapsto e_a(I\times\words A),D,k_f,Q)$.
\end{lemma}

\begin{proof}
Let $\card S\le Q$ and $n=\card A$. The set $\mathcal P=\{\pi(s)_2 : s\in S\}$ of labels has fewer
than $2^k$ elements. Some $\zeta\in\words A$ differs from every $x\in\mathcal P$ in more than
$\fl{n/4}$ places. Indeed, for $x\in\words A$,
$\sum_{z\in\words A}3^{\card{\{i : z_i=x_i\}}}=\prod_{i\in A}(3+1)=4^n$, so the ball of words that
differ from $x$ in at most $\fl{n/4}$ places, which agree with $x$ in at least $n-\fl{n/4}$ places,
has at most $4^n/3^{n-\fl{n/4}}$ elements. If the balls around the $x\in\mathcal P$ covered $\words A$,
then $2^n3^{n-\fl{n/4}}\le\card{\mathcal P}\,4^n$, that is $3^{n-\fl{n/4}}<2^{k+n}$; but $6k\le n$
gives $2^{24(k+n)}\le2^{28n}\le3^{18n}\le3^{24(n-\fl{n/4})}$, as
$2^{28}=268435456\le387420489=3^{18}$, so $2^{k+n}\le3^{n-\fl{n/4}}$.

Define $z\in\words Y$ by $z_y=\zeta_l$ if $\pi(y)_1=u(l,\mu)$ for some $(l,\mu)$, which is unique as
$u$ is injective, and $z_y=0$ otherwise. Let $a$, $x$, $j$ with $\alpha_a(x)_j\in S$, and let
$\tau=\gmaj_u(i\mapsto x_{e_a(i,0)})$. By hypothesis $\tau=\pi(\alpha_a(x)_j)_2\in\mathcal P$, so
$\Lambda=\{l : \zeta_l\ne\tau_l\}$ has at least $\fl{n/4}+1$ elements. The cells
$\kappa(l,\mu)=e_a(u(l,\mu),0)$ are pairwise distinct, lie in the image of $e_a$, satisfy
$\pi(\kappa(l,\mu))_1=u(l,\mu)\notin B$, hence lie outside $D$, and carry $z_{\kappa(l,\mu)}=\zeta_l$.
Fix $l\in\Lambda$ and let $s=\card{\{\mu<c : x_{\kappa(l,\mu)}=1\}}$. If $\zeta_l=0$, then $\tau_l=1$,
so $c\le2s$ and the $s$ cells with value $1$ disagree with $z$; if $\zeta_l=1$, then $\tau_l=0$, so
$2s<c$ and the $c-s>c/2$ cells with value $0$ disagree with $z$. In both cases at least
$\fl{(c+1)/2}$ cells $\kappa(l,\mu)$ disagree with $z$. Summing over $l\in\Lambda$,
\[
 k_f\le(\fl{n/4}+1)\fl{(c+1)/2}\le\card\Lambda\,\fl{(c+1)/2}
 \le\card{\{y\in e_a(I\times\words A)\setminus D : x_y\ne z_y\}}.\qedhere
\]
\end{proof}

\subsection{Sparse tables and transport}\label{sec:layer-tables}

The copy for the answer $a$ is the graph of $\rho\mapsto F(a,\rho)$, embedded into the new
coordinates: for finite sets $K,P$, $M\in\N$, $F\colon K\times P\to\nset M$ and $a\in K$ let
$\graph(F,a)=\{(\rho,F(a,\rho)) : \rho\in P\}\subseteq P\times\nset M$. A table whose graphs overlap
little exists by a union bound.

\begin{lemma}\label{lem:sparse-table}
\begin{enumerate}[label=(\alph*)]
\item Let $\Omega,Y,K$ be sets, $t,L\in\N$, $V_a\subseteq\Omega$ finite for $a\in K$, and
  $\psi\colon\Omega\to Y$ injective. If $\Sparse(V,t,L)$, then $\Sparse(a\mapsto\psi(V_a),t,L)$.
\item Let $K,P$ be finite sets and $M,L,t\in\N$ with $M>0$ and
  $\card K^2(L+1)(L\card PL)^t\le M^t$. Then there is $F\colon K\times P\to\nset M$ with
  $\Sparse(a\mapsto\graph(F,a),t,L)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\psi$ preserves cardinalities and $\bigcup_{a\in C}\psi(V_a)=\psi(\bigcup_{a\in C}V_a)$.

(b) Let $N_0=\card K\card P$ and let $F$ be chosen uniformly among the $M^{N_0}$ tables. A
\emph{witness} of length $d$ is a set $C\subseteq K$ with maps $e\colon\nset d\to C\times P$, injective,
and $p\colon\nset d\to C$ such that $(p_i,e(i)_2)\notin e(\nset d)$ for every $i$; the table
\emph{obeys} it if $F(e(i))=F(p_i,e(i)_2)$ for every $i$, that is, if the cell $e(i)$ collides with the
cell of the key $p_i$ in the same row $e(i)_2$. A table that obeys a given witness is determined by
its values off $e(\nset d)$, since the value at $e(i)$ equals the value at
$(p_i,e(i)_2)\notin e(\nset d)$. As $e$ is injective, $d\le N_0$, and $F$ obeys the witness with
probability at most $M^{N_0-d}/M^{N_0}=M^{-d}$.

Let $F$ fail to be sparse at some $C$ with $\card C\le L$. As $\card{\graph(F,a)}=\card P$,
\[
 \card C\card P>\Bigl\lvert\bigcup_{a\in C}\graph(F,a)\Bigr\rvert+t(\card C\tm1).
\]
This is impossible for $\card C\le1$, so $j=\card C$ satisfies $2\le j\le L$, and $F$ obeys a witness
on $C$ of length $d=t(j-1)$. Indeed, $\theta(a,\rho)=(\rho,F(a,\rho))$ maps $C\times P$ onto
$\bigcup_{a\in C}\graph(F,a)$. Choose one preimage $\mathrm{rep}(v)\in C\times P$ of every value $v$;
at least $d$ points of $C\times P$ are not representatives. Let $e$ enumerate $d$ of them and let
$p_i$ be the first component of $\mathrm{rep}(\theta(e(i)))$. As $\theta$ keeps the component $\rho$,
$(p_i,e(i)_2)=\mathrm{rep}(\theta(e(i)))$, which is a representative and so not in $e(\nset d)$, and
$F(e(i))=F(\mathrm{rep}(\theta(e(i))))$, as both are the second component of $\theta(e(i))$.

For fixed $j$ there are at most $\binom{\card K}{j}(j\card P)^dj^d\le\card K^j(j\card P)^dj^d$
witnesses with $\card C=j$ and $d=t(j-1)$; for a value of $j$ with no witness the contribution is
zero. Since
\[
 \card K^j(j\card P)^{t(j-1)}j^{t(j-1)}(L+1)
 \le\bigl(\card K^2\bigr)^{j-1}\bigl((L\card PL)^t\bigr)^{j-1}(L+1)^{j-1}\le M^{t(j-1)},
\]
by $\card K^j\le(\card K^2)^{j-1}$, $j\le L$, $L+1\le(L+1)^{j-1}$ and the hypothesis raised to the
power $j-1$, the union bound shows that $F$ obeys a witness with $\card C=j$ with probability at most
$1/(L+1)$. Summing over the $(L+1)\tm2$ values of $j$, $F$ fails with probability at most
$((L+1)\tm2)/(L+1)<1$, so some table is sparse.
\end{proof}

The error bound survives the move of the votes to new cells because a vote's value can be written
back into the old word without changing the old list of votes.

\begin{lemma}\label{lem:transport}
Let $I,Y$ be finite sets, $B\subseteq I$, $V,D\subseteq Y$, $m\in\N$, $\alpha$ a vote map with $w$
votes on $I$, $\beta$ a vote map with $w$ votes on $Y$, $\pi\colon Y\to I$ and
$\mathrm{place}\colon I\to Y$. Assume that $\alpha(x)_j\in B$ for all $x,j$; that $\alpha(x)=\alpha(x')$
whenever $x_i=x'_i$ for every $i\notin B$; that $\beta(x)_j\in V\cap D$ for all $x,j$; that
$\mathrm{place}(i)\in V\setminus D$ and $\pi(\mathrm{place}(i))=i$ for every $i\notin B$; that
$\pi(\beta(x)_j)=\alpha(x\circ\mathrm{place})_j$ for all $x,j$; and that $\VEB(I,B,m,\alpha)$. Then
$\VEB(V,D,m,\beta)$.
\end{lemma}

\begin{proof}
Given $S$ and $b$, let $z$ be the word of $\VEB(I,B,m,\alpha)$ for $\pi(V\cap S)$ and $b$, and let
the new word be $b$ on $D$ and $z_{\pi(y)}$ at $y\notin D$. Let $x$ agree with it on
$V\setminus(S\cup T)$ and put $y=x\circ\mathrm{place}$. Let $\tilde x\in\words I$ be $x_{\beta(x)_j}$
at $\alpha(y)_j$, $z$ at the other points of $B$, and $y$ off $B$. As $\tilde x=y$ off $B$, $\alpha(\tilde x)=\alpha(y)$,
so the $j$th vote of $\alpha$ at $\tilde x$ has the value $x_{\beta(x)_j}$ and
$\err(\beta,x,b)=\err(\alpha,\tilde x,b)$. Moreover $\tilde x_i=z_i$ for $i\notin\pi(V\cap S)\cup\pi(V\cap T)$: if
$i=\alpha(y)_j=\pi(\beta(x)_j)$, the cell $\beta(x)_j\in V\cap D$ is outside $S\cup T$ and carries
$b=z_i$; if $i\notin B$, the cell $\mathrm{place}(i)\in V\setminus D$ is outside $S\cup T$ and
carries $z_i$; at the other points of $B$, $\tilde x_i=z_i$ by definition. The hypothesis with $\pi(V\cap T)$ and $\card{\pi(X)}\le\card X$ gives
$\err(\beta,x,b)\le(\card{V\cap S}\tm m)+\card{V\cap T}$.
\end{proof}

\subsection{One layer}\label{sec:layer-one}

\begin{proposition}\label{prop:extend}
Let $w,n,a,m,k,l,c,t,M,b,Q,n'\in\N$ with $\VS(w,n,a,m,k)$ and $0<n$. Assume
\begin{align*}
 &Q<2^{\fl{l/6}},\qquad lc\le k,\qquad 8t\le(\fl{l/4}+1)\fl{(c+1)/2},\\
 &b+m+w\le Q,\qquad 1\le t,\qquad 32t\le m,\\
 &0<M,\qquad (2^b)^2(Q+2)\bigl((Q+1)(n2^l)(Q+1)\bigr)^t\le M^t,\qquad b+n2^lM\le n'.
\end{align*}
Then $\VS(w,n',a+1,b+m,b)$.
\end{proposition}

\begin{proof}
Let $(G,B,\alpha)$ be the old scheme. The first line of hypotheses serves the labels, the second the
merging of copies, the third the table and the size.

Step 1 (label cells). As $lc\le k=\card G$, there is an injection
$u\colon\nset l\times\nset c\to G$; its values lie outside $B$ by clause (2).

Step 2 (new coordinates). Choose $H\subseteq\nset{n'}$ with $\card H=b$, and an injection
$\psi\colon(\nset n\times\words{\nset l})\times\nset M\to\nset{n'}\setminus H$, which exists as
$n2^lM\le n'-b$.

Step 3 (table). Apply \cref{lem:sparse-table}(b) with $K=\words H$, $P=\nset n\times\words{\nset l}$
and $L=Q+1$; as $\card K=2^b$, $\card P=n2^l$ and $L+1=Q+2$, its hypothesis is the counting
hypothesis. This gives $F$ with $\Sparse(a'\mapsto\graph(F,a'),t,Q+1)$.

Step 4 (copies). For a key $a'\in\words H$ and a row $\rho\in P$ let
$e_{a'}(\rho)=\psi(\rho,F(a',\rho))$; it is injective in $\rho$. Let $\pi(y)=\rho$ if
$y=\psi(\rho,\mu)$ and $\pi(y)=(0,0)$ otherwise (here $n>0$ is used), so that
$\pi(e_{a'}(\rho))=\rho$. The copy $V_{a'}=e_{a'}(P)=\psi(\graph(F,a'))$ lies in
$\nset{n'}\setminus H$, and $\Sparse(V,t,Q+1)$ by \cref{lem:sparse-table}(a).

Step 5 (votes). Put $\mathrm{place}_{a'}(i)=e_{a'}(i,0)$ and, for a word $x$ on $\nset{n'}$ with
$y=x\circ\mathrm{place}_{a'}$,
\[
 \lambda_{a'}(x)=\gmaj_u(y),\qquad
 \alpha'_{a'}(x)_j=e_{a'}\bigl(\alpha(y)_j,\lambda_{a'}(x)\bigr),
\]
a vote map with $w$ votes. The new vote region is $D=\{y\notin H : \pi(y)_1\in B\}$, so $H\cap D=\emptyset$,
$\alpha'_{a'}(x)_j\in V_{a'}\cap D$ by clause (3), and $\mathrm{place}_{a'}(i)\in V_{a'}\setminus D$ for
$i\notin B$.

Step 6 (error bounds). \Cref{lem:transport}, with $\pi$ followed by the first component,
$\mathrm{place}=\mathrm{place}_{a'}$ and $\beta=\alpha'_{a'}$, gives $\VEB(V_{a'},D,m,\alpha'_{a'})$
from clauses (3) to (5). \Cref{lem:labels}, with $A=\nset l$, $k=\fl{l/6}$ (so
$6\fl{l/6}\le l$) and $k_f=8t$, gives $\Far(\alpha',V,D,8t,Q)$, since
$\pi(\alpha'_{a'}(x)_j)_2=\lambda_{a'}(x)$. \Cref{prop:merge} with $U=\nset{n'}\setminus H$ gives
$\CEB(\nset{n'}\setminus H,D,m,Q,\alpha')$, and \cref{lem:prepend} with the first set $H$, as
$\card H+m+w\le Q$, gives $\VEB(\nset{n'},D,b+m,x\mapsto\alpha'_{\restr xH}(x))$.

Step 7 (the new scheme). Take $H$, $D$ and $x\mapsto\alpha'_{\restr xH}(x)$. Clauses (1), (2), (3)
and (5) hold by Steps 2, 5 and 6. For (4) let $x,x'$ agree off $D$. Then $\restr xH=\restr{x'}H$, and
$x,x'$ agree at $\mathrm{place}_{a'}(i)$ for $i\notin B$; so the old lists agree by the old clause (4),
and the labels agree because $\gmaj_u$ reads only the cells $u(p)\notin B$. For (6) take $H$ as
first batch, of size $b\le b+m$. For $v\in\words H$ the overridden word $\ovr xHv$ has
$\restr{(\ovr xHv)}H=v$ and $\ovr xHv\circ\mathrm{place}_v=x\circ\mathrm{place}_v$, since
$\mathrm{place}_v(i)\notin H$. The label $\gmaj_u(y)$ is a function of $\restr yG$, as $u$ takes values
in $G$. Hence the residual $x\mapsto(\alpha'_v(\ovr xHv),v)$ is $\Gamma_v\circ\Phi\circ\iota_v$, where
$\iota_v(x)=x\circ\mathrm{place}_v$, $\Phi(y)=(\alpha(y),\restr yG)$ and $\Gamma_v$ rebuilds the
new list from the old list and the old bits on $G$. By the old clause (6) and \cref{lem:maps}(a)
the residual lies in $\Bmap{a+1}m=\Bmap{a+1}{(b+m)\tm b}$, so the new map lies in $\Bmap{a+2}{b+m}$.
\end{proof}

In the copy of $a'$ the old word is stored in the cells with label $0$, and the $j$th vote sits in
the row of the same old position with the actual label $\lambda=\lambda_{a'}(x)$, where
$e_{a'}(\rho)=\psi(\rho,F(a',\rho))$:
\[
\begin{array}{llll}
 & \text{old position} & \text{row in }P & \text{cell in }\nset{n'}\setminus H\\
\text{label-zero embedding} & i\in\nset n & (i,0) & \mathrm{place}_{a'}(i)=e_{a'}(i,0)\\
\text{actual vote} & \alpha(y)_j\in B & (\alpha(y)_j,\lambda) & \alpha'_{a'}(x)_j=e_{a'}(\alpha(y)_j,\lambda)\\
\text{shared cell} & & \rho & \psi(\rho,\mu)\in V_{a'}\cap V_{a''}\iff F(a',\rho)=\mu=F(a'',\rho)
\end{array}
\]
The projection $\pi$ reads each line from right to left.

\subsection{Iterating the layers}\label{sec:layer-iterate}

With $T=6g$ the parameters of \cref{prop:extend} can be chosen so that a layer multiplies the
number of absorbed faults by at most $T+1$ and roughly squares the number of coordinates.

\begin{proposition}\label{prop:upper}
Let $R,h,r,g\in\N$ with $R\ge2$ and $g$ the least element of $\expSet(R,h,r)$. Then there is
$N\in\N$ with $\Feas(R,h,r,N)$ and $\clog N\le180000\cdot2^{R-2}g$.
\end{proposition}

\begin{proof}
Let $Q=h+2r+1$, $w=2r+1$ and $T=6g$. Then $1\le w\le Q$ and $Q+1\le2^g$, as $g\in\expSet(R,h,r)$, so
$g\ge1$ and $\fl{T/6}=g$. Let $\Ccap0T=16384\,T$, $\Ccap{j+1}T=(T+1)\Ccap jT$, $\Hgt0T=20000\,T$ and
$\Hgt{j+1}T=2\Hgt jT+10000\,T$. By induction on $j$,
\[
 16384\,T\le\Ccap jT,\qquad T^{j+1}\le\Ccap jT,\qquad \Hgt jT=(30000\cdot2^j-10000)\,T.
\]

Step 1 (one layer). Let $\VS(w,n,a,m,k)$ with $0<n\le2^A$, $16384\,T\le m\le2k$, $b\le Tm$ and
$b+m+w\le Q$. Then $\VS(w,2^{2A+10000T},a+1,b+m,b)$. We apply \cref{prop:extend} with
\[
 l=T,\qquad c=\fl{k/T}\ge1,\qquad t=\fl{m/1024}\ge1,\qquad M=2^{A+8195T},\qquad n'=2^{2A+10000T}.
\]
Then $Q<2^{\fl{l/6}}$, $Tc\le k$ and $32t\le m$. Since $k<T(c+1)\le2Tc$, $1024t\le m\le2k$,
$T+1\le4(\fl{T/4}+1)$ and $c\le2\fl{(c+1)/2}$, we get
$256t<Tc\le(T+1)c\le8(\fl{T/4}+1)\fl{(c+1)/2}$, so $8t\le(\fl{T/4}+1)\fl{(c+1)/2}$. For the count,
$Q+2\le2^{2T}$ and $(Q+1)(n2^T)(Q+1)\le2^{A+3T}$, as $Q+1\le2^g\le2^T$ and $n\le2^A$; so the left side of the counting hypothesis is at
most $2^{2b+2T+(A+3T)t}$, and $2b+2T+(A+3T)t\le(A+8195T)t$ because $b\le Tm\le T(1024t+1023)$ and
$T\le Tt$. Finally $n2^TM\le2^{2A+8196T}$ and $b\le Q<2^g\le2^{2A+8196T}$, so
$b+n2^TM\le2\cdot2^{2A+8196T}\le n'$.

Step 2 (iteration). For every $j\in\N$ and every $h'\le\Ccap jT$ with $h'+w\le Q$ there are
$n,k,a\in\N$ with $h'+w\le n\le2^{\Hgt jT}$, $a\le j$, $h'\le2k$ if $h'=\Ccap jT$, and
$\VS(w,n,a,h',k)$. We induct on $j$, for all $h'$ at once. For $j=0$ take $n=h'+2^{h'}w$, $k=h'$,
$a=0$ and \cref{lem:base}(b); then $h'\le2k$, and $h'+w\le n<2^{h'}+2^{h'}2^g\le2^{h'+g+1}\le2^{20000T}$,
as $h'<2^{h'}$, $w<2^g$, $h'\le16384T$ and $g+1\le T$. For $j+1$ and $h'\le\Ccap jT$ the induction
hypothesis applies, since $\Hgt jT\le\Hgt{j+1}T$, and the clause for $h'=\Ccap{j+1}T$ is void as
$\Ccap jT<\Ccap{j+1}T$. Otherwise $m=\Ccap jT<h'\le(T+1)m$, and the induction
hypothesis at $h'=m$, where $m+w<Q$, gives $\VS(w,n,a,m,k)$ with $m\le2k$, $m+w\le n\le2^{\Hgt jT}$
(so $n>0$) and $a\le j$. Step 1 with $b=h'-m\le Tm$ and $A=\Hgt jT$ gives
$\VS(w,2^{\Hgt{j+1}T},a+1,h',h'-m)$, and $h'+w\le Q<2^{\Hgt{j+1}T}$. If $h'=(T+1)m$, then
$h'-m=Tm\ge m$ and $h'\le2(h'-m)$.

Step 3. As $h<g^{R-1}\le T^{R-1}\le\Ccap{R-2}T$, Step 2 at $j=R-2$ and $h'=h$ gives
$\VS(2r+1,n,a,h,k)$ with $n\le2^{\Hgt{R-2}T}$ and $a\le R-2$, and \cref{lem:base}(a) gives
$\Feas(R,h,r,n)$. Finally $\clog n\le\Hgt{R-2}{6g}\le30000\cdot2^{R-2}\cdot6g=180000\cdot2^{R-2}g$.
\end{proof}

The quantitative form of the results on $R$ batches is the following theorem; \cref{thm:asymptotic}
is derived from it in \cref{sec:layer-closed}.

\begin{theorem}\label{thm:least}
Let $R\ge2$ and $h,r\in\N$, and let $M=\max\{\logb(h+2r+2),(h+1)^{1/(R-1)}\}$. There are
$n,g\in\N$ such that $n$ is the least $N\in\N$ with $\Feas(R,h,r,N)$, $g$ is the least $t\in\N$
with $h+2r+2\le2^t$ and $h+1\le t^{R-1}$, and
\[
  M\le g\le M+1,\qquad g\le\clog n+1,\qquad \clog n\le180000\cdot2^{R-2}g.
\]
\end{theorem}

\begin{proof}
Let $R\ge2$ and $h,r\in\N$. By the paragraph on $\expSet$ after \cref{prop:packing},
$\expSet(R,h,r)$ has a least element $g$, and \cref{prop:upper} gives $N$ with $\Feas(R,h,r,N)$ and
$\clog N\le180000\cdot2^{R-2}g$. So the set of $N'$ with $\Feas(R,h,r,N')$ has a least element
$n\le N$. By the same paragraph, $g\le\clog n+1$ and $M\le g\le M+1$; and
$\clog n\le\clog N\le180000\cdot2^{R-2}g$ by monotonicity of $u\mapsto\lceil\log_2u\rceil$.
\end{proof}

\subsection{Asymptotic forms}\label{sec:layer-closed}

For $R\ge2$ and $h,r\in\N$ let $N_R(h,r)$ be the least $N$ with $\Feas(R,h,r,N)$, which exists by
\cref{thm:least}, and let $M=\max\{\logb(h+2r+2),(h+1)^{1/(R-1)}\}$ as there. For real functions
$f,f'$, $f=\Theta(f')$ along a limit means that there are constants $C,C'$ with
$\lvert f\rvert\le C\lvert f'\rvert$ and $\lvert f'\rvert\le C'\lvert f\rvert$ at all arguments far
enough along the limit.

\begin{corollary}\label{cor:orders}
Let $R\ge2$ and $r\in\N$. As $h\to\infty$, $\logb N_R(h,r)=\Theta(h^{1/(R-1)})$.
\end{corollary}

\begin{proof}[Proof of \cref{thm:asymptotic,cor:orders}]
Let $n=N_R(h,r)$ and $K_R=180000\cdot2^{R-1}+1$. By \cref{thm:least} and $1\le M$ (the paragraph on
$\expSet$ after \cref{prop:packing}), $M\le g\le\clog n+1$ and
$\clog n+1\le180000\cdot2^{R-2}(M+1)+1\le K_RM$. By \cref{lem:support}, $n\ge2(h+r)+1\ge1$. With
$\logb n\le\clog n\le\logb n+1$, $\logb(n+1)\le\clog n+1$ and $1\le\logb(n+1)$ this gives
$M\le3\logb(n+1)$ and $\logb(n+1)\le K_RM$, the bounds of \cref{thm:asymptotic}.

For the limit let $h+r\ge2$ and $X=\max\{\logb(h+r),h^{1/(R-1)}\}$. Then $1\le X\le M$, and
$M\le3X$ because $h+2r+2\le(h+r)^3$ and $(h+1)^{1/(R-1)}\le2h^{1/(R-1)}$ for $h\ge1$, while
$(h+1)^{1/(R-1)}=1\le X$ for $h=0$. As $n\ge5$, $1\le\logb n$, and the bounds on $\clog n$ give
$X\le3\logb n$ and $\logb n\le3K_RX$. Both sides being nonnegative, this is the joint limit of
\cref{thm:asymptotic} as $h+r\to\infty$. For \cref{cor:orders} let $\gamma=1/(R-1)\in(0,1]$ and
$h\ge\max\{r,2\}$: then $h^\gamma\le X$, and $\ln(h+r)\le(h+r)^\gamma/\gamma\le2h^\gamma/\gamma$ gives
$X\le(2/(\gamma\ln2)+1)h^\gamma$; compose with the joint limit along $h\mapsto(h,r)$.
\end{proof}

\section{Addresses determined by earlier answers}\label{sec:addr}


\begin{theorem}\label{thm:many}
Let $h,r,t\in\N$ with $64+\clog{(h+2r+2)}\le t$. There is $N\in\N$ with $N\le(h+2r+1)\,2^{(2^{27}+2^{20})t}$ and
$\Feas(\fl{(h+t-1)/t}+1,h,r,N)$.
\end{theorem}

For $h=0$ the theorem asks for one batch, and $\maj{\nset{2r+1}}r$ on $N=2r+1$ coordinates is
$(0,r)$-robust by \cref{lem:facts}(ii).

The choice $t=64+\clog{(h+2r+2)}$ gives polynomially many coordinates, and \cref{prop:packing}
gives a necessary condition on the number of batches of any $(h,r)$-robust function with polynomially
many coordinates.

\begin{corollary}\label{cor:polynomial}
Let $d=2^{27}+2^{20}$.
\begin{enumerate}[label=(\alph*)]
\item For all $h,r\in\N$, with $t=64+\clog{(h+2r+2)}$, there is
$N\le(h+2r+1)\,2^{64d}\,\bigl(2(h+2r+2)\bigr)^d$ with $\Feas(\fl{(h+t-1)/t}+1,h,r,N)$.
\item Let $R,h,r,N\in\N$ and $c\in\R$, and put
$L=\max\{0,\cl{c\logb(h+r+1)}\}$. If $\Feas(R,h,r,N)$ and $N\le(h+r+1)^c$, then
$h+1\le(L+1)^{R\tm1}$, and if moreover $1\le L$, then
$\ln(h+1)/\ln(L+1)\le R\tm1$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) \Cref{thm:many} applies to this $t$ and gives $N\le(h+2r+1)2^{dt}$. For $x\ge2$,
$2^{\clog x-1}<x$ and $\clog x\ge1$, so $2^{\clog x}\le2x$. With $x=h+2r+2$,
$2^{dt}=2^{64d}\bigl(2^{\clog x}\bigr)^d\le2^{64d}(2x)^d$.

(b) Since $h+r+1\ge1$, $(h+r+1)^c=2^{c\logb(h+r+1)}\le2^L$, so $N\le2^L$. A function witnessing
$\Feas(R,h,r,N)$ is $(h,r)$-robust and lies in $\Bat{(R\tm1)+1}{h+2r+1}$ on $\nset N$, so
\cref{prop:packing}(a) with $k=R\tm1$ gives $h+1\le(L+1)^{R\tm1}$. If $L\ge1$, then $\ln(L+1)>0$, and
taking logarithms gives $\ln(h+1)\le(R\tm1)\ln(L+1)$.
\end{proof}

For fixed $r$ the two parts bound the number of batches that polynomially many coordinates need.

\begin{corollary}\label{cor:polynomial-batches}
Let $r\in\N$.
\begin{enumerate}[label=(\alph*)]
\item There are $c,C\in\R$ such that for every $h\ge2$ some $R,N\in\N$ have $R\le Ch/\logb h$,
  $N\le(h+r+1)^c$ and $\Feas(R,h,r,N)$.
\item For every $c\in\R$ there are $C'>0$ and $h_0\in\N$ such that $C'\ln h/\ln\ln h\le R$ for all
  $R,h,N\in\N$ with $h_0\le h$, $\Feas(R,h,r,N)$ and $N\le(h+r+1)^c$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Take $c=2+67d$ with $d=2^{27}+2^{20}$, and $C=3$. With $t=64+\clog{(h+2r+2)}$, \cref{cor:polynomial}(a) gives $N$ with
$\Feas(R,h,r,N)$ for $R=\fl{(h+t-1)/t}+1\le h/t+2\le3h/\logb h$, as $t\ge\logb h$ and
$\logb h\le h$. With $x=h+r+1\ge3$ one has $h+2r+1\le x^2$, $2^{64d}\le x^{64d}$ and
$2(h+2r+2)\le x^3$, so $N\le x^{2+67d}$.
(b) Take $C'=1/2$, $a=\lvert c\rvert/\ln2$ and $h_0=\cl{e^{a+4}}+r+1$, and let $h\ge h_0$, so
$\ln h\ge a+4$. With $L$ as in \cref{cor:polynomial}(b), $L=0$ would give $h+1\le1$. Otherwise
$L<a\ln(h+r+1)+1\le a(1+\ln h)+1$, as $h+r+1\le2h$, so $L+1\le(\ln h)^2$, and
\cref{cor:polynomial}(b) gives
$\ln h/(2\ln\ln h)\le\ln(h+1)/\ln(L+1)\le R\tm1\le R$.
\end{proof}

In \cref{thm:asymptotic} the number $R$ of batches is fixed and
$3\logb(N_R(h,r)+1)\ge M\ge(h+1)^{1/(R-1)}$; in \cref{thm:many} it grows as $\fl{(h+t-1)/t}+1$. The
function reads a hidden word $x\in\words{\nset h}$ in batches of $t$ bits, bit $\nu$ at a cell whose
address is computed from the bits of $x$ below the batch of $\nu$, and then $2r+1$ votes at addresses
computed from all of $x$. \Cref{prop:criterion} reduces robustness to one table of answers per fault
set. Let $x\ne y$ first differ at a position $m_0<t$. For every $\nu\ge t$ the two queries go to
addresses computed from different prefixes, and if these coincide, one faulty cell spoils both
reads. The window component of the address separates them when $m_0$ lies at most $B$ positions
before the batch of $\nu$; for a suitable family of linear forms the signature leaves at most
$2^{-16}\later(m_0)$ later positions unseparated (\cref{prop:separation}); and the hashed component
is averaged over in \cref{sec:hash}. \Cref{sec:assign} turns these counts (\cref{lem:overlap}) into
the table and proves \cref{thm:many}.

\subsection{Transcripts}\label{sec:addr-transcripts}

Fix $h,w\in\N$ and a set $P$ of addresses. The coordinates are $(\nset h\sqcup\nset w)\times P$;
we write $\inl\nu$ for the query position $\nu\in\nset h$ and $\inr j$ for the vote position
$j\in\nset w$. Let $b\colon\N\to\N$ and $\mathrm{ga}\colon\nset h\times\words{\nset h}\to P$. For
$y\in\words{(\nset h\sqcup\nset w)\times P}$, $k,n\in\N$ and $u\in\words{\nset h}$ let
$\bstep(k,u,y)_\nu=y(\inl\nu,\mathrm{ga}(\nu,u))$ if $b(k)\le\nu<b(k+1)$ and $\bstep(k,u,y)_\nu=u_\nu$
otherwise, $\brun(y,k,0,u)=u$, $\brun(y,k,n+1,u)=\brun(y,k+1,n,\bstep(k,u,y))$, $\bstate(y,n)=\brun(y,0,n,0)$
with $0$ the zero word, and $\bset(k,n)=\{\nu\in\nset h: b(k)\le\nu<b(k+n)\}$. The map
$\mathrm{ga}$ is \emph{local} if $\mathrm{ga}(\nu,u)=\mathrm{ga}(\nu,u')$ whenever
$b(k)\le\nu<b(k+1)$ and $u_\mu=u'_\mu$ for all $\mu<b(k)$. For
$\mathrm{va}\colon\nset w\times\words{\nset h}\to P$ and finite
$S\subseteq(\nset h\sqcup\nset w)\times P$, $\HasA(\mathrm{ga},\mathrm{va},S)$ holds if some
$F\colon\nset h\times P\to\bits$ has, for every $x\in\words{\nset h}$,
\[
\card{\{j\in\nset w:(\inr j,\mathrm{va}(j,x))\in S\}}\le
\card{\{\nu\in\nset h:(\inl\nu,\mathrm{ga}(\nu,x))\notin S,\ F(\nu,\mathrm{ga}(\nu,x))\ne x_\nu\}}.
\]
The same table $F$ must satisfy the inequality simultaneously for every possible transcript $x$. A
vote cell in $S$ must be paid for by a clean query cell at which $F$ differs from $x$: there the
reader, who sees the true bit $x_\nu$, disagrees with the centre built from $F$.

\begin{proposition}\label{prop:criterion}
Let $h,r,s\in\N$, $P$ finite, $b\colon\N\to\N$ monotone with $b(0)=0$ and $h\le b(s)$,
$\mathrm{ga}\colon\nset h\times\words{\nset h}\to P$ local and
$\mathrm{va}\colon\nset{2r+1}\times\words{\nset h}\to P$, and suppose that
$\HasA(\mathrm{ga},\mathrm{va},S)$ for every $S$ with $\card S\le h$.
\begin{enumerate}[label=(\alph*)]
\item The function $y\mapsto\maj{\nset{2r+1}}r\bigl(j\mapsto y(\inr j,\mathrm{va}(j,\bstate(y,s)))\bigr)$
  on $\words{(\nset h\sqcup\nset{2r+1})\times P}$ is $(h,r)$-robust.
\item If moreover $1\le s$, then $\Feas(s+1,h,r,(h+(2r+1))\card P)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Sequential evaluation. By induction, $\brun(y,k,n+1,u)=\bstep(k+n,\brun(y,k,n,u),y)$, so
$\bstate(y,n+1)=\bstep(n,\bstate(y,n),y)$. Step $m$ changes only positions $\nu\ge b(m)$, so
$\bstate(y,m)_\nu=\bstate(y,n)_\nu$ for $n\le m$ and $\nu<b(n)$. Let $x=\bstate(y,s)$ and
$\nu\in\nset h$. As $b(0)=0\le\nu<h\le b(s)$, the least $k$ with $\nu<b(k+1)$ has $b(k)\le\nu$ and
$k+1\le s$; then $x_\nu=\bstate(y,k+1)_\nu=y(\inl\nu,\mathrm{ga}(\nu,\bstate(y,k)))$, and
$\bstate(y,k)$ agrees with $x$ below $b(k)$, so locality gives
\[
 x_\nu=y(\inl\nu,\mathrm{ga}(\nu,x)).
\]

(a) Let $\card S\le h$ and $c\in\bits$, and take $F$ from $\HasA(\mathrm{ga},\mathrm{va},S)$. The
centre is $z(\inl\nu,p)=F(\nu,p)$ and $z(\inr j,p)=c$. Let $\dOff Syz\le r$ and $x=\bstate(y,s)$. By
\cref{lem:facts}(ii) it suffices that at most $r$ votes $y(\inr j,\mathrm{va}(j,x))$ differ from $c$.
A wrong vote has its cell in $S$ or lies in
$W=\{j:(\inr j,\mathrm{va}(j,x))\notin S,\ y(\inr j,\mathrm{va}(j,x))\ne c\}$. By the choice of $F$
the votes with cell in $S$ number at most $\card D$, where
$D=\{\nu:(\inl\nu,\mathrm{ga}(\nu,x))\notin S,\ F(\nu,\mathrm{ga}(\nu,x))\ne x_\nu\}$. The cells
$(\inl\nu,\mathrm{ga}(\nu,x))$, $\nu\in D$, and $(\inr j,\mathrm{va}(j,x))$, $j\in W$, are pairwise
distinct, lie off $S$, and carry disagreements of $y$ with $z$: at the first, $y=x_\nu$ by sequential
evaluation while $z=F(\nu,\mathrm{ga}(\nu,x))\ne x_\nu$; at the second, $y\ne c=z$. Hence the wrong
votes number at most $\card D+\card W\le\dOff Syz\le r$.

(b) First, for every set $\mathcal Y$, every $\Phi\colon\words{\nset h}\to\mathcal Y$ and all $n,k,u$, the map
$y\mapsto\Phi(\brun(y,k,n+1,u))$ lies in $\Bmap{n+1}{\card{\bset(k,n+1)}}$. We induct on $n$. The
word $\bstep(k,u,y)$ depends only on $y$ on $G=\{(\inl\nu,\mathrm{ga}(\nu,u)):\nu\in\bset(k,1)\}$,
and $\card G\le\card{\bset(k,1)}$, which settles $n=0$. For $n+1$ take $G$ as first batch. For
$v\in\words G$ the first step of $\ovr yGv$ is the fixed word $u'=\bstep(k,u,\ovr0Gv)$, so the
residual is $y\mapsto\Phi(\brun(\ovr yGv,k+1,n+1,u'))$, which lies in
$\Bmap{n+1}{\card{\bset(k+1,n+1)}}$ by induction and \cref{lem:maps}(a). As $b$ is monotone,
$\bset(k,1)$ and $\bset(k+1,n+1)$ are disjoint subsets of $\bset(k,n+2)$, so
$\card{\bset(k+1,n+1)}\le\card{\bset(k,n+2)}\tm\card G$.

With $\Phi$ the identity, $k=0$, $n=s-1$ and $u=0$, the map $y\mapsto\bstate(y,s)$ lies in
$\Bmap s{\card{\bset(0,s)}}$, and $\bset(0,s)=\nset h$ since $b(0)=0$ and $h\le b(s)$. Let
$e\colon(\nset h\sqcup\nset{2r+1})\times P\to\nset N$ be a bijection, $N=(h+(2r+1))\card P$. By
\cref{lem:maps}(a) the map $x\mapsto\bstate(x\circ e,s)$ on $\words{\nset N}$ lies in $\Bmap sh$, and
\cref{lem:maps}(b) with the $2r+1$ addresses $e(\inr j,\mathrm{va}(j,\bstate(x\circ e,s)))$ and the
majority as $\varphi$ puts
$f(x)=\maj{\nset{2r+1}}r\bigl(j\mapsto x_{e(\inr j,\mathrm{va}(j,\bstate(x\circ e,s)))}\bigr)$ into
$\Bat{s+1}{h+2r+1}=\Bat{((s+1)\tm1)+1}{h+2r+1}$. If $f_0$ is the function of (a), then
$f(x)=f_0(x\circ e)$, which is $(h,r)$-robust by (a) and \cref{lem:facts}(iv) with $\iota=e$.
\end{proof}

\subsection{Addresses}\label{sec:addr-fields}

Fix $h,w,t,B,E\in\N$. Batches have length $t$: with
\begin{equation}\label{eq:start}
\bstart(t,m)=\begin{cases}t\fl{m/t},&t>0,\\0,&t=0,\end{cases}
\end{equation}
$\bstart(t,m)\le m$, $m<\bstart(t,m)+t$ if $t>0$, and $\bstart(t,m)=tk$ whenever $tk\le m<t(k+1)$.
The \emph{level} of a position is $\lvl(\inl\nu)=\bstart(t,\nu)$ and $\lvl(\inr j)=h$, so
$\lvl(\pi)\le h$. Addresses form the set
$\Addr(B,E)=\words{\nset B}\times(\Zm2)^{\nset E}\times\words{\nset E}$, and bits are read in
$\Zm2$ as $0$ and $1$. For $x\in\words{\nset h}$ and $L\in\N$ let $\trunc(L,x)$ be $x$ with the bits
at positions $m\ge L$ set to $0$; let $\win(B,L,x)\in\words{\nset B}$ have $i$-th bit
$x_{L+i-B}$ if $B\le L+i$ and $L+i-B<h$, and $0$ otherwise; and for
$M\colon\nset E\times\nset h\to\Zm2$ let $\sig(M,L,x)_i=\sum_{m\in\nset h,\,m<L}M(i,m)x_m$. Given a family
$\Lambda\colon(\nset h\sqcup\nset w)\times\nset E\to(\Zm2)^{\nset h}$ of linear forms and tables
$\sg\colon\nset h\times\words{\nset h}\to\words{\nset E}$ and
$\sv\colon\nset w\times\words{\nset h}\to\words{\nset E}$, the addresses are
\begin{equation}\label{eq:addr}
\begin{aligned}
\qaddr(\nu,x)&=\bigl(\win(B,L,x),\ \sig(\Lambda(\inl\nu,\cdot),L,x),\ \sg(\nu,\trunc(L,x))\bigr),
\quad L=\bstart(t,\nu),\\
\maddr(j,x)&=\bigl(\win(B,h,x),\ \sig(\Lambda(\inr j,\cdot),h,x),\ \sv(j,x)\bigr),
\end{aligned}
\end{equation}
and $\addr(\inl\nu,x)=\qaddr(\nu,x)$, $\addr(\inr j,x)=\maddr(j,x)$. Each component of
$\qaddr(\nu,x)$ reads only the bits $x_m$ with $m<\bstart(t,\nu)$, so $\qaddr(\nu,x)=\qaddr(\nu,y)$
when $x$ and $y$ agree below $\bstart(t,\nu)$. With $b(k)=tk$ the map $\qaddr$ is therefore local
in the sense of \cref{sec:addr-transcripts}, and $\maddr$ may read all of $x$, as the votes come last.

For words $x\ne y$, $\fd(x,y)$ is the least $m$ with $x_m\ne y_m$ (and $\fd(x,x)=0$); so
$\fd(x,y)<h$, $x_m=y_m$ for $m<\fd(x,y)$, and $\fd(x,y)\le\nu$ whenever $x_\nu\ne y_\nu$. The
positions of later batches number $\later(m_0)=\card{\{\nu\in\nset h:m_0<\bstart(t,\nu)\}}$.
If $t>0$, then $h\le\later(m_0)+m_0+t$: every $\nu\ge\bstart(t,m_0)+t$ has
$\fl{m_0/t}<\fl{\nu/t}$, hence $\bstart(t,\nu)\ge\bstart(t,m_0)+t>m_0$, and the
$\nu\in\nset h$ with $\nu\ge c$ number $h-\min\{h,c\}$. The window sees a first difference that
lies at most $B$ positions back: if $m<L\le m+B$ and $x_m\ne y_m$, then
$\win(B,L,x)\ne\win(B,L,y)$, as both differ at $i=m+B-L$. Hence, if $t>0$, $x\ne y$,
$\later(\fd(x,y))+t\le B$ and $\fd(x,y)<\lvl(\pi)$, then $\addr(\pi,x)\ne\addr(\pi,y)$: with
$m=\fd(x,y)$ and $L=\lvl(\pi)\le h\le\later(m)+m+t\le m+B$, the windows, the first components of
the addresses, differ.

\subsection{Separation by linear signatures}\label{sec:addr-signatures}

For a finite nonempty set $X$ and $F\colon X\to\R$ let
$\Ex_{x\in X}F(x)=\card X^{-1}\sum_{x\in X}F(x)$, and let $\Pr_{x\in X}[A(x)]$ be $\Ex_{x\in X}$ of the
indicator of $A(x)$; that is, $x$ is uniform on $X$. For $m_0\in\nset h$, $d\in(\Zm2)^{\nset h}$ and
$\Lambda$ as above let $Z_\Lambda(m_0,d)=\{\pi\in\nset h\sqcup\nset w: m_0<\lvl(\pi)\text{ and }
\sum_{m<\lvl(\pi)}\Lambda(\pi,i)_m\,d_m=0\text{ for every }i\in\nset E\}$ be the positions of
later level whose signature does not see the difference $d$.

\begin{proposition}\label{prop:separation}
Let $h,w,t,E\in\N$. Say that $\SigSep(h,w,t,E,\Lambda)$ holds if
$2^{16}\card{Z_\Lambda(m_0,d)}\le\later(m_0)$ for every $m_0\in\nset h$ and every
$d\in(\Zm2)^{\nset h}$ with $d_m=0$ for $m<m_0$ and $d_{m_0}\ne0$. For words $x,y$ let
$\coll(x,y)=\{\pi:\fd(x,y)<\lvl(\pi),\ \addr(\pi,x)=\addr(\pi,y)\}$.
\begin{enumerate}[label=(\alph*)]
\item If $1\le t$, $h+w\le2^t$ and $2^{26}t\le E$, then $\SigSep(h,w,t,E,\Lambda)$ for some
  $\Lambda$.
\item If $\SigSep(h,w,t,E,\Lambda)$, then for all $B$, $\sg$, $\sv$ and all words $x\ne y$,
  $2^{16}\card{\coll(x,y)}\le\later(\fd(x,y))$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $\Lambda$ be uniform on the set $\mathcal L$ of all families, so that its $(h+w)E$ linear
forms $\Lambda(\pi,i)$ are independent and uniform on $(\Zm2)^{\nset h}$. Fix $m_0\in\nset h$ and $d$
with $d_m=0$ for $m<m_0$ and $d_{m_0}\ne0$.

One row. If $v\in(\Zm2)^{\nset h}$ has $v_{m_1}\ne0$, then
$\Pr_{\rho}[\sum_m\rho_mv_m=0]=1/2$, since $\rho\mapsto\rho+e_{m_1}$ is an involution exchanging the
vectors with $\sum_m\rho_mv_m=0$ and those with $\sum_m\rho_mv_m=1$.

Fixed positions. Let $J$ be a set of positions $\pi$ with $m_0<\lvl(\pi)$, and let $\mathrm{Ev}(J)$
be the event that $\sum_{m<\lvl(\pi)}\Lambda(\pi,i)_md_m=0$ for all $\pi\in J$ and $i\in\nset E$. The
condition for $(\pi,i)$ concerns only $\Lambda(\pi,i)$ and says $\sum_m\Lambda(\pi,i)_mv_m=0$ for $v$
equal to $d$ below $\lvl(\pi)$ and $0$ elsewhere; as $m_0<\lvl(\pi)$, $v_{m_0}=d_{m_0}\ne0$, so it has
probability $1/2$. The conditions concern distinct coordinates of $\Lambda$, so by independence
(\cref{lem:independence}(b)) $\Pr[\mathrm{Ev}(J)]=2^{-\card JE}$.

Many unseen positions. Let $a=\later(m_0)$, $c=\fl{a/2^{16}}+1$ and let $\mathrm{Bad}(m_0,d)$ be the
event $a<2^{16}\card{Z_\Lambda(m_0,d)}$. On it $\card{Z_\Lambda(m_0,d)}\ge c$, so $\mathrm{Ev}(J)$ holds
for a $c$-element subset $J$ of $\{\pi:m_0<\lvl(\pi)\}$. There are at most $\binom{h+w}c\le(h+w)^c$
such $J$, and the union bound gives $\Pr[\mathrm{Bad}(m_0,d)]\le(h+w)^c2^{-cE}$.

Exponents. Now $2h\le2^{t+1}$, $(h+w)^c\le2^{tc}$, and $h-m_0\le a+t<2^{16}c+t$ by the inequality for
$\later$ in \cref{sec:addr-fields}. As $c,t\ge1$, $h-m_0+(t+1)+tc<(2^{16}+4)tc\le2^{26}tc\le cE$, so
$2^{h-m_0}\cdot2h\cdot(h+w)^c\le2^{cE}$, that is $\Pr[\mathrm{Bad}(m_0,d)]\le2^{-(h-m_0)}/(2h)$.

Union. At most $2^{h-m_0}$ vectors $d$ vanish below $m_0$. Summing over these $d$ and over
$m_0\in\nset h$, some $\mathrm{Bad}(m_0,d)$ occurs with probability at most $h/(2h)<1$ (for $h=0$
there is no event). A family outside all of them satisfies $\SigSep(h,w,t,E,\Lambda)$.

(b) Let $m_0=\fd(x,y)\in\nset h$ and $d_m=x_m-y_m\in\Zm2$. Then $d_m=0$ for $m<m_0$ and
$d_{m_0}\ne0$. If $\pi\in\coll(x,y)$, the second components of the equal addresses
$\addr(\pi,x)=\addr(\pi,y)$ are the signatures at level $\lvl(\pi)$, so
$\sum_{m<\lvl(\pi)}\Lambda(\pi,i)_m(x_m-y_m)=0$ for every $i$, and $\pi\in Z_\Lambda(m_0,d)$. Thus
$\coll(x,y)\subseteq Z_\Lambda(m_0,d)$, and $\SigSep$ gives the bound.
\end{proof}

\subsection{Overlaps of cells}\label{sec:addr-overlaps}

The last lemma collects the counts that \cref{sec:assign} feeds into the choice of the table. A
query cell is a pair in $\nset h\times\Addr(B,E)$ and a vote cell a pair in
$\nset w\times\Addr(B,E)$.

\begin{lemma}\label{lem:overlap}
Let $h,w,t,B,E\in\N$, $\Lambda$, $\sg$, $\sv$ as in \cref{sec:addr-fields},
$G\subseteq\nset h\times\Addr(B,E)$ and $A\subseteq\nset w\times\Addr(B,E)$. For a word $x$ let
$\cells(G,x)=\{(\nu,\qaddr(\nu,x)):\nu\in\nset h\}\setminus G$,
$\clean(G,x)=\card{\{\nu:(\nu,\qaddr(\nu,x))\notin G\}}$,
$\vcells(A,x)=\{(j,\maddr(j,x)):j\in\nset w\}\cap A$ and
$\hits(A,x)=\card{\{j:(j,\maddr(j,x))\in A\}}$.
\begin{enumerate}[label=(\alph*)]
\item $\card{\cells(G,x)}=\clean(G,x)$, $h\le\card{\cells(G,x)}+\card G$, and if $x\ne y$, then
  $h+\later(\fd(x,y))\le\card{\cells(G,x)\cup\cells(G,y)}+\card{\coll(x,y)}+\card G$. For finite
  $S\subseteq(\nset h\sqcup\nset w)\times\Addr(B,E)$, $G_S=\{(\nu,a):(\inl\nu,a)\in S\}$ and
  $F\colon\nset h\times\Addr(B,E)\to\bits$, the cells $s\in\cells(G_S,x)$ with $F(s)\ne x_{s_1}$
  number $\card{\{\nu:(\inl\nu,\qaddr(\nu,x))\notin S,\ F(\nu,\qaddr(\nu,x))\ne x_\nu\}}$.
\item $\card{\vcells(A,x)}=\hits(A,x)$, and for every finite set $W$ of words,
  $\sum_{x\in W}\hits(A,x)\le\card A+\sum_{x\in W}\sum_{y\in W\setminus\{x\}}\card{\coll(x,y)}$.
\item If $t>0$, $x\ne y$ and $\later(\fd(x,y))+t\le B$, then $\coll(x,y)=\emptyset$.
\item If $t>0$ and $x\ne y$, then
  $\card{\{\nu:\fd(x,y)\le\nu,\ \qaddr(\nu,x)=\qaddr(\nu,y)\}}\le t+\card{\coll(x,y)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
The cells $(\nu,\qaddr(\nu,x))$ are distinct for distinct $\nu$. Likewise the vote cells of distinct
vote positions are distinct. This gives both identities for the sizes and the count for $G_S$. (a) These $h$ cells lie in $\cells(G,x)\cup G$. For $x\ne y$, add
the cells $(\nu,\qaddr(\nu,y))$ with $\fd(x,y)<\bstart(t,\nu)$ and $\qaddr(\nu,x)\ne\qaddr(\nu,y)$;
they are not cells of $x$ and lie in $\cells(G,y)\cup G$, while the $\nu$ with
$\fd(x,y)<\bstart(t,\nu)$ and equal addresses give distinct elements $\inl\nu$ of $\coll(x,y)$.
(b) For finite sets $V_x$, induction on $W$ gives
$\sum_{x\in W}\card{V_x}\le\card{\bigcup_xV_x}+\sum_x\sum_{y\ne x}\card{V_x\cap V_y}$. Apply it to
$V_x=\vcells(A,x)\subseteq A$: a common cell $(j,a)$ of $x\ne y$ has $\maddr(j,x)=\maddr(j,y)$, and
$\lvl(\inr j)=h>\fd(x,y)$, so $j\mapsto\inr j$ maps $V_x\cap V_y$ injectively into $\coll(x,y)$.
(c) is the window test of \cref{sec:addr-fields}. (d) A $\nu\ge\fd(x,y)$ with equal addresses and
$\fd(x,y)<\bstart(t,\nu)$ gives $\inl\nu\in\coll(x,y)$; the others satisfy
$\fd(x,y)\le\nu<\bstart(t,\nu)+t\le\fd(x,y)+t$, and there are at most $t$ of them.
\end{proof}

\section{Choosing the query and vote tables}\label{sec:hash}


This section chooses the two hash components of the addresses of \cref{sec:addr}: the query table
$\sg$, which gives the third component of the address of a query position, and the vote table
$\sv$, which gives that of a vote position. Throughout, $h,w,t,B,E\in\N$ and the linear forms
$\Lambda$ are fixed. A \emph{query table} is a map
$\sigma\colon\nset h\times\words{\nset h}\to\words{\nset E}$ and a \emph{vote table} a map
$\sigma\colon\nset w\times\words{\nset h}\to\words{\nset E}$; $\Sigma_{\mathrm g}$ and
$\Sigma_{\mathrm v}$ are the sets of them, and $\qaddr_\sigma(\nu,x)$, $\maddr_\sigma(j,x)$ are the
addresses of \eqref{eq:addr} computed with the table $\sigma$. A random table is uniform on
$\Sigma_{\mathrm g}$ or $\Sigma_{\mathrm v}$, and $\Ex_\sigma$, $\Pr_\sigma$ refer to this
distribution. A set $G\subseteq\nset h\times\Addr(B,E)$ of corrupted query cells is fixed until
\cref{prop:query-table}.

The quantity to control is the sum $\sum_x2^{-\clean(G,\sigma,x)}$ of \cref{prop:query-table}, which
is large when many words have many query cells in $G$. Its summands are not independent, since all words read the cells of the first batch; \cref{prop:path-moment} bounds
its moments batch by batch. \Cref{prop:query-table} then fixes one query table that is good for every
small $G$, and \cref{prop:vote-table}, with that query table fixed, chooses the vote table; both are
used in the proof of \cref{prop:assignment}.

\subsection{Sums over tables}\label{sec:hash-sums}

In this subsection $I$ and $X$ are finite sets, $X^I$ is the set of maps $I\to X$, and in (a), (b)
and (d) below $\sigma$ runs over $X^I$. Each clause is followed by its form in expectation
notation.

\begin{lemma}\label{lem:independence}
\begin{enumerate}[label=(\alph*)]
\item Let $J\subseteq I$ and $f,g\colon X^I\to\R$, where $f(\sigma)=f(\sigma')$ whenever
  $\sigma_i=\sigma'_i$ for all $i\in J$, and $g(\sigma)=g(\sigma')$ whenever $\sigma_i=\sigma'_i$
  for all $i\notin J$. Then
  $\bigl(\sum_\sigma f(\sigma)g(\sigma)\bigr)\card{X^I}=\bigl(\sum_\sigma f(\sigma)\bigr)\bigl(\sum_\sigma g(\sigma)\bigr)$,
  that is, $\Ex_\sigma[fg]=\Ex_\sigma f\cdot\Ex_\sigma g$.
\item For $T\subseteq I$ and $\varphi\colon I\times X\to\R$,
  $\sum_\sigma\prod_{i\in T}\varphi(i,\sigma_i)=\bigl(\prod_{i\in T}\sum_{x\in X}\varphi(i,x)\bigr)\card X^{\card I\tm\card T}$,
  that is, $\Ex_\sigma\prod_{i\in T}\varphi(i,\sigma_i)=\prod_{i\in T}\Ex_{x\in X}\varphi(i,x)$.
\item Let $\alpha$ be a finite set and $f\colon\alpha\to\R$ with $f\ge0$. For every $c\in\R$,
  $\card{\{a: c\le f(a)\}}\cdot c\le\sum_af(a)$; for every $T\ge0$ in $\R$ and $K\in\N$,
  $\card{\{a: T<f(a)\}}\cdot T^K\le\sum_af(a)^K$. That is,
  $c\Pr_a[c\le f(a)]\le\Ex_af$ and $T^K\Pr_a[T<f(a)]\le\Ex_af^K$.
\item Let $\mathcal A$ be a finite set, $C_a\subseteq I$ for $a\in\mathcal A$ pairwise disjoint,
  and $Z_a\colon X^I\to\R$ with $Z_a(\sigma)=Z_a(\sigma')$ whenever $\sigma$ and $\sigma'$ agree on
  $C_a$. Let $u\ge0$ and $0\le Z_a\le u$ for all $a\in\mathcal A$, and put
  $S=\sum_{a\in\mathcal A}Z_a$. Then for every $j\in\N$,
  \[
  \Bigl(\sum_\sigma S(\sigma)^{j+1}\Bigr)\card{X^I}\le
  \Bigl(\sum_{a\in\mathcal A}\sum_\sigma Z_a(\sigma)+j\,u\,\card{X^I}\Bigr)\sum_\sigma S(\sigma)^j,
  \]
  that is, $\Ex_\sigma S^{j+1}\le\bigl(\sum_{a\in\mathcal A}\Ex_\sigma Z_a+j\,u\bigr)\Ex_\sigma S^j$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $X^I$ is empty, all sums in (a), (b) and (d) vanish; let it be nonempty.
(a) Write $\card{X^I}\sum_\sigma fg$ as the sum of $f(\sigma)g(\sigma)$ over pairs $(\sigma,\tau)$.
Exchange the values of $\sigma,\tau$ on $I\setminus J$; this is an involution of
$X^I\times X^I$. The resulting first map agrees with $\sigma$ on $J$ and with $\tau$ off $J$, so its
contribution is $f(\sigma)g(\tau)$, and the sum becomes $\sum_\sigma f\sum_\tau g$.
(b) Put $\varphi(i,\cdot)=1$ for $i\notin T$ and expand the product of sums over all of $I$.
(c) Sum $c$, respectively $T^K\le f(a)^K$, over the set counted and use $f\ge0$ elsewhere.
(d) We have $S^{j+1}=\sum_aZ_aS^j$, and $Y_a=S-Z_a\ge0$ reads only coordinates outside $C_a$. By
induction on $m$, $(y+z)^{m+1}\le y^{m+1}+(m+1)z(y+z)^m$ for $y,z\ge0$, so $Z_a\le u$ gives
$Z_aS^j\le Z_aY_a^j+j\,u\,Z_aS^{j\tm1}$. By (a) and $Y_a\le S$,
$\Ex[Z_aY_a^j]=\Ex Z_a\,\Ex Y_a^j\le\Ex Z_a\,\Ex S^j$. Summing over $a$ and using
$\sum_aZ_aS^{j-1}=S^j$ for $j\ge1$ (the term is absent for $j=0$) gives the claim.
\end{proof}

\begin{lemma}\label{lem:moment-sum}
Let $X$ be nonempty, $C_a\subseteq I$ and $Y_a\colon X^I\to\R$ for $a$ in a set $\iota$, let
$A,\mu\in\R$ and $K\in\N$ with $1\le A$ and $0\le\mu$, and let $V\subseteq\iota$ be finite. Assume
that the $C_a$, $a\in V$, are pairwise disjoint, that for $a\in V$ we have $Y_a\ge0$ and
$Y_a(\sigma)=Y_a(\sigma')$ whenever $\sigma$ and $\sigma'$ agree on $C_a$, that $2\card VK\le A$,
and that
\[
 \Ex_\sigma Y_a^m\le m!\,A^{m-1}\mu^m\qquad(a\in V,\ 1\le m\le K).
\]
Then for every $j$ with $1\le j\le K$,
\[
 \Ex_\sigma\Bigl(\sum_{a\in V}Y_a\Bigr)^j\le j!\,\mu^j\,2\card V A^{j-1}.
\]
\end{lemma}

\begin{proof}
Induction on $V$. For $V=\emptyset$ the left side is $0$. Let $V'=V\cup\{b\}$ with $b\notin V$,
assume the hypotheses for $V'$, and write $S=\sum_{a\in V}Y_a$, $j=j'+1$ and $F=j!\,\mu^j$. The
hypotheses hold for $V$ (as $2\card VK\le2\card{V'}K$), so the induction hypothesis bounds $\Ex S^k$ for $1\le k\le K$. As $Y_b$
reads coordinates in $C_b$ and $S$ coordinates outside $C_b$, \cref{lem:independence}(a) gives
$\Ex[Y_b^iS^k]=\Ex Y_b^i\,\Ex S^k$, and by the binomial theorem
\[
 \Ex(Y_b+S)^j=\sum_{i=0}^{j}\binom ji\,\Ex Y_b^i\,\Ex S^{j-i}.
\]
The term $i=0$ is at most $F\cdot2\card VA^{j'}$ by the induction hypothesis, and the term $i=j$ at
most $FA^{j'}$ by the hypothesis on $Y_b$. For $1\le i\le j'$ the two hypotheses give
\[
 \binom ji\,i!\,A^{i-1}\mu^i\cdot(j-i)!\,\mu^{j-i}\,2\card VA^{j-i-1}=F\cdot2\card VA^{j'-1},
\]
and there are $j'$ such terms. If $j'\ge1$, then $j'\le K$ and $j'\cdot2\card V\le2\card VK\le A$,
so together they are at most $FA^{j'}$. Altogether
$\Ex(Y_b+S)^j\le F(2\card V+2)A^{j'}=F\cdot2\card{V'}A^{j'}$.
\end{proof}

\subsection{The path weight}\label{sec:hash-path}

\begin{definition}\label{def:path-weight}
Let $G\subseteq\nset h\times\Addr(B,E)$, $k,n\in\N$, $u\in\words{\nset h}$ and
$\sigma\in\Sigma_{\mathrm g}$. \emph{Batch $k$} is the set of $\nu\in\nset h$ with
$tk\le\nu<t(k+1)$. For $\gamma\in\words{\text{batch }k}$, $\setB(k,u,\gamma)$ is the word equal to
$\gamma$ on batch $k$ and to $u$ elsewhere. Further
\begin{align*}
 \rhits_\sigma(k,n,u)&=\card{\{\nu\in\nset h: tk\le\nu<t(k+n),\ (\nu,\qaddr_\sigma(\nu,u))\in G\}},\\
 \region(k,u)&=\{(\nu,v)\in\nset h\times\words{\nset h}: tk\le\bstart(t,\nu),\ v_m=u_m\text{ for all }m<tk\},\\
 \bcells(k,u)&=\{(\nu,\trunc(tk,u)):\nu\in\text{batch }k\},
\end{align*}
and the \emph{path weight} is defined by $\pw(0,k,u,\sigma)=1$ and
\[
 \pw(n+1,k,u,\sigma)=2^{\rhits_\sigma(k,1,u)}\cdot
 \Ex_{\gamma\in\words{\text{batch }k}}\pw(n,k+1,\setB(k,u,\gamma),\sigma).
\]
\end{definition}

\begin{proposition}\label{prop:path-moment}
Let $G\subseteq\nset h\times\Addr(B,E)$, $K\in\N$ and $A\in\R$ with $0<t$, $1\le A$,
$2\cdot2^tK\le A$ and $8\card G\le2^E$, and put $p=\card G/2^E$ and
$\varphi=(1+2p)^t(1+4p)$. Then for all $n,k\in\N$ and $u\in\words{\nset h}$ with $t(k+n)<h+t$ and
all $j$ with $1\le j\le K$,
\[
 \Ex_{\sigma\in\Sigma_{\mathrm g}}\pw(n,k,u,\sigma)^j\le j!\,A^{j-1}(\varphi^n)^j.
\]
\end{proposition}

\begin{proof}
\emph{Step 1: locality.} If $\sigma$ and $\sigma'$ agree at $(\nu,\trunc(\bstart(t,\nu),u))$, then
$\qaddr_\sigma(\nu,u)=\qaddr_{\sigma'}(\nu,u)$. Hence $\rhits_\sigma(k,1,u)$ depends on $\sigma$ only
through its values on $\bcells(k,u)$. Since $\bcells(k,u)\subseteq\region(k,u)$ and
$\region(k+1,\setB(k,u,\gamma))\subseteq\region(k,u)$ (the word $\setB(k,u,\gamma)$ agrees with $u$
below $tk$), induction on $n$ shows that $\pw(n,k,u,\sigma)$ depends on $\sigma$ only through its
values on $\region(k,u)$.

\emph{Step 2: disjointness.} For $\gamma\ne\gamma'$ the regions $\region(k+1,\setB(k,u,\gamma))$
and $\region(k+1,\setB(k,u,\gamma'))$ are disjoint: a cell of both would carry a word that agrees
below $t(k+1)$ with both $\setB(k,u,\gamma)$ and $\setB(k,u,\gamma')$, which differ at some position
of batch $k$. For $t>0$, $\bcells(k,u)$ is disjoint from every $\region(k+1,u')$, because a cell
$(\nu,\cdot)$ with $\nu$ in batch $k$ has $\bstart(t,\nu)=tk<t(k+1)$.

\emph{Step 3: the batch factor.} Let $b$ be the size of batch $k$; then $b\le t$,
$\card{\bcells(k,u)}=b$ and $\card{\words{\text{batch }k}}=2^b$, and $b\ge1$ if $tk<h$. For each $j$,
$(2^{\rhits_\sigma(k,1,u)})^j$ is the product over $c\in\bcells(k,u)$ of $2^j$ or $1$ according as
the address of $c$ built with the value $\sigma(c)$ lies in $G$ or not. For a fixed cell at most
$\card G$ of the $2^E$ values of $\sigma(c)$ give an address in $G$, since the value is the last
component of the address. So \cref{lem:independence}(b) gives
\[
 \Ex_\sigma\bigl(2^{\rhits_\sigma(k,1,u)}\bigr)^j\le(1+2^jp)^b .
\]
Moreover, for $0\le p\le1/8$, $b\ge1$ and $j\ge2$,
\[
 2(1+2^jp)^b2^b\le(1+4p)(2^j)^b,
\]
since $2(1+2^jp)\le2^j(\tfrac12+2p)$ by $2^j\ge4$, and $(\tfrac12+2p)^b\le\tfrac12+2p$ as
$\tfrac12+2p\le1$.

\emph{Step 4: induction on $n$.} We have $p\le1/8$ and $\varphi\ge1$. For $n=0$ the path weight is
$1$ and $1\le j!A^{j-1}$. Let the claim hold for $n$ and let $t(k+n+1)<h+t$; then $tk<h$, so
$1\le b\le t$, and $t(k+1+n)<h+t$, so the claim holds at $k+1$ for every word. Write
$W=2^{\rhits_\sigma(k,1,u)}$, $Y_\gamma=\pw(n,k+1,\setB(k,u,\gamma),\sigma)\ge0$ and
$S=\sum_\gamma Y_\gamma$, so that $\pw(n+1,k,u,\sigma)=W\,S/2^b$. The factor $W$ is common to all
$2^b$ children of the branching: it reads only the $b$ cells of $\bcells(k,u)$, which every word
of the branch consults, as they are addressed by the part of $u$ below $tk$. The child $Y_\gamma$
reads only $\region(k+1,\setB(k,u,\gamma))$ by Step 1, and by Step 2 these regions are pairwise
disjoint and disjoint from $\bcells(k,u)$. So $W$ and $S$ are functions of disjoint sets of cells,
and \cref{lem:independence}(a) gives
\[
 \Ex_\sigma\pw(n+1,k,u,\sigma)^j=2^{-bj}\,\Ex_\sigma W^j\cdot\Ex_\sigma S^j .
\]
If $j=1$, the induction hypothesis for each of the $2^b$ children gives
$\Ex_\sigma S\le2^b\varphi^n$, and the first display of Step~3 with
$(1+2p)^b\le(1+2p)^t\le\varphi$ gives $\Ex_\sigma W\le\varphi$; the product is at most
$2^b\varphi^{n+1}$. If $j\ge2$, apply \cref{lem:moment-sum} to the $2^b$ children with
$C_\gamma=\region(k+1,\setB(k,u,\gamma))$, $\mu=\varphi^n$ and the induction hypothesis as moment
bound; its condition holds as $2\cdot2^bK\le2\cdot2^tK\le A$. It gives
$\Ex_\sigma S^j\le j!\,(\varphi^n)^j\,2\cdot2^bA^{j-1}$. With the two displays of Step~3 and
$1+4p\le\varphi\le\varphi^j$,
\[
 \Ex_\sigma W^j\cdot\Ex_\sigma S^j\le j!\,A^{j-1}(\varphi^n)^j\cdot2(1+2^jp)^b2^b
 \le j!\,A^{j-1}(\varphi^{n+1})^j\,2^{bj}.
\]
In both cases multiplying by $2^{-bj}$ gives the claim for $n+1$.
\end{proof}

\subsection{The query table}\label{sec:hash-query}

For $G\subseteq\nset h\times\Addr(B,E)$, $\sigma\in\Sigma_{\mathrm g}$ and
$x\in\words{\nset h}$ let $\corr(G,\sigma,x)$ and $\clean(G,\sigma,x)$ be the numbers of
$\nu\in\nset h$ with $(\nu,\qaddr_\sigma(\nu,x))\in G$ and $\notin G$ respectively; so
$\clean(G,\sigma,x)+\corr(G,\sigma,x)=h$. When the query table $\sg$ is fixed we write
$\clean(G,x)=\clean(G,\sg,x)$. The two propositions below follow one pattern: a bound on the $K$-th
moment of a nonnegative quantity $Z$ for one set $G$ (one pair $(G,A)$), the bound $2^{-4tK}$ on the
probability that $Z$ is beyond its threshold by \cref{lem:independence}(c), and a union bound over
fewer than $2^{4tK}$ sets (pairs).

\begin{proposition}\label{prop:query-table}
Let $s,q,K,L\in\N$ with $2\le t$, $h\le ts$, $ts<h+t$, $1\le K\le2^{2t}$,
$(2t+4)s\cdot4q+16q\le2^E$, $\card{\nset h\times\Addr(B,E)}+1\le2^L$ and $2qL<4tK$. Then there is a
query table $\sigma$ such that for every $G\subseteq\nset h\times\Addr(B,E)$ with $\card G\le2q$,
\[
 \sum_{x\in\words{\nset h}}2^{-\clean(G,\sigma,x)}\le2^{10t}.
\]
\end{proposition}

\begin{proof}
\emph{Step 1: the path sum.} Let $\ext(k,n,u)$ be the set of words that agree with $u$ outside the
positions $\nu$ with $tk\le\nu<t(k+n)$, and $\bcount(k,n)$ the number of these positions. Then
$\ext(k,0,u)=\{u\}$, $\bcount(k,0)=0$ and $\rhits_\sigma(k,0,\cdot)=0$; further $\ext(k,n+1,u)$ is the
disjoint union of the sets $\ext(k+1,n,\setB(k,u,\gamma))$ over $\gamma\in\words{\text{batch }k}$,
$\bcount(k,n+1)=\bcount(k,1)+\bcount(k+1,n)$ and
$\rhits_\sigma(k,n+1,x)=\rhits_\sigma(k,1,x)+\rhits_\sigma(k+1,n,x)$. A word $x$ of
$\ext(k+1,n,\setB(k,u,\gamma))$ agrees with $u$ below $tk$, and query addresses on batch $k$ read
only the bits below $tk$, so $\rhits_\sigma(k,1,x)=\rhits_\sigma(k,1,u)$. Induction on $n$ therefore
gives
\[
 \pw(n,k,u,\sigma)\,2^{\bcount(k,n)}=\sum_{x\in\ext(k,n,u)}2^{\rhits_\sigma(k,n,x)}.
\]
As $h\le ts$, every position lies in the range of $k=0$, $n=s$: then $\ext(0,s,u)$ is the set of all
words, $\bcount(0,s)=h$ and $\rhits_\sigma(0,s,x)=\corr(G,\sigma,x)$, so with $h=\clean+\corr$, for
every $u$,
\[
 \pw(s,0,u,\sigma)=\sum_{x}2^{-\clean(G,\sigma,x)}.
\]

\emph{Step 2: the moment for one set $G$.} Fix $G$ with $\card G\le2q$ and a word $u$, and put
$p=\card G/2^E$, $\varphi=(1+2p)^t(1+4p)$ and $A=2\cdot2^tK\ge1$. Then $8\card G\le16q\le2^E$ and
$(2t+4)s\,p\le(2t+4)s\cdot2q/2^E\le\tfrac12$, so $1+y\le e^y$ and $e^{1/2}\le2$ give
$\varphi^s\le\exp((2t+4)sp)\le2$. \Cref{prop:path-moment} with $n=s$, $k=0$ (allowed as $ts<h+t$)
and $j=K$, together with $K!\le K^K$, $A^{K-1}\le A^K$ and $K\le2^{2t}$, gives
\[
 \Ex_\sigma\pw(s,0,u,\sigma)^K\le K^K(2\cdot2^tK)^K2^K=(4\cdot2^tK^2)^K\le2^{(5t+2)K}.
\]

\emph{Step 3: the threshold.} Let $\mathrm{bad}(G)$ be the set of $\sigma$ with
$2^{10t}<\pw(s,0,u,\sigma)$. By \cref{lem:independence}(c) at $T=2^{10t}$ and $4t+5t+2\le10t$ (as
$t\ge2$),
\[
 \Pr_\sigma[\sigma\in\mathrm{bad}(G)]\le2^{(5t+2)K}/2^{10tK}\le2^{-4tK}.
\]

\emph{Step 4: all sets $G$.} The subsets of a finite set $\alpha$ with at most $m$ elements number
at most $(\card\alpha+1)^m$, since each is the set of values of a map from $\nset m$ to $\alpha$
with one extra value for none. So, as $\card{\nset h\times\Addr(B,E)}+1\le2^L$, there are at most
$2^{2qL}$ sets $G$ with $\card G\le2q$. Take $u=0$; by Step 3 the union of the sets
$\mathrm{bad}(G)$ has probability at most $2^{2qL-4tK}<1$. A table $\sigma$
outside every $\mathrm{bad}(G)$ satisfies $\pw(s,0,0,\sigma)\le2^{10t}$ for every $G$ with
$\card G\le2q$, and Step 1 turns this into the claim.
\end{proof}

\subsection{The vote table}\label{sec:hash-vote}

A word $x$ that is not protected by the first part of the assignment of \cref{sec:assign} needs, on
its $\ell$ clean query cells, at least $v$ disagreements with a random filling, where $v$ is its
number of vote cells in the faulty set. For the remaining words considered in
\cref{prop:assignment}, the demanded number $v$ of disagreements satisfies $4v\le\ell$. Their
failure probability is therefore at most the lower tail defined below (\cref{lem:lower-tail}(d)), which is
at most $2^{-8t}$ once $64t\le\ell$ (\cref{lem:lower-tail}(a)).

\begin{lemma}\label{lem:lower-tail}
For $\ell,v\in\N$ let
$\tail(\ell,v)=2^{-\ell}\sum_{i<v,\ 4i\le\ell}\binom\ell i$.
\begin{enumerate}[label=(\alph*)]
\item $0\le\tail(\ell,v)\le(881/1000)^\ell$, and $\tail(\ell,v)\le(1/256)^t$ whenever $64t\le\ell$.
\item If $1\le\ell$, then $\tail(\ell,v)\le\bigl((1+\ell)^v-1\bigr)/2^\ell$.
\item For real $y\ge0$ and $n\in\N$, $(1+y)^n-1\le ny(1+y)^n$; if moreover $ny\le1$, then
  $(1+y)^n-1\le3ny$.
\item Let $\alpha$ be a finite set, $T\subseteq\alpha$, $c\in\words\alpha$ and $v\in\N$. The number
  of $F\in\words\alpha$ with $\card{\{a\in T: F_a\ne c_a\}}<v$ is at most
  $\bigl(\sum_{i<v}\binom{\card T}i\bigr)2^{\card\alpha\tm\card T}$, and at most
  $\tail(\card T,v)\,2^{\card\alpha}$ if $4v\le\card T$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Give each $\binom\ell i$ with $4i\le\ell$ the weight $(5/4)^\ell(256/625)^i=(5/4)^{\ell-4i}\ge1$
and add the missing terms with $i\le\ell$; the binomial theorem gives
$2^\ell\tail(\ell,v)\le(5/4)^\ell(1+256/625)^\ell=(881/500)^\ell$. If $64t\le\ell$, then
$(881/1000)^\ell\le((881/1000)^{64})^t\le(1/256)^t$.
(b) Drop the condition $4i\le\ell$ and use $\sum_{i<v}\binom\ell i+1\le(1+\ell)^v$, by induction on
$v$ from $\binom\ell v\le\ell^v\le(1+\ell)^v\le\ell(1+\ell)^v$.
(c) The first bound follows by induction from
$(1+y)^{n+1}-1=(1+y)((1+y)^n-1)+y$. For the second, insert $(1+y)^n\le e^{ny}\le e<3$ into the first.
(d) The map $F\mapsto(\{a\in T:F_a\ne c_a\},\restr F{\alpha\setminus T})$ is injective and its image
consists of pairs of a subset of $T$ with fewer than $v$ elements and a word on $\alpha\setminus T$.
If $4v\le\card T$, the condition $4i\le\card T$ holds for all $i<v$, and
$2^{\card\alpha}=2^{\card T}2^{\card\alpha-\card T}$.
\end{proof}

For a vote table $\sigma$, $A\subseteq\nset w\times\Addr(B,E)$ and a word $x$, let
$\hits(\sigma,A,x)$ be the number of $j\in\nset w$ with $(j,\maddr_\sigma(j,x))\in A$.

\begin{proposition}\label{prop:vote-table}
Let $q,K,L\in\N$ and let $\sg$ be a query table, with $1\le t$, $3whq\,2^{15t}\le2^E$,
$2K\le2^{4t}$, $\sum_x2^{-\clean(G,\sg,x)}\le2^{10t}$ for every
$G\subseteq\nset h\times\Addr(B,E)$ with $\card G\le2q$, $\card{\nset h\times\Addr(B,E)}+1\le2^L$,
$\card{\nset w\times\Addr(B,E)}+1\le2^L$ and $3qL<4tK$. Then there is a vote table $\sv$ such that
for all $G\subseteq\nset h\times\Addr(B,E)$ and $A\subseteq\nset w\times\Addr(B,E)$ with
$\card G\le2q$ and $\card A\le q$,
\[
 \sum_{x:\ 64t\le\clean(G,\sg,x)}\tail\bigl(\clean(G,\sg,x),\hits(\sv,A,x)\bigr)<1.
\]
\end{proposition}

\begin{proof}
Write $\Sigma=\Sigma_{\mathrm v}$ and $p=\card A/2^E$ for a set $A$ with $\card A\le q$; then
$3whp\,2^{15t}\le1$.

\emph{Step 1: one word.} Fix $x$ and $\ell\in\N$. The number $(1+\ell)^{\hits(\sigma,A,x)}$ is the
product over the $w$ distinct cells $(j,x)$, $j\in\nset w$, of $1+\ell$ or $1$ according as the
address of $j$ built with the value $\sigma(j,x)$ lies in $A$ or not. The first two components of
that address do not depend on $\sigma$, so at most $\card A$ of the $2^E$ values give an address in
$A$, and \cref{lem:independence}(b) gives $\Ex_\sigma(1+\ell)^{\hits(\sigma,A,x)}\le(1+\ell p)^w$.
If $\ell\ge1$ and $w\ell p\le1$, then \cref{lem:lower-tail}(b),(c) give
\[
 \Ex_\sigma\tail(\ell,\hits(\sigma,A,x))\le\frac{(1+\ell p)^w-1}{2^\ell}\le\frac{3w\ell p}{2^\ell}.
\]

\emph{Step 2: the moment for one pair.} Let $\ell$ be a function from words to $\N$ with
$\ell(x)\le h$ and $\sum_x2^{-\ell(x)}\le2^{10t}$, let $\card A\le q$, and let $\mathcal L$ be the
set of words with $64t\le\ell(x)$. For $x\in\mathcal L$ put $Z_x(\sigma)=\tail(\ell(x),\hits(\sigma,A,x))$
and let $Z=\sum_{x\in\mathcal L}Z_x$. The variable $Z_x$ reads $\sigma$ only on the cells
$\nset w\times\{x\}$, which are disjoint for different $x$, and $0\le Z_x\le u=2^{-8t}$ by
\cref{lem:lower-tail}(a). For $x\in\mathcal L$, $\ell(x)\ge64t\ge1$ and $w\ell(x)p\le whp\le1$, so
Step 1 and $\ell(x)\le h$ give $\Ex_\sigma Z_x\le3whp\,2^{-\ell(x)}$, and
$\sum_{x\in\mathcal L}\Ex_\sigma Z_x\le3whp\,2^{10t}$. Put $c=3whp\,2^{10t}+Ku$. By induction on
$j\le K$, $\Ex_\sigma Z^j\le c^j$: the case $j=0$ is an equality, and \cref{lem:independence}(d)
gives $\Ex_\sigma Z^{j+1}\le(3whp\,2^{10t}+ju)\,c^j\le c^{j+1}$ for $j<K$.

\emph{Step 3: the threshold.} Every $\sigma$ with $1\le Z(\sigma)$ has $1\le Z(\sigma)^K$, so
\cref{lem:independence}(c) at the threshold $1$ gives $\Pr_\sigma[1\le Z]\le\Ex_\sigma Z^K\le c^K$.
Moreover $c\,2^{4t}\le1$: the first part is $3whp\,2^{14t}\le\frac12\cdot3whp\,2^{15t}\le\tfrac12$
as $2^t\ge2$, and the second is $K2^{-8t}2^{4t}=K/2^{4t}\le\tfrac12$. Hence
$\Pr_\sigma[1\le Z]\le2^{-4tK}$.

\emph{Step 4: all pairs.} For a pair $(G,A)$ with $\card G\le2q$ and $\card A\le q$ apply Steps 2
and 3 to $\ell(x)=\clean(G,\sg,x)\le h$, which satisfies the moment hypothesis by assumption. As in
Step 4 of the proof of \cref{prop:query-table}, there are at most $2^{2qL}\cdot2^{qL}=2^{3qL}$ pairs,
and $2^{3qL}<2^{4tK}$. So the union of the sets of $\sigma$ found in Step 3 has probability below
$1$, and any $\sv$ outside all of them satisfies the claim for every pair.
\end{proof}

\section{One assignment for all histories}\label{sec:assign}


This section proves \cref{thm:many}. By \cref{prop:criterion} it suffices to prove
$\HasA(\qaddr,\maddr,S)$ for every $S$ with $\card S\le h$. The tables $\Lambda$, $\sg$
and $\sv$ of \cref{sec:addr,sec:hash} are fixed first; the assignment is then built for the given
$S$. Throughout, $\cells(G,x)$, $\clean(G,x)$ and $\hits(A,x)$ are taken with respect to the fixed
tables, and a cell $s=(\nu,p)\in\nset h\times\Addr(B,E)$ has position $s_1=\nu$.

A word $x$ with $\hits(A,x)=v>0$ demands $v$ disagreeing clean cells. Reserving $v$ cells of
$\cells(G,x)$ for $x$ and writing into each reserved cell $s$ the bit opposite to $x_{s_1}$ meets
this demand, but it may cost another word $y$ a cell: if $s=(\nu,\qaddr(\nu,x))$,
$\qaddr(\nu,y)=\qaddr(\nu,x)$ and $y_\nu\ne x_\nu$, then $s$ is a clean cell of $y$ whose written
value agrees with $y_\nu$. Such a position satisfies $\fd(x,y)\le\nu$ and carries equal query
addresses, so for fixed $x\ne y$ there are at most $t+\card{\coll(x,y)}$ of them
(\cref{lem:overlap}(d)). The construction therefore reserves cells only for a subfamily $X$ of words
chosen so that the demands inside $X$ can be met simultaneously (\cref{lem:subfamily}), matches them
by Hall's theorem, and fills every remaining cell by one table that the tail estimate of
\cref{prop:vote-table} provides for all words outside $X$ at once (\cref{prop:assignment}).

The next lemma chooses the subfamily. Its data are abstract; in \cref{prop:assignment} the set
$\Gamma(x)$ will be the clean query cells of $x$, $v(x)$ its number of vote cells in $S$, $a(x,y)$ the
number of positions in batches after the first difference of $x$ and $y$, and $c(x,y)$ the number
of their address collisions. For $F\subseteq T$ write
$C(F)=\sum_{x\in F}\sum_{y\in F\setminus\{x\}}c(x,y)$. If $f\colon T\times T\to\N$ and $M\in\N$
satisfy $f(x,y)\le M$ for all distinct $x,y\in F$, then
$\sum_{x\in F}\sum_{y\in F\setminus\{x\}}f(x,y)\le\card F\,(\card F\tm1)\,M$, since each of the $\card F$
inner sums has $\card F\tm1$ terms; we call this the pair bound.

\begin{lemma}\label{lem:subfamily}
Let $T$ be a finite set, $\alpha$ a set, $\Gamma$ a map from $T$ to the finite subsets of $\alpha$,
$v\colon T\to\N$, $a,c\colon T\times T\to\N$ and $\rho,s_0,t,B\in\N$ with $2^{20}t\le B$. Assume:
$\rho\le\card{\Gamma(x)}$ and $v(x)\le s_0$ for every $x$, and $s_0\le\rho$; for all $x\ne y$,
$\rho+a(x,y)\le\card{\Gamma(x)\cup\Gamma(y)}+c(x,y)$, $65536\,c(x,y)\le a(x,y)$, and
$c(x,y)=0$ if $a(x,y)+t\le B$; and for every $F\subseteq T$,
$\sum_{x\in F}v(x)\le s_0+\sum_{x\in F}\sum_{y\in F\setminus\{x\}}c(x,y)$.
Then there is $X\subseteq T$ such that
\begin{enumerate}[label=(\alph*)]
\item $\sum_{x\in F}v(x)\le\card{\bigcup_{x\in F}\Gamma(x)}$ for every $F\subseteq X$;
\item $\sum_{x\in X}v(x)\le2\rho$;
\item for every $x\notin X$ with $0<v(x)$ and all $m,n\in\N$ with $m<v(x)$,
$n\le m+\sum_{y\in X}(t+c(x,y))$ and $n\le\sum_{y\in X}v(y)$:
$64t+n\le\card{\Gamma(x)}$ and $4v(x)+n\le\card{\Gamma(x)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
The proof has two regimes. If $\rho>256t$, the subfamily consists of the words whose demand is large
compared with their clean cells; there are at most $31$ of them, and their collisions are paid for
from $\rho$. If $\rho\le256t$, it consists of the words with positive demand and few clean cells;
any two of them first differ so late that they have no address collision, and their demands add up
without interaction. The inequalities below verify (a) to (c) in each regime.
Write $\gamma_x=\card{\Gamma(x)}$. Note that $v(x)\le s_0\le\rho\le\gamma_y$ for all $x,y$.

\emph{Case $256t<\rho$.} Let $X=\{x:\gamma_x<16v(x)\}$.

Step 1: $2047\,c(x,y)\le\rho$ for distinct $x,y\in X$. Indeed
$\rho+65536\,c\le\rho+a\le\gamma_x+\gamma_y+c<16v(x)+16v(y)+c\le32\rho+c$, so
$65535\,c<31\rho$.

Step 2: $\card X\le31$. Otherwise take $F\subseteq X$ with $\card F=32$. By Step 1 and the
pair bound with $f=2047c$, $2047\,C(F)\le32\cdot31\,\rho$. By the definition of $X$,
$32(\rho+1)\le\sum_{x\in F}(\gamma_x+1)\le16\sum_{x\in F}v(x)\le16\rho+16\,C(F)$. Multiplying by
$2047$ gives $65504(\rho+1)\le32752\rho+15872\rho=48624\rho$, which is false.

Step 3: (a). For $\card F=0$ there is nothing to prove, and for $F=\{x\}$ we have
$v(x)\le\rho\le\gamma_x$. Let $\card F\ge2$ and choose distinct $x_0,y_0\in F$ with $a(x_0,y_0)=a_0$
maximal among ordered pairs of distinct elements of $F$; put $c_0=c(x_0,y_0)$. For distinct
$x,y\in F$, $65536\,c(x,y)\le a(x,y)\le a_0$, so, by the pair bound with $f=65536c$ and $M=a_0$, $65536\,C(F)\le\card F(\card F-1)a_0\le930\,a_0$
by Step 2. Hence, using $\rho+a_0\le\card{\Gamma(x_0)\cup\Gamma(y_0)}+c_0$ and $65536\,c_0\le a_0$,
\[
65536\sum_{x\in F}v(x)\le65536\rho+930\,a_0\le65536(\rho+a_0-c_0)
\le65536\,\Bigl\lvert\bigcup_{x\in F}\Gamma(x)\Bigr\rvert .
\]

Step 4: (b). By Step 1, the pair bound with $f=2047c$ and Step 2,
$2047\,C(X)\le31\cdot30\,\rho$, so $\sum_Xv\le\rho+C(X)\le2\rho$.

Step 5: (c). Let $x\notin X$, so $16v(x)\le\gamma_x$. For $y\in X$ we have $y\ne x$ and
$\rho+65536\,c(x,y)\le\gamma_x+\gamma_y+c(x,y)$ with $\gamma_y<16v(y)\le16\rho$; hence
$65535\,c(x,y)<\gamma_x+15\rho\le16\gamma_x$ and $4095\,c(x,y)\le\gamma_x$. Since $\card X\le31$ and $m<v(x)$,
\[
n<v(x)+31t+\tfrac{31}{4095}\gamma_x .
\]
With $256t<\rho\le\gamma_x$ and $v(x)\le\gamma_x/16$ this gives
$64t+n<\bigl(\tfrac{95}{256}+\tfrac1{16}+\tfrac{31}{4095}\bigr)\gamma_x<\gamma_x$ and
$4v(x)+n<\bigl(\tfrac5{16}+\tfrac{31}{256}+\tfrac{31}{4095}\bigr)\gamma_x<\gamma_x$.

\emph{Case $\rho\le256t$.} Let $X=\{x:0<v(x),\ \gamma_x\le128(\rho+t)\}$. For distinct $x,y\in X$,
$\rho+a\le\gamma_x+\gamma_y+c\le256(\rho+t)+c$ and $65536\,c\le a$; so
$65535\,a\le65536(255\rho+256t)\le65536^2t$, whence $a+t\le2^{20}t\le B$ and $c(x,y)=0$. Thus
$C(F)=0$ and $\sum_{x\in F}v(x)\le s_0\le\rho$ for every $F\subseteq X$. This gives (a), since a
nonempty $F$ contains some $x$ with $\rho\le\gamma_x\le\card{\bigcup_F\Gamma}$, and (b). For (c),
$x\notin X$ and $0<v(x)$ give $\gamma_x>128(\rho+t)$, while $n\le\sum_Xv\le\rho$ and $v(x)\le\rho$;
so $64t+n\le64t+\rho$ and $4v(x)+n\le5\rho$ are both below $\gamma_x$.
\end{proof}

\begin{proposition}\label{prop:assignment}
Let $h,w,t,B,E,q\in\N$ with $0<t$, $2^{20}t\le B$ and $h\le q$; let
$\Lambda\colon(\nset h\sqcup\nset w)\times\nset E\to(\Zm2)^{\nset h}$ satisfy
$\SigSep(h,w,t,E,\Lambda)$, and let $\sg\colon\nset h\times\words{\nset h}\to\words{\nset E}$ and
$\sv\colon\nset w\times\words{\nset h}\to\words{\nset E}$ be tables such that for all
$G\subseteq\nset h\times\Addr(B,E)$ with $\card G\le2q$ and $A\subseteq\nset w\times\Addr(B,E)$ with
$\card A\le q$,
\[
\sum_{x:\ 64t\le\clean(G,x)}\tail\bigl(\clean(G,x),\hits(A,x)\bigr)<1 .
\]
Then $\HasA(\qaddr,\maddr,S)$ holds for every $S\subseteq(\nset h\sqcup\nset w)\times\Addr(B,E)$
with $\card S\le h$, where $\qaddr$ and $\maddr$ are formed from $t,B,\Lambda,\sg,\sv$ as in
\eqref{eq:addr}.
\end{proposition}

\begin{proof}
Let $G=\{(\nu,p):(\inl\nu,p)\in S\}$ and $A=\{(j,p):(\inr j,p)\in S\}$. Their images in $S$ are
disjoint, so $\card G+\card A\le h$. Put $\rho=h-\card G$ and, for words $x,y$,
$\Gamma(x)=\cells(G,x)$, $v(x)=\hits(A,x)$, $a(x,y)=\later(\fd(x,y))$ and
$c(x,y)=\card{\coll(x,y)}$.

Step 1 (the subfamily). The hypotheses of \cref{lem:subfamily} hold with $s_0=\card A$:
$\rho\le\card{\Gamma(x)}$ by the first inequality of \cref{lem:overlap}(a); $v(x)$ is the number of
vote cells of $x$ in $A$, so $v(x)\le\card A\le\rho$; the union inequality is the second inequality
of \cref{lem:overlap}(a); $65536\,c(x,y)\le a(x,y)$ is \cref{prop:separation}(b), as $65536=2^{16}$;
$c(x,y)=0$ when $a(x,y)+t\le B$ is \cref{lem:overlap}(c); and $\sum_Fv\le\card A+C(F)$ is
\cref{lem:overlap}(b). Let $X$ be the set it provides.

Step 2 (matching). Replicate the demands: let $I=\{(x,j):x\in X,\ j<v(x)\}$, and allow $(x,j)$
the cells of $\Gamma(x)$. A set $J\subseteq I$ lying over $F\subseteq X$ has at most $v(x)$ elements
over each $x\in F$, so by \cref{lem:subfamily}(a)
$\card J\le\sum_{x\in F}v(x)\le\card{\bigcup_{x\in F}\Gamma(x)}$, and this union is the set of cells
allowed to $J$. Hall's marriage theorem gives an injective map $f$ on $I$ with $f(x,j)\in\Gamma(x)$.
Put $P=f(I)$, $\mathrm{val}(s)=\nb{x_{s_1}}$ for $s=f(x,j)$ (well defined by injectivity) and
$\mathrm{val}=0$ off $P$. Then (i) $\card P\le\card I=\sum_Xv\le2\rho$ by \cref{lem:subfamily}(b);
(ii) every $x\in X$ has at least $v(x)$ cells $s\in P\cap\Gamma(x)$ with $\mathrm{val}(s)\ne x_{s_1}$,
namely the distinct cells $f(x,j)$, $j<v(x)$; (iii) every $s\in P$ has an owner $y\in X$ with
$s\in\Gamma(y)$ and $\mathrm{val}(s)\ne y_{s_1}$, namely any $y$ with $s=f(y,j)$.

Step 3 (the enlarged set). Let $G'=G\cup P$. Then
$\card{G'}\le\card G+2(h-\card G)\le2h\le2q$ and $\card A\le h\le q$, so the hypothesis on the
tables applies to $(G',A)$.

Step 4 (the remaining words). Let $Y$ be the set of words $x\notin X$ with $0<v(x)$ such that
fewer than $v(x)$ cells $s\in P\cap\Gamma(x)$ have $\mathrm{val}(s)\ne x_{s_1}$. Fix $x\in Y$, let
$n=\card{P\cap\Gamma(x)}$ and let $m<v(x)$ be the number of those disagreeing cells. A
non-disagreeing cell $s\in P\cap\Gamma(x)$ has an owner $y\in X$ by Step 2(iii):
$s\in\cells(G,y)$ and $\mathrm{val}(s)\ne y_{s_1}$. Then $x_{s_1}=\mathrm{val}(s)\ne y_{s_1}$, so
$\fd(x,y)\le s_1$, and $\qaddr(s_1,x)=s_2=\qaddr(s_1,y)$ because $s$ is a clean cell of both. Since
$x\ne y$, \cref{lem:overlap}(d) bounds the number of such positions by $t+c(x,y)$; hence
$n\le m+\sum_{y\in X}(t+c(x,y))$, and $n\le\card P\le\sum_Xv$. \Cref{lem:subfamily}(c) gives
$64t+n\le\card{\Gamma(x)}$ and $4v(x)+n\le\card{\Gamma(x)}$. As
$\cells(G',x)=\Gamma(x)\setminus P$, we have $\clean(G',x)+n=\card{\Gamma(x)}$, so
$64t\le\clean(G',x)$ and $4v(x)\le\clean(G',x)$.

Step 5 (one table for all of $Y$). Let $\Sigma$ be the set of maps
$F_0\colon\nset h\times\Addr(B,E)\to\bits$, so $\card\Sigma=2^{\card{\nset h\times\Addr(B,E)}}$. For
$x\in Y$ let $\mathrm{bad}(x)$ be the set of $F_0\in\Sigma$ with fewer than $v(x)$ cells
$s\in\cells(G',x)$ such that $F_0(s)\ne x_{s_1}$. Since $4v(x)\le\card{\cells(G',x)}$,
\cref{lem:lower-tail}(d) gives
$\card{\mathrm{bad}(x)}\le\tail(\clean(G',x),\hits(A,x))\,\card\Sigma$. Since
$Y\subseteq\{x:64t\le\clean(G',x)\}$ and the tail is nonnegative (\cref{lem:lower-tail}(a)), Step 3 gives
\[
\Bigl\lvert\bigcup_{x\in Y}\mathrm{bad}(x)\Bigr\rvert\le\card\Sigma\sum_{x\in Y}
\tail\bigl(\clean(G',x),\hits(A,x)\bigr)<\card\Sigma ,
\]
so some $F_0\in\Sigma$ lies in no $\mathrm{bad}(x)$.

Step 6 (gluing). Let $F=\mathrm{val}$ on $P$ and $F=F_0$ off $P$. For every word $x$, the vote
cells of $x$ in $S$ number $v(x)$, and the query positions $\nu$ with $(\inl\nu,\qaddr(\nu,x))\notin S$
and $F(\nu,\qaddr(\nu,x))\ne x_\nu$ correspond bijectively to the cells $s\in\Gamma(x)$ with
$F(s)\ne x_{s_1}$ (\cref{lem:overlap}(a)); so it remains to find $v(x)$ such cells. For $x\in X$ they are given by
Step 2(ii), as $F=\mathrm{val}$ on $P\cap\Gamma(x)$. If $v(x)=0$ there is nothing to
prove. If $x\notin X$ and at least $v(x)$ cells of $P\cap\Gamma(x)$ disagree under $\mathrm{val}$,
they disagree under $F$. Otherwise $x\in Y$, and since $F_0\notin\mathrm{bad}(x)$ at least $v(x)$
cells of $\cells(G',x)=\Gamma(x)\setminus P$ satisfy $F(s)=F_0(s)\ne x_{s_1}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:many}]
Let $d=2^{27}+2^{20}$; then $t\ge64$. If $h=0$, take $N=2r+1\le(2r+1)2^{dt}$: as $t\ge1$,
$\fl{(t-1)/t}=0$, and $\Feas(1,0,r,2r+1)$ holds for the majority of all $2r+1$ coordinates, which
depends on them all and is $(0,r)$-robust by \cref{lem:facts}(ii).

Let $h\ge1$ and put $q=h+2r+1$, $w=2r+1$, $B=2^{20}t$, $E=2^{26}t$, $L=t+B+2E=(1+2^{20}+2^{27})t$,
$K=qL$ and $s=\fl{(h+t-1)/t}$. The parameters satisfy the following.
\begin{enumerate}[label=(\roman*)]
\item $2^{64}(h+2r+2)\le2^{64+\clog{(h+2r+2)}}\le2^t$, since $x\le2^{\clog x}$; so $q+1\le2^t$, and
$h,w,q\le2^t$.
\item $2^{28}t\le2^t$ for $t\ge64$ (induction on $t$), so $L\le2^t$; hence $1\le K\le2^{2t}$ and
$2K\le2^{2t}\cdot2^{2t}=2^{4t}$; as $K\ge1$ and $4t>3$, $2qL<4tK$ and $3qL<4tK$.
\item By division with remainder, $h\le ts<h+t$; so $1\le s$ (as $h\ge1$) and $s\le ts<2\cdot2^t$.
\item $2t+4\le2^t$ and $3t+5\le E$, so
$(2t+4)s\cdot4q+16q\le8\cdot2^{3t}+16\cdot2^t\le24\cdot2^{3t}\le2^{3t+5}\le2^E$, and
$3wqh\,2^{15t}\le2^{18t+2}\le2^E$.
\item $\card{\Addr(B,E)}=2^{B+2E}$, so for $m\in\{h,w\}$, $m+1\le2^t$ gives
$\card{\nset m\times\Addr(B,E)}+1\le(m+1)2^{B+2E}\le2^{t+B+2E}=2^L$.
\end{enumerate}
The tables are chosen in this order. \Cref{prop:separation}(a) ($1\le t$, $h+w\le2^t$, $2^{26}t\le E$)
gives $\Lambda$ with $\SigSep(h,w,t,E,\Lambda)$. \Cref{prop:query-table} with $2\le t$, (ii), (iii),
(iv) and (v) gives $\sg$ with $\sum_x2^{-\clean(G,x)}\le2^{10t}$ whenever $\card G\le2q$.
\Cref{prop:vote-table} with $1\le t$, (ii), (iv), (v) and this $\sg$ gives $\sv$ satisfying the
hypothesis of \cref{prop:assignment}. Only now is $S$ given: for every $S$ with $\card S\le h$,
\cref{prop:assignment} ($0<t$, $2^{20}t\le B$, $h\le q$) gives $\HasA(\qaddr,\maddr,S)$.

Finally apply \cref{prop:criterion}(b) with $P=\Addr(B,E)$, $b(k)=tk$ and the address maps
$\qaddr$, $\maddr$: $b(0)=0$, $b$ is monotone, $h\le b(s)$ and $1\le s$ by (iii); and for
$tk\le\nu<t(k+1)$ we have $\bstart(t,\nu)=tk$, so by \eqref{eq:addr} $\qaddr(\nu,x)$ depends only
on the $x_\mu$ with $\mu<tk$. It gives $\Feas(s+1,h,r,N)$ with
$N=(h+2r+1)\,2^{B+2E}=(h+2r+1)\,2^{dt}$.
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item For $R\ge3$, $h\ge1$ and $r\in\N$, what is the exact value of the least number $N_R$ of
  coordinates in \cref{thm:least}?
\item For $h,r\ge1$, what is the least $\card\Omega$ such that some decision tree on $\words\Omega$
  with at most $h+2r+1$ queries on every word computes an $(h,r)$-robust function? By
  \cref{prop:min-support}(b) it is at least $2h+2r+2$.
\item Is there a deterministic algorithm that, given $h$, $r$ and $t$ as in \cref{thm:many}, runs in
  time polynomial in $(h+2r+1)\,2^{(2^{27}+2^{20})t}$ and constructs succinct representations of the
  address maps of an $(h,r)$-robust function on at most that many coordinates computable in
  $\fl{(h+t-1)/t}+1$ batches of at most $h+2r+1$ queries in total, such that each address is
  evaluated in time polynomial in $h+2r+1$ and $t$, and is there an algorithm of the same efficiency
  that computes the word written for a given fault set $S$ and bit $b$?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\clearpage
\appendix
\crefalias{section}{appendix}

\section{Definitions and proofs for the related models}\label{app:models}


At $r=0$ robustness has several known names. Bassalygo, Gelfand and Pinsker
\cite[Section~II, p.~881]{BassalygoGelfandPinsker1991} define codes for channels with localized
errors, a model that they trace to their reference~[2]; Li \cite[p.~4, paragraph above
Definition~1.5]{Li2015} describes non-oblivious bit-fixing sources, uniform except for at most $q$
bits that depend arbitrarily on the others; Gabizon and Shaltiel \cite[Definitions~1.5
and~1.10]{GabizonShaltiel2012} define zero-error dispersers and stuck-at noisy memory schemes; and
Chattopadhyay and Gurumukhani \cite[Section~2.1, p.~5]{ChattopadhyayGurumukhani2026} write
$P^b_S(f)$ for the probability that the coalition $S$ can force the output $b$. We use the
following specialisations, choosing deterministic encoders and, for the non-oblivious sources, fully
uniform good bits; $\oplus$ is addition modulo~$2$ and the weight of a word is its number of ones.

\begin{definition}\label{def:sources}
Let $n,M,m,t,l,q,s,e\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Maps $\varphi$, sending $\mu\in\nset M$ and $E\subseteq\nset n$ to a word on $\nset n$, and
  $\psi\colon\words{\nset n}\to\nset M$ \emph{correct localized errors} with parameters $t,l$ if
  $\psi(\varphi(\mu,E)\oplus\epsilon)=\mu$ for every $\mu$, every $E$ with $\card E\le l$ and every
  $\epsilon$ of weight at most $t$ that vanishes off $E$.
\item $f\colon\words{\nset n}\to\bits$ is a \emph{zero-error disperser for non-oblivious bit-fixing
  sources with $q$ bad bits} if for every $Q$ with $\card Q\le q$, every
  $g\colon\words{\nset n}\to\words Q$ such that $g(y)=g(y')$ whenever $y,y'$ agree off $Q$, and every
  bit $b$, some $y$ has $f(\ovr yQ{g(y)})=b$.
\item For $f\colon\words{\nset n}\to\bits$, $S\subseteq\nset n$ and a bit $b$,
  $P^b_S(f)=2^{-n}\card{\{x : f(\ovr xSj)=b\text{ for some }j\in\words S\}}$.
\item Maps $E$, sending $S\subseteq\nset n$, $u\in\words S$ and $z\in\words{\nset m}$ to a word on
  $\nset n$, and $D\colon\words{\nset n}\to\words{\nset m}$ form an \emph{$(s,e)$ stuck-at noisy
  scheme} if for all $S$ with $\card S\le s$, $u$ and $z$, $\restr{E(S,u,z)}S=u$ and
  $D(E(S,u,z)\oplus\xi)=z$ for every $\xi$ of weight at most $e$.
\end{enumerate}
\end{definition}

\begin{proposition}\label{prop:models}
Let $n,h,r\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For $\psi\colon\words{\nset n}\to\nset2$, some $\varphi$ makes $(\varphi,\psi)$ correct localized
  errors with $t=l=h$ if and only if $x\mapsto\ind{\psi(x)=1}$ is $(h,0)$-robust.
\item $f\colon\words{\nset n}\to\bits$ is a zero-error disperser for non-oblivious bit-fixing sources
  with $h$ bad bits if and only if $f$ is $(h,0)$-robust.
\item $f\colon\words{\nset n}\to\bits$ is $(h,0)$-robust if and only if $P^{1-b}_S(f)<1$ for every
  $S$ with $\card S\le h$ and every bit $b$.
\item If $f\colon\words{\nset n}\to\bits$ is $(h,r)$-robust, then for some $E$ the pair $(E,D)$
  with $D(x)_0=f(x)$ is an $(h,r)$ stuck-at noisy scheme with $m=1$.
\item For $n=2$ the pair $(E,D)$ with $D(x)_0=x_0\oplus x_1$ is a $(1,0)$ stuck-at noisy scheme with
  $m=1$ for some $E$, while $x\mapsto x_0\oplus x_1$ is not $(1,0)$-robust.
\item If $f\colon\words{\nset n}\to\bits$ is $(h,r)$-robust, $S\subseteq\nset n$ has $\card S\le h$
  and $b$ is a bit, then
  $P^{1-b}_S(f)\le1-2^{-(n-\card S)}\sum_{i=0}^{r}\binom{n-\card S}i$.
\end{enumerate}
\end{proposition}

\begin{proof}
For $r=0$ a word $z$ is a centre for $S$ and $b$ exactly when $f(\ovr zSj)=b$ for every
$j\in\words S$, since $\dOff Sxz\le0$ means that $x=\ovr zSj$ with $j=\restr xS$. (a) A code gives
the centre $\varphi(\mu,S)$ for the message $\mu$ with $\ind{\mu=1}=b$, as every $x$ agreeing with it
off $S$ is $\varphi(\mu,S)\oplus\epsilon$ with $\epsilon$ vanishing off $S$; conversely let
$\varphi(\mu,E)$ be a centre for $E$ and $\ind{\mu=1}$ when $\card E\le h$, and define $\varphi$
arbitrarily on inadmissible fault sets. (b) A centre $z$ for $Q$ and $b$ gives
$y=z$ for every $g$. If no centre exists for $S$ and $b$, then every $z$ has some $j_z$ with
$f(\ovr zS{j_z})\ne b$; the choice $g(y)=j_{y'}$, where $y'$ is $y$ with the coordinates of $S$ set
to $0$, depends only on $y$ off $S$, and no $y$ gives $f(\ovr yS{g(y)})=b$. (c) A centre $z$ for $S$
and $b$ is a word outside the set counted by $P^{1-b}_S(f)$, and conversely. (d) Let
$E(S,u,z)=\ovr{z'}Su$ for $\card S\le h$, where $z'$ is a centre for $S$ and $z_0$, and define the
encoder arbitrarily on inadmissible fault sets; a word $E(S,u,z)\oplus\xi$ differs
from $z'$ off $S$ only where $\xi$ is $1$. (e) If $\card S\le1$, some position $j\notin S$ is free,
and setting it fixes the parity to $z_0$; so $E$ exists. For $S=\{0\}$ and $b=1$ a centre $z$ would
give the same parity to the two words that equal $z$ at $1$ and differ at $0$. (f) Let $z$ be a
centre for $S$ and $b$. If $\dOff Sxz\le r$, then $\dOff S{\ovr xSj}z\le r$ and so
$f(\ovr xSj)=b$ for every $j\in\words S$; hence $x$ is not counted by $P^{1-b}_S(f)$. Such words $x$
are chosen freely on $S$ and differ from $z$ in at most $r$ of the $n-\card S$ positions off $S$, so
there are at least $2^{\card S}\sum_{i=0}^{r}\binom{n-\card S}i$ of them.
\end{proof}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. Every declaration named in a row lies in batch \texttt{B0113} of
\cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}} or in the Lake project
\texttt{papers/P0045/lean} of \cite{li2026math}, which depends on that batch; the path given with a
name says which. For \cref{thm:least,thm:query,thm:two,thm:many} the rows name the restatements
\texttt{thm\_least\_coordinates}, \texttt{thm\_query\_cost}, \texttt{thm\_two\_batch} and
\texttt{thm\_many\_batch} in the Lake project, the propositions of the batch that they restate, the
batch theorems that prove these propositions, the further declarations used for the clauses as they
are proved in the text, and the declarations of the consequences that the text states after these
proofs. Of the other numbered statements whose rows name a file of the Lake project,
\cref{def:sources} is defined there and the rest are proved there from declarations of the batch;
the remaining ones are declarations of the batch.

A path such as \texttt{B0113/Statements/Main.lean} denotes the file
\path{batches/B0113/B0113/Statements/Main.lean} of \cite{clarelab2026math} at commit \texttt{\rev},
the commit of the tag \texttt{B0113}, and the names in it are relative to the namespace
\texttt{B0113}. A path such as \texttt{P0045/Theorems.lean} denotes the file
\path{papers/P0045/lean/P0045/Theorems.lean} of \cite{li2026math}, and the names in it are relative
to the namespace \texttt{P0045}.

{\renewcommand{\small}{\footnotesize}\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:asymptotic}] \path{cor_log_scale}, \path{cor_log_theta}, \path{cor_closed_form}, \path{leastCoordinates}, \path{leastCoordinates_ge}, \path{logb_le_clog}, \path{clog_le_logb_add_one}, \path{logb_succ_le_clog_add_one}, \path{one_le_logb_of_two_le}, \path{exponent_pos}, \path{cor_log_bounds}, \path{isTheta_of_bounds}, \path{least_coordinates_closed_of_upper}, \path{exponent_real_bounds}, \path{batch_upper}, \path{card_le_of_dependsOn}, \path{dependsOn_univ}, in \path{P0045/Coordinates.lean}, \path{B0113/LeastCoordinates.lean}, \path{B0113/UpperBound.lean}, \path{B0113/Basic.lean}, \path{B0113/TwoBatch.lean}
\item[\cref{def:robust}] \path{Word}, \path{distOff}, \path{override}, \path{Robust}, \path{DependsOn}, \path{majority}, in \path{B0113/Statements/Main.lean}, \path{B0113/Basic.lean}
\item[\cref{def:batches}] \path{DTree}, \path{DTree.eval}, \path{DTree.cost}, \path{Batched}, \path{Feasible}, \path{TreeComputable}, in \path{B0113/Statements/Main.lean}, \path{B0113/Basic.lean}
\item[\cref{lem:facts}] \path{robust_override}, \path{majority_dependsOn}, \path{majority_eq}, \path{treeComputable_read}, \path{TreeComputable.mono}, \path{treeComputable_of_dependsOn}, \path{treeComputable_of_residuals}, \path{treeComputable_of_batched}, \path{exists_tree_of_batched}, \path{majority_robust}, \path{robust_precomp}, \path{cor_feasible_mono}, \path{batched_iff_batchedMap}, \path{BatchedMap.precomp}, \path{batched_mono}, in \path{B0113/Basic.lean}, \path{B0113/Nonadaptive.lean}, \path{P0045/Batches.lean}, \path{B0113/BatchedMap.lean}
\item[\cref{thm:query}] \path{thm_query_cost}, \path{cor_one_batch}, \path{Statements.RobustQueryCost}, \path{Statements.robust_query_cost}, \path{R0263}, \path{nonadaptive_threshold}, \path{majority_robust}, \path{adaptive_aux}, \path{adaptive_lower}, \path{adaptive_threshold}, \path{rowSet}, \path{badSet}, \path{card_filter_succ_lt}, \path{card_filter_ge_split}, \path{badSet_card}, \path{triangleAdversaryWord}, \path{triangleTreeFrom_cost}, \path{triangleTreeFrom_safe}, \path{two_mul_sum_range_succ}, \path{triangleTree_spec}, in \path{P0045/Theorems.lean}, \path{P0045/Queries.lean}, \path{B0113/Statements/Main.lean}, \path{B0113/Main.lean}, \path{B0113/Verify.lean}, \path{B0113/Nonadaptive.lean}, \path{B0113/Adversary.lean}, \path{B0113/TwoBatch.lean}, \path{B0113/Triangle.lean}
\item[\cref{lem:add-zero}] \path{robust_add_zero}, \path{distOff_le_card}, in \path{P0045/Queries.lean}, \path{B0113/Basic.lean}
\item[\cref{lem:support}] \path{card_le_of_dependsOn}, \path{distOff_le_card}, \path{robust_add_zero}, in \path{B0113/Basic.lean}, \path{P0045/Queries.lean}
\item[\cref{lem:adversary}] \path{mixWord}, \path{adversary_aux}, \path{adversary}, \path{distOff_le_card}, in \path{B0113/Adversary.lean}, \path{B0113/Basic.lean}
\item[\cref{lem:restriction}] \path{robust_restriction_cost}, \path{exists_restriction_cost}, \path{distOff_le_distOff}, in \path{B0113/Adversary.lean}, \path{B0113/Basic.lean}
\item[\cref{prop:min-support}] \path{min_support_center}, \path{min_support_tree}, \path{center_anti}, \path{center_exchange}, \path{center_consistent}, \path{distOff_add_distOff_not}, \path{card_le_of_dependsOn}, \path{distOff_le_card}, \path{adversary}, \path{dependsOn_univ}, in \path{P0045/Support.lean}, \path{B0113/Basic.lean}, \path{B0113/Adversary.lean}, \path{B0113/TwoBatch.lean}
\item[\cref{def:triangle}] \path{Tri}, \path{triangleTreeFrom}, \path{triangleTree}, in \path{B0113/Statements/Main.lean}
\item[\cref{thm:two}] \path{thm_two_batch}, \path{Statements.TwoBatchCoordinates}, \path{Statements.two_batch_coordinates}, \path{R0264}, \path{restrict_override}, \path{residual_dependsOn_sdiff}, \path{layout_disjoint_aux}, \path{two_batch_layout}, \path{two_batch_card_le}, \path{two_batch_exists}, \path{two_batch_threshold}, \path{dependsOn_univ}, \path{adaptive_threshold}, \path{override_of_mem}, \path{override_of_notMem}, \path{override_override}, \path{override_eq_self}, \path{distOff_le_card}, \path{exists_tree_of_batched}, \path{adaptive_lower}, \path{residual_ball}, \path{cor_signed_majority}, \path{cor_adaptive_cost}, \path{cor_support_cost}, \path{cor_two_batch}, \path{cor_two_batch_least}, in \path{P0045/Theorems.lean}, \path{B0113/Statements/Main.lean}, \path{B0113/Main.lean}, \path{B0113/Verify.lean}, \path{B0113/TwoBatch.lean}, \path{B0113/Basic.lean}, \path{B0113/Adversary.lean}, \path{P0045/Layout.lean}, \path{P0045/Queries.lean}, \path{P0045/Batches.lean}
\item[\cref{lem:first-batch}] \path{first_batch_le}, \path{cor_first_batch}, \path{treeComputable_read}, \path{treeComputable_of_residuals}, \path{treeComputable_of_batched}, in \path{B0113/TwoBatch.lean}, \path{P0045/Batches.lean}, \path{B0113/Basic.lean}
\item[\cref{prop:packing}] \path{batch_coordinate_lower_bound}, \path{exists_unqueried_coordinate}, \path{exists_queried_set}, \path{cubeWord}, \path{distOff_erase_le}, \path{collision_aux}, \path{collision}, \path{first_batch_packing}, \path{cor_packing}, \path{cor_packing_feasible}, in \path{B0113/Packing.lean}, \path{P0045/Batches.lean}
\item[\cref{cor:two-exponent}] \path{two_batch_exponent}, \path{two_batch_exponent_sharp}, \path{two_batch_exponent_ratio}, \path{exponentSet}, \path{exponent_exists}, in \path{P0045/Coordinates.lean}, \path{B0113/LeastCoordinates.lean}
\item[\cref{def:charged}] \path{ChargedErrorBound}, in \path{B0113/MajorityVote.lean}
\item[\cref{lem:prepend}] \path{exists_charge_word}, \path{sum_tsub_le}, \path{voteErrorBound_prepend}, in \path{B0113/MajorityVote.lean}
\item[\cref{def:sparse}] \path{SparseFamily}, \path{exposed}, in \path{B0113/Incidence.lean}
\item[\cref{lem:cores}] \path{sum_card_eq_sum_count}, \path{exposed_count_le}, \path{exposed_mass}, \path{exposed_mono}, \path{exposed_close}, \path{exists_disjoint_parts}, \path{sum_charge_le}, \path{exists_disjoint_cores}, in \path{B0113/Incidence.lean}
\item[\cref{def:far}] \path{VotesWithin}, \path{FarFamily}, in \path{B0113/Merge.lean}
\item[\cref{prop:merge}] \path{voteErr_le_of_light}, \path{chargedErrorBound_merge}, in \path{B0113/Merge.lean}
\item[\cref{def:batchedmap}] \path{BatchedMap}, in \path{B0113/BatchedMap.lean}
\item[\cref{lem:maps}] \path{BatchedMap.comp}, \path{BatchedMap.precomp}, \path{batched_of_batchedMap}, \path{batched_succ}, \path{batched_mono}, \path{BatchedMap.mono_budget}, \path{BatchedMap.precomp_override}, \path{override_comm}, in \path{B0113/BatchedMap.lean}, \path{B0113/Transcript.lean}
\item[\cref{def:scheme}] \path{VoteScheme}, in \path{B0113/Layer.lean}
\item[\cref{lem:base}] \path{feasible_of_voteScheme}, \path{voteScheme_base}, \path{voteErrorBound_seed}, \path{voteErr}, \path{majorityVote}, \path{VoteErrorBound}, \path{voteErr_le}, \path{robust_majorityVote}, in \path{B0113/Layer.lean}, \path{B0113/MajorityVote.lean}
\item[\cref{lem:labels}] \path{farFamily_of_labels}, \path{groupMajority}, \path{sum_pow_agree}, \path{two_pow_le_three_pow}, \path{exists_far_word}, in \path{B0113/FarWords.lean}
\item[\cref{lem:sparse-table}] \path{sparseFamily_map}, \path{rowGraph}, \path{card_rowGraph}, \path{card_constrained_mul_le}, \path{biUnion_rowGraph}, \path{exists_constraints}, \path{choose_le_pow'}, \path{table_count_le}, \path{exists_sparse_table}, in \path{B0113/Table.lean}
\item[\cref{lem:transport}] \path{voteErrorBound_transport}, in \path{B0113/Transport.lean}
\item[\cref{prop:extend}] \path{voteScheme_extend}, \path{groupMajority_congr}, \path{restrict_override}, \path{override_of_notMem}, in \path{B0113/Layer.lean}, \path{B0113/FarWords.lean}, \path{B0113/TwoBatch.lean}, \path{B0113/Basic.lean}
\item[\cref{prop:upper}] \path{batch_upper}, \path{layerCapacity}, \path{layerHeight}, \path{layerCapacity_ge}, \path{pow_le_layerCapacity}, \path{layerHeight_add}, \path{voteScheme_scale}, \path{voteScheme_build}, in \path{B0113/UpperBound.lean}
\item[\cref{thm:least}] \path{thm_least_coordinates}, \path{Statements.LeastCoordinatesForBatches}, \path{Statements.least_coordinates_for_batches}, \path{R0265}, \path{least_coordinates_of_upper}, \path{exponentSet}, \path{exponent_exists}, \path{exponent_le_clog}, \path{exponent_real_bounds}, \path{batch_upper}, in \path{P0045/Theorems.lean}, \path{B0113/Statements/Main.lean}, \path{B0113/Main.lean}, \path{B0113/Verify.lean}, \path{B0113/LeastCoordinates.lean}, \path{B0113/UpperBound.lean}
\item[\cref{cor:orders}] \path{cor_log_theta_fixed}, \path{log_theta_fixed_aux}, \path{cor_log_theta_three}, \path{cor_log_theta_four}, \path{cor_log_theta_five}, in \path{P0045/Coordinates.lean}
\item[\cref{thm:many}] \path{thm_many_batch}, \path{Statements.ManyBatchCoordinates}, \path{Statements.many_batch_coordinates}, \path{R0266}, \path{many_batch_upper}, \path{feasible_one_zero}, \path{many_batch_of_le}, \path{card_address}, \path{mul_le_two_pow}, \path{card_cells_add_one_le}, in \path{P0045/Theorems.lean}, \path{B0113/Statements/Main.lean}, \path{B0113/Main.lean}, \path{B0113/Verify.lean}, \path{B0113/ManyBatch.lean}
\item[\cref{cor:polynomial}] \path{cor_polynomial_size}, \path{cor_batches_for_polynomial_size}, \path{pow_clog_le_two_mul}, \path{many_batch_upper}, \path{batch_coordinate_lower_bound}, in \path{P0045/Coordinates.lean}, \path{B0113/ManyBatch.lean}, \path{B0113/Packing.lean}
\item[\cref{cor:polynomial-batches}] \path{polynomial_batches_upper}, \path{polynomial_batches_lower}, \path{poly_size_aux}, \path{cor_polynomial_size}, \path{cor_batches_for_polynomial_size}, in \path{P0045/Coordinates.lean}
\item[\cref{prop:criterion}] \path{robust_batchedMajority}, \path{robust_comp_equiv}, \path{feasible_of_assignment}, \path{batchStep}, \path{batchRun}, \path{batchState}, \path{batchSet}, \path{HasAssignment}, \path{batchStep_congr}, \path{batchRun_succ}, \path{batchState_succ}, \path{batchState_stable}, \path{batchState_fixed}, \path{batchedMap_batchRun}, \path{override_comm}, in \path{B0113/Transcript.lean}
\item[\cref{prop:separation}] \path{SignatureSeparation}, \path{card_dot_eq_zero_mul_two}, \path{separationEvent}, \path{card_separationEvent}, \path{zeroPositions}, \path{card_bad_le}, \path{card_lowZero_le}, \path{bad_mul_le}, \path{exists_signatureSeparation}, \path{addressCollisions}, \path{addressCollisions_le}, \path{Address}, \path{batchStart}, \path{batchStart_le}, \path{lt_batchStart_add}, \path{level}, \path{level_le}, \path{truncate}, \path{window}, \path{signature}, \path{queryAddress}, \path{majorityAddress}, \path{address}, \path{window_congr}, \path{signature_congr}, \path{truncate_congr}, \path{queryAddress_congr}, \path{window_ne}, \path{firstDiff}, \path{firstDiff_spec}, \path{eq_of_lt_firstDiff}, \path{firstDiff_lt}, \path{laterCount}, \path{card_filter_le_val}, \path{le_laterCount}, \path{address_ne_of_window}, \path{bitValue}, \path{bitAt}, \path{bitAt_val}, \path{window_apply}, \path{signature_eq_address}, \path{window_eq_address}, \path{signature_sub}, \path{bitValue_sub_ne}, \path{batchStart_eq}, \path{sum_prod_coord}, in \path{B0113/Signature.lean}, \path{B0113/Addressing.lean}, \path{B0113/Moment.lean}, \path{B0113/Independence.lean}
\item[\cref{lem:overlap}] \path{sum_card_le_card_biUnion_add}, \path{cleanCells}, \path{majorityCells}, \path{card_cleanCells}, \path{mem_cleanCells}, \path{card_majorityCells}, \path{majorityCells_subset}, \path{card_majorityCells_inter_le}, \path{sum_majorityHits_le}, \path{card_cleanCells_union}, \path{addressCollisions_card_eq_zero}, \path{card_sameAddress_le}, \path{le_firstDiff_of_ne}, \path{le_card_cleanCells}, \path{card_disagree_eq}, \path{cleanCount}, \path{majorityHits}, \path{address_ne_of_window}, \path{window_ne}, \path{window_eq_address}, \path{le_laterCount}, \path{lt_batchStart_add}, in \path{B0113/Overlap.lean}, \path{B0113/Assignment.lean}, \path{B0113/TreeWeight.lean}, \path{B0113/MajorityHashing.lean}, \path{B0113/Addressing.lean}
\item[\cref{lem:independence}] \path{mixOn}, \path{mixOn_involutive}, \path{sum_mul_of_disjoint}, \path{sum_prod_coord}, \path{card_mul_le_sum}, \path{pow_succ_le_add}, \path{mul_pow_le_bounded}, \path{sum_pow_bounded_step}, \path{card_mul_pow_le_sum}, in \path{B0113/Independence.lean}, \path{B0113/TreeWeight.lean}
\item[\cref{lem:moment-sum}] \path{sum_moment_le}, in \path{B0113/Moment.lean}
\item[\cref{def:path-weight}] \path{BatchIndex}, \path{setBatch}, \path{rangeHits}, \path{pathWeight}, \path{region}, \path{batchCells}, in \path{B0113/Moment.lean}
\item[\cref{prop:path-moment}] \path{queryAddress_slot}, \path{rangeHits_one_congr}, \path{batchCells_subset_region}, \path{region_succ_subset}, \path{pathWeight_congr}, \path{region_disjoint}, \path{batchCells_disjoint_region}, \path{card_batchIndex}, \path{card_batch_le}, \path{one_le_card_batch}, \path{batchWeight_pow_eq}, \path{sum_batchWeight_pow_le}, \path{pathWeight_nonneg}, \path{card_batchCells}, \path{batch_factor_le}, \path{pathWeight_moment}, in \path{B0113/Moment.lean}
\item[\cref{prop:query-table}] \path{extensions}, \path{batchCount}, \path{corruptedCount}, \path{cleanCount}, \path{cleanCount_add_corruptedCount}, \path{extensions_zero}, \path{extensions_succ}, \path{extensions_disjoint}, \path{batchCount_succ}, \path{rangeHits_zero}, \path{rangeHits_succ}, \path{rangeHits_one_of_agree}, \path{pathWeight_mul_eq}, \path{pathWeight_eq_sum}, \path{card_small_finsets_le}, \path{growth_le_two}, \path{pathWeight_bad_mul_le}, \path{exists_queryHash}, in \path{B0113/TreeWeight.lean}, \path{B0113/QueryHashing.lean}
\item[\cref{lem:lower-tail}] \path{lowerTail}, \path{lowerTail_nonneg}, \path{tail_weight_ge_one}, \path{lowerTail_le_pow}, \path{lowerTail_le_of_le}, \path{sum_choose_add_one_le}, \path{lowerTail_le_pow_sub}, \path{one_add_pow_sub_one_le}, \path{one_add_pow_sub_one_le_three}, \path{card_few_disagreements_le}, \path{card_few_disagreements_le_lowerTail}, in \path{B0113/LowerTail.lean}
\item[\cref{prop:vote-table}] \path{majorityHits}, \path{card_word}, \path{sum_pow_majorityHits_le}, \path{sum_lowerTail_majorityHits_le}, \path{card_majorityHash_bad_mul_le}, \path{exists_majorityHash}, in \path{B0113/MajorityHashing.lean}
\item[\cref{lem:subfamily}] \path{sum_erase_le}, \path{exists_hall_subfamily}, in \path{B0113/GoodSubfamily.lean}
\item[\cref{prop:assignment}] \path{hasAssignment_of_tables}, \path{exists_allocation}, in \path{B0113/Assignment.lean}, \path{B0113/Allocation.lean}
\item[\cref{def:sources}] \path{CorrectsLocalizedErrors}, \path{ZeroErrorDisperserNonOblivious}, \path{forcingProbability}, \path{IsStuckAtNoisyScheme}, in \path{P0045/Sources.lean}
\item[\cref{prop:models}] \path{cor_localized_code}, \path{cor_disperser}, \path{cor_forcing_probability}, \path{cor_stuck_at}, \path{cor_stuck_at_converse_fails}, \path{distOff_le_zero_iff}, \path{center_zero_iff}, \path{center_iff_forcingProbability}, \path{parity_fill}, \path{forcingProbability_le}, \path{ball_card_ge}, in \path{P0045/Sources.lean}
\end{itemize}
\end{small}
}

\end{document}